\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[left=28mm,right=28mm,top=28mm,bottom=28mm]{geometry}
\usepackage{enumitem,booktabs,etoolbox}
\usepackage{tikz}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,pdftitle={Conical and nonconical minimizing clusters},pdfauthor={Matteo Novaga}}
\setlist[enumerate]{topsep=5pt,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\RR}{\mathbb R}\newcommand{\CC}{\mathbb C}
\newcommand{\NN}{\mathbb N}
\newcommand{\HH}{\mathcal H}\newcommand{\PP}{\mathcal P}
\newcommand{\dd}{\mathrm d}
\newcommand{\spt}{\operatorname{spt}}
\newcommand{\Eq}{\mathcal E^{(q)}_d}
\newcommand{\Kq}{K^{(q)}_d}
\newcommand{\Sc}{\mathcal S}
\newcommand{\Qf}{\mathcal Q^{(q)}_d}

\newcommand{\preabstractsize}{\Small}
\newcommand{\preabstractmargin}{3pc}
\makeatletter
\newbox\preabstractbox

\pretocmd{\@setabstracta}{%
\ifvoid\preabstractbox\else
\skip@20\p@ \advance\skip@-\lastskip
\advance\skip@-\baselineskip \vskip\skip@
\box\preabstractbox
\prevdepth\z@
\fi}{}{}
\makeatother

\begin{document}

\title{Conical and nonconical minimizing clusters}
\author{Matteo Novaga}
\address{Dipartimento di Matematica, Universit\`a di Pisa,
Largo Bruno Pontecorvo 5, 56127 Pisa, Italy}
\email{matteo.novaga@unipi.it}
\date{}

\begin{abstract}
We study partitions of $\RR^d$ into $q$ chambers that minimize the
total area of their interfaces under compact perturbations, without
volume constraints, and ask whether such minimizers must be simplicial,
or at least conical. We construct polyhedral minimizing clusters in
$\RR^5$ with ten convex chambers. By the classification in dimensions two and three,
the smallest ambient dimension admitting a nonconical minimizing
cluster is therefore either four or five. More generally,
we obtain such nonconical examples with $2k$ convex chambers in $\RR^k$
for every $k\ge5$, and with $q$ chambers in $\RR^{q-1}$ for every
$q\ge8$. Their unique blow-downs are hypercube clusters, possibly with
opposite chambers merged. The construction joins calibrations across
slabs; explicit positive-tension calibrations suffice in dimensions four
and five, while a zero-tension calibration in dimension six settles the
six-dimensional case of a question of Brakke. We also construct cones
with curved interfaces, as preimages of the simplicial partition under
quadratic maps associated with Clifford systems, and prove that they
are minimizing if and only if $d\ge8$ among the admissible dimensions.
Finally, we prove the equivalence between simplicial rigidity for
minimizing cones and for entire minimizing clusters.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

A classical result in the theory of minimal surfaces asserts that
every nontrivial set minimizing the perimeter in $\RR^d$ with respect
to compact perturbations is a half-space if $d\le7$. In dimension
eight the cone
\[
 \{(x,y)\in\RR^4\times\RR^4: |x|=|y|\}
\]
bounds a minimizing set, as shown by Bombieri, De Giorgi and Giusti
\cite{BDGG1969}, following the work of Simons \cite{Simons1968}.

In this paper we consider the analogous problem for partitions of
$\RR^d$ into $q$ regions. We call such a partition a \emph{minimizing
cluster} if no modification in a compact set decreases the total area
of the interfaces. Each interface is counted once and no constraint
is imposed on the volumes of the regions, which we call chambers.
We require that each chamber have positive measure, and allow it to
be disconnected. The precise definitions are given in
Section~\ref{sec:prelim}.

For two chambers a hyperplane gives the simplest example. For three
chambers in the plane the corresponding example is the triod formed
by three half-lines meeting at angles of $120^\circ$, and for four
chambers in $\RR^3$ it is the cone over the edges of a regular
tetrahedron. More generally, given $q$ equidistant points in $\RR^d$,
the partition into their Voronoi regions is minimizing by the paired
calibration of Lawlor and Morgan \cite{LawlorMorgan1994}. We denote
this partition by $\Sc_{q,d}$ and call it the \emph{simplicial
cluster}. It is defined for $d\ge q-1$ and, up to an isometry, is the
product of $\Sc_{q,q-1}$ with $\RR^{d-q+1}$.

It is then natural to ask the following questions (see also
\cite{NPT2025a}).
\begin{enumerate}[label=\textup{(\roman*)}]
\item For which $q$ and $d$ is every minimizing $q$-cluster in $\RR^d$
congruent to $\Sc_{q,d}$?
\item More generally, when is every minimizing $q$-cluster conical
with respect to some point?
\end{enumerate}
Already in the smallest dimension in which the first question makes
sense, both answers can be negative. Our first result is the following.

\begin{theorem}\label{thm:nonconical-intro}
For every $q\ge8$ there exists a one-parameter family of pairwise
noncongruent minimizing $q$-clusters in $\RR^{q-1}$, none of which is
conical about any point. All these clusters have the same unique
blow-down. Moreover, for every $k\ge5$ there is a one-parameter family
of pairwise noncongruent minimizing $2k$-clusters in $\RR^k$ with all
chambers convex. None of these clusters is conical about any point,
and their unique blow-down is $\mathscr H_{k,2k}$, the partition into
the cones over the $2k$ faces of the $k$-dimensional cube.
\end{theorem}

\subsection{The construction of nonconical clusters}
The lowest-dimensional example in this paper has ten chambers in
$\RR^5$. Write $x=(x',t)\in\RR^4\times\RR$ and fix $a>0$. The two
chambers $\{\pm t>a+\max_{i\le4}|x_i|\}$ are separated by distance
$2a$. The other eight chambers are
\[
 E_i^\sigma=\{\sigma x_i>|x_j|\ (j\ne i,\ j\le4),\quad
                  \sigma x_i>|t|-a\},\qquad i\le4,\quad\sigma=\pm1.
\]
All ten chambers are convex. In the central slab the partition is
cylindrical over the four-dimensional cube, and in the two outer
half-spaces it is a translate of the five-dimensional cube partition.
We prove minimality in Theorem~\ref{thm:positive-offset} using explicit
calibrations in dimensions four and five. The four-dimensional
factor is the cube partition considered by Brakke \cite{Brakke1991};
the additional ingredient is compatibility of the normal traces on
the two slab boundaries. When the number of chambers is to be reduced,
a stronger property of the calibrations is needed.

Consider the case of eight chambers in $\RR^7$. Given $a>0$,
write $x=(x',x_7)$ and put $m(x')=\max_{1\le i\le6}|x_i|$. Two of
the chambers are
\[
 E^\pm=\{x:\ \pm x_7>a+m(x')\}.
\]
Outside their closures, assign $x$ to the chamber $E_i$
if $|x_i|$ is the unique maximum among the first six absolute values.
This defines the partition up to a set of measure zero. The two
chambers $E^\pm$ are at distance $2a$ from one another. In particular
there can be no center of homothety common to all the chambers.
On dilating the partition by a factor $1/R$, we simply replace $a$
by $a/R$. Thus the limit as $R\to\infty$ is the partition obtained
by taking $a=0$.

Why should this partition be minimizing? In the slab $|x_7|<a$ it
is the product of a partition of $\RR^6$ with an interval. Above
and below the slab it agrees with translates of a partition of
$\RR^7$. In each case the partition is obtained by taking the cones
over the faces of a cube and identifying some pairs of opposite
faces. The difficulty is to compare with competitors which change
the partition across the boundary of the slab.

Brakke \cite{Brakke1991} considered the cones over the faces of the
$k$-dimensional cube, assigning surface tension one to adjacent faces
and $T$ to opposite faces. He asked how small $T$ could be taken
while preserving minimality. A calibration at $T=0$ necessarily
assigns the same field to opposite faces. The two opposite cones may
then be assigned a common chamber label. We prove the following result
in Section~\ref{sec:hypercube}.

\begin{theorem}\label{thm:hypercube-intro}
For every $k\ge6$ the critical tension $T_c(k)$ is zero. In particular,
for $k\le q\le 2k$, the partition $\mathscr H_{k,q}$ obtained from
the $2k$ face cones by merging $2k-q$ pairs of opposite cones is a
minimizing $q$-cluster in $\RR^k$.
\end{theorem}

Brakke reports $T_c(k)=0$ for $k\ge7$. Our construction gives a
direct analytic proof for every $k\ge6$, including the case needed
in the slab above; the case $k=5$ remains open
(Section~\ref{sec:discussion}). The crucial property of
the zero-tension fields is that their normal components vanish on each
coordinate hyperplane. We can therefore join these calibrations across
slabs without introducing a singular part in their divergences. For
the ten-chamber example the fields of the two inactive labels have
nonzero normal components; we extend those components through the slab
and use the mean of the active fields for their tangential components.

Taking $k=q-1$ and replacing the first six coordinates in the example
by the first $k-1$ gives Theorem~\ref{thm:nonconical-intro}, by
Theorem~\ref{thm:offset} and Remark~\ref{rem:offset-nonuniqueness}.
The same argument allows independent translations in several
coordinate directions, provided at least six coordinates are left
unchanged (see Figure~\ref{fig:offset} for a section). If all opposite
chambers are kept distinct, the positive-tension construction requires
only four coordinates to remain unshifted. In both cases the signed chambers are convex; merged
chambers may be disconnected. Taking a tangent
cone at the vertex of $E^+$ in the eight-chamber example, where $E^-$ disappears, gives yet another minimizing cone, with seven chambers, which
we distinguish from all the $\mathscr H_{k,q}$ by computing its
density in Section~\ref{subsec:model-densities}.

\subsection{Minimizing cones with curved interfaces}
For a small number of chambers a different construction is suggested
by the Simons cone. Identify $\RR^8$ with $\CC^4$ and consider
\[
 z\longmapsto z_1^2+z_2^2+z_3^2+z_4^2.
\]
The inverse image of the imaginary axis is precisely the cone in
the first paragraph, and the same is true, up to a rotation, for any
line through the origin. Taking the inverse image of a planar triod
we obtain three half-cones meeting along a complex quadric. Although
each sheet lies in an area-minimizing hypersurface, this observation
alone gives no comparison with partitions which move the common
junction.

To extend the construction to an arbitrary number of chambers we use
Clifford systems \cite{FKM1981}. Let $q\ge3$, $k=q-1$ and let $P_1,\ldots,P_k$ be symmetric matrices on $\RR^d$
satisfying
\[
 P_\alpha P_\beta+P_\beta P_\alpha=2\delta_{\alpha\beta}I.
\]
The associated homogeneous quadratic map is
\begin{equation}\label{eq:Fintro}
 F:\RR^d\longrightarrow\RR^k,\qquad
 F(x)=(x\cdot P_1x,\ldots,x\cdot P_kx).
\end{equation}
For the vertices $p_1,\ldots,p_q$ of a centered regular simplex of unit
side length in $\RR^{q-1}$, set
\[
 C_i=\{y:p_i\cdot y>p_j\cdot y\text{ for all }j\ne i\},
 \qquad E_i=F^{-1}(C_i).
\]
We call $\Eq=(E_1,\ldots,E_q)$ the \emph{simplex Clifford cluster}.
Its smooth interfaces are
\begin{equation}\label{eq:sheetsintro}
 \Sigma_{ij}=\{x\ne0:p_i\cdot F(x)=p_j\cdot F(x)
 >p_l\cdot F(x)\text{ for }l\notin\{i,j\}\}.
\end{equation}
Each is a portion of a balanced Simons cone. The common junction of
all chambers is $Z=F^{-1}(0)$; it can be nonaffine, and in the Hopf
cases it consists only of the apex.

Denote by $\mathfrak D_k=d_k\NN$ the admissible dimensions of a
symmetric Clifford system with $k$ generators, where $\NN=\{1,2,\ldots\}$.
The integers $d_k$ are given by real Clifford periodicity in
Lemma~\ref{lem:representations}. All assertions below hold for every
such representation, including reducible ones.

\begin{theorem}\label{thm:three-intro}
Let $q\ge3$ and $d\in\mathfrak D_{q-1}$. The simplex Clifford cluster
$\mathcal E_d^{(q)}$ is minimizing if and only if $d\ge8$.
In every minimizing dimension it is the unique minimizer against
compact labeled BV perturbations with the same exterior data.
For $d\ge8$, every Euclidean product has the same minimality and
uniqueness properties, and its interface is Almgren minimal and not
congruent to a simplex interface.
\end{theorem}

For $3\le q\le6$ the first dimension in which this construction gives
a minimizing cluster is eight. For $7\le q\le10$ the first dimension
in which the Clifford system itself exists is sixteen.

The maps in \eqref{eq:Fintro} are quadratic harmonic morphisms.
For related constructions of minimizing hypersurfaces by means of
harmonic morphisms and Clifford systems we refer to
\cite{Riedler2026,Cui2026}. In our case the adjoint of the differential of $F$,
suitably normalized, maps the constant calibration of the simplex
to vector fields whose differences have the prescribed normal traces.
Their divergences, however, have the wrong order in each chamber.
We correct the fields while keeping their differences unchanged on
the corresponding interfaces. A first choice of the correction works
for $d\ge 2q+1+2\sqrt q$. To reach dimension eight we have to take
into account the position of $F(x)$ within each sector. In Section~\ref{sec:eight} we reduce the
remaining inequalities to signs of polynomials. The proof of
Lemma~\ref{lem:signs} includes a finite coefficient calculation,
for which we provide the supplementary program
\texttt{verify\_polynomial\_signs\_v3.py}, using exact rational
arithmetic. The supplementary files also contain independent checks
of the algebraic identities leading to these inequalities.

The necessity of the dimension bound for $d\ge4$ follows from the second variation.
In Section~\ref{sec:stability} we show that the contributions from
the triple junctions cancel, even for variations moving the junctions.
The optimal constant in the stability inequality is then determined
by the Hardy inequality on the sheets. In particular it changes sign
between dimensions six and eight.

\subsection{A Bernstein problem for clusters}
The preceding constructions leave open the first question for three
and four chambers in dimensions four through seven. In this connection
it is useful to know whether one can restrict the problem to cones.
A difficulty is that a minimizing cluster need not have a point common
to the closures of all its chambers, as the example in $\RR^7$ shows.
Our last result gives a condition at infinity which ensures the
existence of such a point.

Write $\Theta(\mathcal A,x)$ for the density of a minimizing cluster,
normalized so that a hyperplane has density one. The simplex density is
\[
 \vartheta_q=\Theta(\Sc_{q,d},0)
 =\sqrt\pi\,\mathbb E\max_{1\le i\le q}G_i,
\]
where $G_1,\ldots,G_q$ are independent standard Gaussian variables.

\begin{theorem}
\label{thm:rigidity-intro}
Let $q\ge3$ and $d\ge q-1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If an entire minimizing $q$-cluster $\mathcal A$ admits a
 simplex blow-down, then $\bigcap_i\overline{A_i}\ne\varnothing$.
\item Suppose that every conical minimizing $q$-cluster $\mathcal C$
 in $\RR^d$ satisfies $\Theta(\mathcal C,0)\ge\vartheta_q$.
 Then every entire minimizing $q$-cluster with a simplex blow-down
 is congruent to $\Sc_{q,d}$, up to relabeling.
\end{enumerate}
Consequently, classification of all conical minimizing $q$-clusters
by $\Sc_{q,d}$ is equivalent to the corresponding classification
of all entire minimizing $q$-clusters.
\end{theorem}

Indeed, on a sphere transverse to the common junction of the limiting
simplex, the normalized distances to the chambers define a map of
nonzero degree into the boundary of a simplex. The degree is preserved
under convergence to the blow-down. Hence the distances must vanish
simultaneously somewhere in the disk bounded by the sphere. At such
a point the density bound in (ii) and the monotonicity formula force
equality of the densities at zero and at infinity.
For $q=3$ the hypothesis of \textup{(ii)} holds by a theorem of
Hirsch and Marini \cite{HirschMarini2020}, so every entire minimizing
$3$-cluster with a simplex blow-down is congruent to
$\mathcal Y_d=\Sc_{3,d}$
(Corollary~\ref{cor:three-phase-rigidity}).

We give the details in Section~\ref{sec:bernstein}, where we also
collect the dimensional consequences of our examples in
Table~\ref{tab:critical}. We conclude in Section~\ref{sec:discussion}
with some open questions.

\subsection*{Acknowledgements}
The author is a member of INdAM/GNAMPA.
The author would like to thank Lia Bronsard, Michael Novack and Emanuele Paolini
for stimulating discussions on this project. 
\subsection*{AI Statement}
GPT-6.3 Astra and Claude Opus 5.5 were used in exploring technical arguments, constructing the angular profiles, checking polynomial identities and editing the manuscript. The author is responsible for the mathematical statements, proofs, computations and references.

\section{Notation and preliminary results}\label{sec:prelim}

We follow the conventions of \cite{AFP2000,Maggi2012}. We write
$B_\rho(x)$ for the open ball of radius $\rho$ centered at $x$,
$B_\rho=B_\rho(0)$, $\omega_d$ for the volume of the unit ball of
$\RR^d$, $\sigma_d=\HH^d(S^d)$, and $P(E;B)$ for the perimeter of a
set $E$ in a Borel set $B$. Throughout, $d\ge2$ is the ambient dimension, $q\ge2$ denotes the number of
chambers, and labels run over $\{1,\ldots,q\}$.

\subsection{Clusters}
\begin{definition}\label{def:cluster}
A \emph{$q$-cluster} $\mathcal X=(X_1,\ldots,X_q)$ in $\RR^d$ is a
partition, up to a Lebesgue null set, of $\RR^d$ into $q$ sets of
locally finite perimeter, called \emph{chambers}, all of which have
positive Lebesgue measure. We write
$I_{ij}=\partial^*X_i\cap\partial^*X_j$ for the reduced $i$--$j$
interface and $\nu_{ij}$ for the exterior unit normal of $X_i$ on
$I_{ij}$. The perimeter of $\mathcal X$ relative to a Borel set $B$
is
\begin{equation}\label{eq:per}
 \PP(\mathcal X;B)=\frac12\sum_{i=1}^qP(X_i;B)
 =\sum_{i<j}\HH^{d-1}(I_{ij}\cap B),
\end{equation}
so that each interface is counted once
\cite[Section~4.4]{AFP2000}. A labeled $q$-partition $\mathcal X'$ is a
\emph{compact perturbation} of $\mathcal X$ in an open set $U$ if
there is a compact set $K_0\subset U$ such that
$X_i\triangle X'_i\subset K_0$, up to null sets, for every $i$. We
say that $\mathcal X$ is \emph{minimizing in an open set
$\Omega$} if
\[
 \PP(\mathcal X;U)\le\PP(\mathcal X';U)
\]
for every bounded open set $U\Subset\Omega$ and every compact
perturbation $\mathcal X'$ of $\mathcal X$ in $U$, and that
$\mathcal X$ is \emph{minimizing} if it is minimizing in $\RR^d$.
When $\Omega=\RR^d$, it is equivalent to require the inequality
for balls $U=B_\rho(x)$ only, since any compact perturbation is
contained in a ball and the perimeter measures coincide outside $K_0$. Up to modifications on null sets, we
always assume the normalization $\overline{\partial^*X_i}=\partial
X_i$ for every $i$ \cite[Proposition~12.19]{Maggi2012}.
\end{definition}

In the literature, minimizing clusters in the above sense are often
called \emph{locally} minimizing; here we simply call them minimizing
\cite{NPT2025a}.
Competitors are labeled partitions of locally finite perimeter; their
chambers may be empty. For $d\ge2$ this gives the same notion as requiring
all competitor chambers to be nonempty: reinsert a missing label in a
small ball compactly contained in the comparison set, at perimeter cost
$O(\rho^{d-1})$, and let $\rho\downarrow0$. Finitely many missing labels
can be treated in disjoint balls, chosen small enough that the other
chambers remain nonempty. This convention permits the usual
infiltration and filling-ball comparisons without volume corrections.
All comparisons retain the labels and impose no volume constraints. By Lemma~\ref{lem:density} below, all chambers of a
minimizing cluster have infinite measure, so its total perimeter is
infinite; this is why only perimeters in bounded sets are compared.

A $q$-cluster is \emph{conical about the origin} if $\lambda X_i=X_i$ up to null sets,
for every $\lambda>0$ and every $i$. It is conical about $x_0$ if
its translate by $-x_0$ is conical about the origin. Unless a center
is specified, conical means conical about the origin. A blow-down is
an $L^1_{\mathrm{loc}}$ limit of $R_n^{-1}\mathcal X$ with
$R_n\to\infty$, with the labels fixed. The density of a $q$-cluster
$\mathcal X$ at a point $x$, when it exists, is
$\Theta(\mathcal X,x)=\lim_{\rho\downarrow0}
\PP(\mathcal X;B_\rho(x))/(\omega_{d-1}\rho^{d-1})$.

\subsection{Paired subcalibrations}
We recall the argument of Lawlor and Morgan \cite{LawlorMorgan1994}
in a form which allows the divergence of each field to depend on
the chamber. This gives a useful expression for the difference of
the two perimeters. For subcalibrations in the case of two chambers
we refer to \cite{DePhilippisPaolini2009}, and for local paired
calibrations of planar partitions to \cite{FischerHenselLauxSimon2022}.

\begin{lemma}\label{lem:paired-general}
Let $\mathcal E=(E_1,\ldots,E_q)$ be a $q$-cluster in $\RR^d$, and
let $L\subset\RR^d$ be a linear subspace of dimension at most
$d-2$. Let $\xi_1,\ldots,\xi_q\colon\RR^d\setminus L\to\RR^d$ be
locally Lipschitz vector fields, bounded on bounded sets, whose almost-everywhere divergences belong to
$L^1_{\rm loc}(\RR^d)$. Assume that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|\xi_i-\xi_j|\le1$ on $\RR^d\setminus L$ for all $i,j$;
\item $(\xi_i-\xi_j)\cdot\nu_{ij}=1$ at $\HH^{d-1}$-almost every
 point of $I_{ij}$, for all $i\ne j$;
\item $\operatorname{div}\xi_i\le\operatorname{div}\xi_j$ almost
 everywhere in $E_i$, for all $j\ne i$.
\end{enumerate}
Then, for every bounded open set $U$ and every compact perturbation
$\mathcal G=(G_1,\ldots,G_q)$ of $\mathcal E$ in $U$,
\begin{align}\label{eq:pairedabstract}
 \PP(\mathcal G;U)-\PP(\mathcal E;U)
 &=\sum_{i<j}\int_{I_{ij}^{\mathcal G}\cap U}
 \bigl[1-(\xi_i-\xi_j)\cdot\nu_{ij}^{\mathcal G}\bigr]\,\dd\HH^{d-1}\notag\\
 &\quad+\sum_{i\ne j}\int_{E_i\cap G_j\cap U}
 \bigl(\operatorname{div}\xi_j-\operatorname{div}\xi_i\bigr)\,\dd x,
\end{align}
where $I^{\mathcal G}_{ij}$ and $\nu^{\mathcal G}_{ij}$ are the
reduced interfaces and normals of $\mathcal G$. Both terms are
nonnegative. If the inequalities in \textup{(c)} are strict almost
everywhere, then $\PP(\mathcal G;U)=\PP(\mathcal E;U)$ only if
$G_i=E_i$ almost everywhere for every $i$.
\end{lemma}

\begin{proof}
\emph{Step 1: Gauss--Green formula.} Let $\psi\in C^\infty(\RR)$
vanish on $(-\infty,1]$ and equal one on $[2,\infty)$, and put
$\psi_\varepsilon(x)=\psi(\operatorname{dist}(x,L)/\varepsilon)$,
which is smooth since $\operatorname{dist}(\cdot,L)$ is smooth off
$L$. Then $|\nabla\psi_\varepsilon|\le C/\varepsilon$, and
$\nabla\psi_\varepsilon$ vanishes outside the tube
$\{\operatorname{dist}(\cdot,L)<2\varepsilon\}$, whose intersection
with a ball $B_\rho$ has measure at most $C_\rho\varepsilon^{c}$,
where $c=d-\dim L\ge2$; hence
$\|\nabla\psi_\varepsilon\|_{L^1(B_\rho)}\le
C_\rho\varepsilon^{c-1}\to0$. Let $G$ be a set of locally finite
perimeter and $\varphi\in C^1_c(\RR^d)$. The compactly supported
field $\psi_\varepsilon\varphi\xi_i$, extended by zero near $L$,
is Lipschitz, because $\xi_i$ is Lipschitz on the compact set
$\spt\varphi\cap\{\operatorname{dist}(\cdot,L)\ge\varepsilon\}$. Its smooth mollifications converge uniformly, with
divergences converging in $L^1$, so the Gauss--Green formula passes
to this field and gives
\[
 \int_G\bigl(\psi_\varepsilon\varphi\operatorname{div}\xi_i
 +\psi_\varepsilon\xi_i\cdot\nabla\varphi
 +\varphi\xi_i\cdot\nabla\psi_\varepsilon\bigr)\,\dd x
 =\int_{\partial^*G}\psi_\varepsilon\varphi\,\xi_i\cdot\nu_G
 \,\dd\HH^{d-1}.
\]
As $\varepsilon\downarrow0$, the left-hand side converges by
dominated convergence and by the $L^1$ bound on
$\nabla\psi_\varepsilon$. Since $\dim L\le d-2$, we have
$\HH^{d-1}(L)=0$, so $\psi_\varepsilon\to1$ almost everywhere with
respect to $\HH^{d-1}\llcorner\partial^*G$, and the right-hand side
converges by bounded convergence. Therefore
\begin{equation}\label{eq:GG}
 \int_G\bigl(\varphi\operatorname{div}\xi_i
 +\xi_i\cdot\nabla\varphi\bigr)\,\dd x
 =\int_{\partial^*G}\varphi\,\xi_i\cdot\nu_G\,\dd\HH^{d-1}.
\end{equation}

\emph{Step 2: comparison.} Let $K_0\subset U$ be a compact set
containing all symmetric differences $G_i\triangle E_i$, and choose
$\varphi\in C^1_c(U)$ equal to one on a neighborhood of $K_0$. Apply
\eqref{eq:GG} to $G_i$ and to $E_i$ and subtract. Since
$\mathbf 1_{G_i}-\mathbf 1_{E_i}$ is supported in $K_0$ and
$\varphi=1$ on a neighborhood of $K_0$, the bulk terms reduce to
$\int(\mathbf 1_{G_i}-\mathbf 1_{E_i})\operatorname{div}\xi_i$. The
reduced boundaries of $G_i$ and $E_i$, with their normals, coincide
in the open set $\RR^d\setminus K_0$, so the boundary terms reduce to
integrals over $K_0$. Summing over $i$, and using that
$\HH^{d-1}$-almost every point of $\bigcup_i\partial^*G_i$ belongs to
exactly two reduced boundaries, with opposite normals
\cite[Section~4.4]{AFP2000}, we obtain
\[
 \sum_{i<j}\int_{I^{\mathcal G}_{ij}\cap K_0}
 (\xi_i-\xi_j)\cdot\nu^{\mathcal G}_{ij}
 -\sum_{i<j}\int_{I_{ij}\cap K_0}(\xi_i-\xi_j)\cdot\nu_{ij}
 =\sum_i\int\bigl(\mathbf 1_{G_i}-\mathbf 1_{E_i}\bigr)
 \operatorname{div}\xi_i.
\]
By (b), the second sum on the left equals $\PP(\mathcal E;K_0)$.
Writing $\mathbf 1_{G_j}=\sum_i\mathbf 1_{E_i\cap G_j}$ and
$\mathbf 1_{E_i}=\sum_j\mathbf 1_{E_i\cap G_j}$ almost everywhere,
the right-hand side equals the second line of
\eqref{eq:pairedabstract}; all the sets $E_i\cap G_j$ with $i\ne j$
lie in $K_0$ up to null sets, so the integrals are finite. Finally
$\PP(\mathcal G;U)-\PP(\mathcal E;U)=\PP(\mathcal G;K_0)
-\PP(\mathcal E;K_0)$, and on $I^{\mathcal G}_{ij}\cap(U\setminus
K_0)=I_{ij}\cap(U\setminus K_0)$ the integrand of the first line of
\eqref{eq:pairedabstract} vanishes by (b). This proves
\eqref{eq:pairedabstract}.

By (a) and $\HH^{d-1}(L)=0$, the surface integrand is nonnegative
$\HH^{d-1}$-almost everywhere on $I^{\mathcal G}_{ij}$, and by (c)
the bulk integrand is nonnegative. If the inequalities in (c) are
strict and the left-hand side vanishes, then
$|E_i\cap G_j\cap U|=0$ for all $i\ne j$; since both $\mathcal E$
and $\mathcal G$ are partitions, $G_i=E_i$ almost everywhere.
\end{proof}

\subsection{Simplex clusters}\label{sec:simplex}
For $q\ge2$, let $p_1,\ldots,p_q\in\RR^{q-1}$ be the vertices of a
regular simplex centered at the origin with side length one, so that
\begin{equation}\label{eq:simplex}
 p_i\cdot p_j=\begin{cases}\dfrac{q-1}{2q},&i=j,\\[2mm]
 -\dfrac1{2q},&i\ne j,\end{cases}
 \qquad \sum_{i=1}^qp_i=0,\qquad |p_i-p_j|=1\ (i\ne j).
\end{equation}
Let $C_i=\{y\in\RR^{q-1}:p_i\cdot y>p_j\cdot y\text{ for all }
j\ne i\}$. For $d\ge q-1$, write $\RR^d=\RR^{q-1}\times\RR^{d-q+1}$
and define the \emph{simplex cluster}
\[
 \Sc_{q,d}=\bigl(C_1\times\RR^{d-q+1},\ldots,
 C_q\times\RR^{d-q+1}\bigr).
\]
The set of points belonging to the closures of all chambers is the
\emph{spine} $\{0\}\times\RR^{d-q+1}$. We write
$\mathcal Y_d=\Sc_{3,d}$ and $\mathcal T_d=\Sc_{4,d}$; their
interfaces are $Y\times\RR^{d-2}$ and $T\times\RR^{d-3}$, where $Y$
is the planar $120^\circ$ triod and $T$ is the cone over the edges
of a regular tetrahedron. The density of $\mathcal Y_d$ at the
origin is $\Theta_Y=3/2$.

\begin{lemma}\label{lem:simplex-min}
For $q\ge2$ and $d\ge q-1$, the cluster $\Sc_{q,d}$ is minimizing.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:paired-general} with $L=\{0\}$ and the constant
fields $\xi_i=-(p_i,0)$. Then $|\xi_i-\xi_j|=1$, and on the face
between the $i$-th and $j$-th chambers the exterior normal of the
$i$-th chamber is $-(p_i-p_j,0)=\xi_i-\xi_j$. The divergences
vanish. This is the paired calibration of Lawlor--Morgan
\cite{LawlorMorgan1994}.
\end{proof}

\subsection{Almgren-minimal sets}
\begin{definition}\label{def:almgren}
Let $\Lambda\subset\RR^d$ be a closed set such that
$\HH^{d-1}\llcorner\Lambda$ is locally finite and
$\Lambda=\spt(\HH^{d-1}\llcorner\Lambda)$. We say that $\Lambda$ is
\emph{Almgren minimal} if
\[
 \HH^{d-1}(\Lambda\cap Q)\le\HH^{d-1}(\Phi(\Lambda)\cap Q)
\]
for every compact convex set $Q$ with nonempty interior and every
Lipschitz map $\Phi\colon\RR^d\to\RR^d$ such that
$\Phi=\mathrm{id}$ on $\RR^d\setminus Q$ and $\Phi(Q)\subset Q$.
\end{definition}

Several variants of this definition appear in the literature
\cite{Almgren1976,David2009,Liang2024}; the condition
$\Phi(Q)\subset Q$ is used in the proof of Lemma~\ref{lem:separation}.

\subsection{Background on minimizing clusters}
We collect the properties of minimizing clusters needed in the
paper. All of them are standard; the only point to be stressed is
that, since the comparison inequality in
Definition~\ref{def:cluster} contains no lower-order term, the
estimates hold at every scale, with constants depending only on $d$
and $q$. In the rest of this section $\mathcal X$ denotes a
minimizing $q$-cluster in $\RR^d$.

\begin{lemma}\label{lem:infiltration}
There exists $\varepsilon_{d,q}>0$ such that, if
$J\subset\{1,\ldots,q\}$, $x\in\RR^d$, $\rho>0$ and
\[
 \Bigl|B_\rho(x)\cap\bigcup_{i\in J}X_i\Bigr|\le
 \varepsilon_{d,q}\rho^d,
\]
then $|B_{\rho/2}(x)\cap X_i|=0$ for every $i\in J$.
\end{lemma}
\begin{proof}
The infiltration lemma is due to Leonardi \cite{Leonardi2001}; see
also \cite{White1996}. Its proof in \cite[Lemma~30.2]{Maggi2012}
applies verbatim once the steps restoring the volume constraints are
omitted, and since there is no error term in the minimality
inequality, the conclusion holds for every $\rho>0$.
\end{proof}

\begin{lemma}\label{lem:density}
There exists $c_{d,q}\in(0,1/2)$ such that, for every $i$, every
$x\in\partial X_i$ and every $\rho>0$,
\begin{align}
 c_{d,q}\omega_d\rho^d&\le|X_i\cap B_\rho(x)|
 \le(1-c_{d,q})\omega_d\rho^d,
 \label{eq:volden}\\
 c_{d,q}\rho^{d-1}&\le\PP(\mathcal X;B_\rho(x))\le
 \rho^{d-1}/c_{d,q}.
 \label{eq:perden}
\end{align}
As a consequence:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\HH^{d-1}(\partial X_i\setminus\partial^*X_i)=0$ for every $i$;
\item every chamber has infinite measure;
\item up to null sets, the chambers can be chosen open, so that
 $\RR^d=X_1\sqcup\cdots\sqcup X_q\sqcup K$, where
 $K=\bigcup_i\partial X_i$ is closed and is the support of the
 interface measure;
\item if a ball $B$ does not meet $X_i$, then it does not meet
 $\partial X_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
The volume estimates \eqref{eq:volden} follow from
Lemma~\ref{lem:infiltration} and the normalization, as in
\cite[Section~30.2]{Maggi2012}. The lower perimeter bound follows from
the lower volume bound and the relative isoperimetric inequality. The
upper perimeter bound follows by testing the minimality of
$\mathcal X$ against the cluster obtained by filling
$B_{\rho-\delta}(x)$ with a single chamber. By \eqref{eq:volden},
every point of $\partial X_i$ belongs to the essential boundary of
$X_i$, and (i) follows from Federer's theorem. Each $\partial X_i$ is
nonempty, since otherwise $X_i$ would be open and closed, hence empty
or equal to $\RR^d$. Fixing $x\in\partial X_i$ and letting
$\rho\to\infty$ in \eqref{eq:volden} gives (ii). For (iii), replace
$X_i$ by the set of points having a neighborhood which is contained
in $X_i$ up to a null set, and use \eqref{eq:volden}. Finally, (iv)
follows from the lower bound in \eqref{eq:volden}.
\end{proof}

From now on we always assume that the chambers are open, as in (iii),
and we call $K$ the \emph{interface} of $\mathcal X$.

\begin{lemma}\label{lem:compactness}
Let $\mathcal X_n$ be minimizing $q$-clusters in $\RR^d$. Up to a
subsequence, $\mathbf 1_{X_{n,i}}\to\mathbf 1_{X_i}$ in
$L^1_{\rm loc}(\RR^d)$ for every $i$, where $(X_1,\ldots,X_q)$ is a
partition of $\RR^d$. If $|X_i|>0$ for every $i$, then
$\mathcal X=(X_1,\ldots,X_q)$ is a minimizing $q$-cluster, and
$\HH^{d-1}\llcorner K_n\overset{*}{\rightharpoonup}
\HH^{d-1}\llcorner K$, where $K_n$ and $K$ are the interfaces of
$\mathcal X_n$ and $\mathcal X$.
\end{lemma}
\begin{proof}
The local perimeter bound in \eqref{eq:perden} and BV compactness
give the first assertion by a diagonal argument. Suppose now that
all the limiting chambers have positive measure. Given a compact
perturbation $\mathcal G$ of $\mathcal X$, take $R$ large enough
that $\mathcal G=\mathcal X$ outside $B_R$. Passing to a further
subsequence, we may assume that the local $L^1$ errors are summable
on every fixed ball. By slicing, for almost every $s>R$ the traces
of $\mathcal X_n$ on $\partial B_s$ converge in $L^1$ to those of
$\mathcal X$, and none of the perimeter measures charges the sphere.
Using $\mathcal G$ inside $B_s$ and $\mathcal X_n$ outside, comparing
in a slightly larger ball and cancelling the common perimeter outside
$\overline{B_s}$, we obtain
\[
 \PP(\mathcal X_n;B_s)\le \PP(\mathcal G;B_s)
 +\tfrac12\sum_i\int_{\partial B_s}
 |\mathbf1_{X_{n,i}}-\mathbf1_{X_i}|\,\dd\HH^{d-1}.
\]
The last term tends to zero, so lower semicontinuity proves
minimality. Taking $\mathcal G=\mathcal X$ gives convergence of
the masses on almost every such ball. Every weak limit of the
perimeter measures dominates the perimeter measure of $\mathcal X$
by lower semicontinuity and hence equals it, by exhaustion with
these balls chosen also to be continuity sets of the weak limit.
The argument applies to every subsequence. Lemma~\ref{lem:density}(i)
identifies the perimeter measures with the stated interface measures.
\end{proof}

\begin{lemma}\label{lem:monotonicity}
For every $x\in\RR^d$ and $0<\rho<R$,
\begin{equation}\label{eq:monot}
 \frac{\PP(\mathcal X;B_R(x))}{R^{d-1}}
 -\frac{\PP(\mathcal X;B_\rho(x))}{\rho^{d-1}}
 =\sum_{i<j}\int_{I_{ij}\cap(B_R(x)\setminus B_\rho(x))}
 \frac{((z-x)\cdot\nu_{ij}(z))^2}{|z-x|^{d+1}}\,\dd\HH^{d-1}(z).
\end{equation}
In particular the density $\Theta(\mathcal X,x)$ exists for every
$x$, and the limit
\[
 \Theta(\mathcal X,\infty)=\lim_{R\uparrow\infty}
 \frac{\PP(\mathcal X;B_R(x))}{\omega_{d-1}R^{d-1}}
\]
exists and does not depend on $x$. Moreover:
\begin{enumerate}[label=\textup{(\roman*)}]
\item for every sequence $R_n\to\infty$, a subsequence of
 $\mathcal X/R_n$ converges in $L^1_{\rm loc}$ to a conical
 minimizing $q$-cluster $\mathcal X_\infty$ with all $q$ chambers,
 and $\Theta(\mathcal X_\infty,0)=\Theta(\mathcal X,\infty)$; the
 limit along a given subsequence does not change if
 $\mathcal X/R_n$ is replaced by $(\mathcal X-x)/R_n$;
\item if $x\in\bigcap_i\partial X_i$ and $\rho_n\to0$, a subsequence
 of $(\mathcal X-x)/\rho_n$ converges in $L^1_{\rm loc}$ to a conical
 minimizing $q$-cluster $\mathcal C$ with all $q$ chambers, and
 $\Theta(\mathcal C,0)=\Theta(\mathcal X,x)$;
\item if $\Theta(\mathcal X,x)=\Theta(\mathcal X,\infty)$ for some
 $x$, then $\mathcal X-x$ is conical.
\end{enumerate}
\end{lemma}
\begin{proof}
Testing the minimality of $\mathcal X$ against its images under
one-parameter families of diffeomorphisms shows that the interface
varifold is stationary, and \eqref{eq:monot} is the monotonicity
identity \cite[\S17]{Simon1983}, written with \eqref{eq:per} and
Lemma~\ref{lem:density}(i). The inclusions
$B_{R-|x-x'|}(x')\subset B_R(x)\subset B_{R+|x-x'|}(x')$ show that
the limit at infinity does not depend on the center, and since
$(\mathcal X-x)/R_n$ and $\mathcal X/R_n$ differ by the translation
$x/R_n\to0$, they have the same $L^1_{\rm loc}$ limits.

For (i), fix $x_i\in\partial X_i$. By \eqref{eq:volden}, for
$R>|x_i|$ we have $|X_i\cap B_R|\ge c_{d,q}\omega_d(R-|x_i|)^d$, so
every chamber of a limit of $\mathcal X/R_n$ has measure at least
$c_{d,q}\omega_d$ in $B_1$. The same argument, with center $x$,
applies to (ii). By Lemma~\ref{lem:compactness}, the limits are
minimizing $q$-clusters and the interface measures converge, so the
densities of the limits are $\Theta(\mathcal X,\infty)$ and
$\Theta(\mathcal X,x)$, respectively; by \eqref{eq:monot} the density
ratios of the limits are constant, and the limits are conical.
Finally, under the assumption of (iii) the left-hand side of
\eqref{eq:monot} vanishes for all $0<\rho<R$, so that
$(z-x)\cdot\nu_{ij}(z)=0$ for $\HH^{d-1}$-a.e.\ $z\in I_{ij}$. Hence
$D\mathbf 1_{X_i}$ annihilates the radial field centered at $x$.
In polar coordinates about $x$, testing this distributional identity
on products of smooth angular functions and radial functions supported
in $(0,\infty)$ shows that the radial distributional derivative of
$\mathbf1_{X_i}(x+r\omega)$ vanishes for almost every $\omega$.
Thus this function is independent of $r$ almost everywhere, and
$X_i-x$ is a cone up to a null set.
\end{proof}

In (ii) the assumption that $x$ belongs to the boundary of all
chambers is necessary: a chamber whose boundary does not contain $x$
disappears in the blow-up.

\begin{lemma}\label{lem:separation}
If $\mathcal X$ is a minimizing $q$-cluster in $\RR^d$, its
interface $K$ is Almgren minimal in the sense of
Definition~\ref{def:almgren}.
\end{lemma}
\begin{proof}
We first record a useful consequence of minimality. Let $\Lambda$
be a closed set of locally finite $\HH^{d-1}$-measure which agrees
with $K$ outside a compact set $Q$. Suppose that each component of
$\RR^d\setminus\Lambda$ meets at most one of the sets $X_i\setminus Q$.
Then
\begin{equation}\label{eq:sepchain}
 \HH^{d-1}(K\cap Q)\le\HH^{d-1}(\Lambda\cap Q).
\end{equation}
Indeed, give each component the label of the chamber it meets
outside $Q$, choosing an arbitrary label if it is contained in $Q$.
The union $G_i$ of the components labeled $i$ is open and
$\partial G_i\subset\Lambda$. Hence $G_i$ has locally finite
perimeter by Federer's criterion \cite[Section~4.5]{Federer1969}.
Since $\Lambda$ is Lebesgue-null, the $G_i$ form a partition
up to a null set and agree with the $X_i$ outside $Q$.
For any ball $U$ containing $Q$ in its interior we obtain
\[
 \HH^{d-1}(K\cap U)=\PP(\mathcal X;U)
 \le\PP(\mathcal G;U)\le\HH^{d-1}(\Lambda\cap U).
\]
Here we used Lemma~\ref{lem:density} and counted each reduced
interface once. Canceling the common contribution outside $Q$
gives \eqref{eq:sepchain}.

Now let $Q,\Phi$ be as in Definition~\ref{def:almgren} and set
$\Lambda=\Phi(K)$. This set is closed since $\Phi$ is proper, and
has locally finite $\HH^{d-1}$-measure since $\Phi$ is Lipschitz
and is the identity off $Q$. As $\Phi(Q)\subset Q$, the two sets
$K$ and $\Lambda$ agree outside $Q$.

Suppose that a path in $\RR^d\setminus\Lambda$ joins
$y\in X_i\setminus Q$ to $z\in X_j\setminus Q$, with $i\ne j$.
Take a ball $B$ containing both the path and $Q$ in its interior.
Since
\[
 \Phi(\partial(X_i\cap B))\subset\Lambda\cup\partial B,
\]
the Brouwer degree $\deg(\Phi,X_i\cap B,\cdot)$ is constant along
the path. At $y$ it equals one, because $y$ is its own unique
preimage and $\Phi$ equals the identity near $y$. At $z$ it is
zero, since $z$ has no preimage in $X_i\cap B$. This contradiction
proves the required separation, as the components of an open set
in Euclidean space are path connected. We conclude by
\eqref{eq:sepchain}.
\end{proof}

\section{Clifford cones}\label{sec:geometry}

The quadratic maps we shall use have the property that, away from the
origin, their differentials are similarities on the orthogonal
complement of their kernels. In particular the angles between the
sheets of the simplex are preserved. For comparison, the constructions
in \cite{Liang2024,HuangLiangZhang2026} use products of minimal sets.

\subsection{Clifford systems}
Let $k\ge2$. A \emph{Clifford system} on $\RR^d$ is a $k$-tuple
$(P_1,\ldots,P_k)$ of real symmetric $d\times d$ matrices such that
\begin{equation}\label{eq:clifford}
 P_\alpha P_\beta+P_\beta P_\alpha=2\delta_{\alpha\beta}I
 \qquad(1\le\alpha,\beta\le k).
\end{equation}
For $a\in\RR^k$ we put $P_a=\sum_\alpha a_\alpha P_\alpha$, and we
consider the quadratic map and the vector fields
\begin{equation}\label{eq:F}
 F(x)=\bigl(x\cdot P_1x,\ldots,x\cdot P_kx\bigr),\qquad
 F_a(x)=a\cdot F(x)=x\cdot P_ax,\qquad
 V_a(x)=\frac{P_ax}{|x|}\quad(x\ne0).
\end{equation}

\begin{lemma}\label{lem:cliff}
Let $(P_1,\ldots,P_k)$ be a Clifford system on $\RR^d$, and put
$r=|x|$. Then, for all $a,b\in\RR^k$ and $x\ne0$,
\begin{gather}
 P_aP_b+P_bP_a=2(a\cdot b)I,\qquad \operatorname{tr}P_a=0,
 \qquad \Delta F_\alpha=0,\label{eq:cliff1}\\
 \nabla F_a=2P_ax,\qquad V_a\cdot V_b=a\cdot b,\qquad
 |F(x)|\le r^2.\label{eq:cliff2}
\end{gather}
In particular $F$ is a submersion on $\RR^d\setminus\{0\}$, and
$d$ is even. For every unit vector $a$, the cone $\{F_a=0\}$ is the
image under an orthogonal map of the balanced Simons cone
\[
 \mathbf C_d=\bigl\{(\zeta,\eta)\in\RR^{d/2}\times\RR^{d/2}:
 |\zeta|=|\eta|\bigr\}.
\]
Finally, $F(\RR^d)=\RR^k$.
\end{lemma}

\begin{proof}
The first identity in \eqref{eq:cliff1} follows from
\eqref{eq:clifford} by bilinearity. For $\beta\ne\alpha$ we have
$P_\alpha=-P_\beta P_\alpha P_\beta$ with $P_\beta^{-1}=P_\beta$, so
$\operatorname{tr}P_\alpha=-\operatorname{tr}P_\alpha=0$; hence
$\operatorname{tr}P_a=0$ and $\Delta F_\alpha=2\operatorname{tr}
P_\alpha=0$. The gradient formula is immediate, and
$V_a\cdot V_b=x\cdot P_aP_bx/r^2=a\cdot b$ by symmetrization. For a
unit vector $a$, $P_a$ is a symmetric involution with trace zero,
hence has eigenvalues $\pm1$, each of multiplicity $d/2$; in an
orthonormal eigenbasis $F_a=|\zeta|^2-|\eta|^2$, which proves the
statement on $\{F_a=0\}$ and gives $|F_a(x)|\le r^2$. Taking
$a=F(x)/|F(x)|$ yields $|F(x)|\le r^2$. The gradients
$\nabla F_\alpha=2P_\alpha x$ are pairwise orthogonal with length
$2r$, so $F$ is a submersion off the origin.
To prove surjectivity, fix $a\in S^{k-1}$. As $P_a$ is a
symmetric involution with both eigenspaces nontrivial, choose
$x\in S^{d-1}$ such that $P_ax=x$. Then
$1=a\cdot F(x)\le |F(x)|\le1$ by \eqref{eq:cliff2}; equality
in Cauchy--Schwarz gives $F(x)=a$. Thus $F(S^{d-1})$ contains
$S^{k-1}$, and homogeneity of degree two gives $F(\RR^d)=\RR^k$.
\end{proof}

\begin{lemma}\label{lem:representations}
For every integer $k\ge2$ there exist real symmetric Clifford
systems with $k$ generators. The set $\mathfrak D_k$ of their
representation dimensions consists of the positive multiples of
the irreducible real representation dimension $d_k$. More precisely,
writing $k=8a+r$, $0\le r\le7$, one has
\begin{equation}\label{eq:clifford-periodicity}
 d_{8a+r}=16^a d_r,\qquad
 (d_0,d_1,\ldots,d_7)=(1,1,2,4,8,8,16,16).
\end{equation}
In particular,
\[
\begin{array}{c|rrrrrrrrr}
 k&2&3&4&5&6&7&8&9&10\\\hline
 d_k&2&4&8&8&16&16&16&16&32.
\end{array}
\]
\end{lemma}
\begin{proof}
Existence in some finite dimension can be seen without invoking the
classification: take the left regular representation of the real
Clifford algebra with $k$ generators satisfying $e_a^2=1$ and
$e_ae_b=-e_be_a$. In its standard monomial basis the left
multiplication matrices are signed permutations, self-adjoint
involutions and satisfy the Clifford relations. Direct sums give
arbitrarily large dimensions. The real eightfold periodicity
$\mathrm{Cl}_{k+8,0}\simeq\mathrm{Cl}_{k,0}\otimes
M_{16}(\RR)$ gives $d_{k+8}=16d_k$ and
\eqref{eq:clifford-periodicity}. In the nonsimple cases the two
inequivalent irreducible modules have the same real dimension;
thus every representation dimension is a multiple of $d_k$, and
all positive multiples occur by taking direct sums. To realize each
module by symmetric matrices, average a scalar product over the finite
group of signed products of generators. The generators are then
orthogonal involutions, hence self-adjoint.
See \cite{FKM1981} for the real Clifford-algebra classification.
\end{proof}

\begin{example}\label{ex:clifford}
\emph{(i) Three phases.} Let $\RR^d=\CC^n=\RR^n\times\RR^n$, $d=2n$,
with $z=\zeta+i\eta$. Then $F^{(3)}(z)=\sum_az_a^2$ corresponds to
$F_1=|\zeta|^2-|\eta|^2$ and $F_2=2\zeta\cdot\eta$, that is, to the
Clifford system
\[
 P_1=\begin{pmatrix}I&0\\0&-I\end{pmatrix},\qquad
 P_2=\begin{pmatrix}0&I\\I&0\end{pmatrix}.
\]
In complex notation $P_1z=\overline z$ and $P_2z=i\overline z$.

\emph{(ii) Four phases.} Let $\RR^d=\CC^m\times\CC^m$, $d=4m$, and
take the Hermitian product $\langle u,v\rangle=\sum_au_a\overline
v_a$, linear in the first argument; another convention only changes
the sign of the second component of $F^{(4)}$, which is a target
isometry. The map
\[
 F^{(4)}(u,v)=
 (2\operatorname{Re}\langle u,v\rangle,2\operatorname{Im}\langle u,v\rangle,
 |u|^2-|v|^2)
\]
corresponds to
\[
 P_1(u,v)=(v,u),\qquad P_2(u,v)=(iv,-iu),\qquad P_3(u,v)=(u,-v),
\]
which are symmetric for the real scalar product and satisfy
\eqref{eq:clifford}. For $m=1$ one checks that
$|F^{(4)}(x)|=|x|^2$.

\emph{(iii) Five phases.} Identify $\RR^8=\mathbb H\oplus\mathbb H$ with the
real basis $(1,\mathbf i,\mathbf j,\mathbf k)$ of each quaternionic
summand. Write $R_{\mathbf i},R_{\mathbf j}$ for the real
$4\times4$ matrices of right multiplication by the indicated
quaternionic units, explicitly
\[
R_{\mathbf i}=\begin{pmatrix}
0&-1&0&0\\1&0&0&0\\0&0&0&1\\0&0&-1&0
\end{pmatrix},\qquad
R_{\mathbf j}=\begin{pmatrix}
0&0&-1&0\\0&0&0&-1\\1&0&0&0\\0&1&0&0
\end{pmatrix}.
\]
With $I=I_4$ and $O=0_4$, set
\begin{equation}\label{eq:quaternion-matrices}
P_1=\begin{pmatrix}I&O\\O&-I\end{pmatrix},\quad
P_2=\begin{pmatrix}O&I\\I&O\end{pmatrix},\quad
P_3=\begin{pmatrix}O&R_{\mathbf i}^T\\R_{\mathbf i}&O\end{pmatrix},\quad
P_4=\begin{pmatrix}O&R_{\mathbf j}^T\\R_{\mathbf j}&O\end{pmatrix}.
\end{equation}
These are symmetric and satisfy \eqref{eq:clifford}: the last two
are skew off diagonal because $R_{\mathbf i}^T=-R_{\mathbf i}$,
$R_{\mathbf j}^T=-R_{\mathbf j}$ and
$R_{\mathbf i}R_{\mathbf j}=-R_{\mathbf j}R_{\mathbf i}$.
Taking $m$ copies of this system gives $d=8m$. For $(u,v)\in\mathbb H^2$
the associated map is
\begin{equation}\label{eq:Ffive}
F^{(5)}(u,v)=\bigl(|u|^2-|v|^2,\ 2u\cdot v,\
2(R_{\mathbf i}u)\cdot v,\ 2(R_{\mathbf j}u)\cdot v\bigr),
\end{equation}
where the dots are real inner products. The relations
\eqref{eq:clifford} for \eqref{eq:quaternion-matrices} can be checked
by direct integer matrix multiplication.

\emph{(iv) Six phases.} On $\mathbb H^2$, append to
\eqref{eq:quaternion-matrices} the fifth generator
\[
 P_5=\begin{pmatrix}O&R_{\mathbf k}^T\\R_{\mathbf k}&O\end{pmatrix},
 \qquad R_{\mathbf k}=R_{\mathbf j}R_{\mathbf i},
\]
where $R_{\mathbf k}$ is right multiplication by $\mathbf k$.
The matrix $P_5$ anticommutes with the first four generators. Here $|F(x)|=|x|^2$: this
is the quaternionic Hopf map. Its direct sums give
Clifford systems with five generators in dimensions divisible by eight.
\end{example}

\begin{remark}\label{rem:equivariance}
Target rotations lift to ambient orthogonal transformations through
the Spin action. Indeed, conjugation by $P_a$, for $|a|=1$, sends
$P_b$ to $P_{2(a\cdot b)a-b}$, and products of two such conjugations
generate the target rotation group. The position of the regular simplex
therefore does not affect the cluster up to an ambient isometry and
relabeling: an orientation-reversing target isometry can first be
composed with an odd permutation of the simplex vertices. We do not
require every target reflection to lift in a fixed representation. The construction and all analytic identities below are
valid for any Clifford system, including reducible representations.
\end{remark}

\subsection{The cones and their strata}
Fix $q\ge3$, $k=q-1$, $d\in\mathfrak D_k$ with $d\ge4$,
a Clifford system and a unit-side regular simplex in the target.
Using \eqref{eq:F}, the chambers and interface are
\begin{equation}\label{eq:cones}
 E_i=F^{-1}(C_i),\qquad \Eq=(E_1,\ldots,E_q),\qquad
 \Kq=\bigcup_i\partial E_i,\qquad Z=F^{-1}(0).
\end{equation}
The smooth sheets $\Sigma_{ij}$ are given by
\eqref{eq:sheetsintro}.
For $m=2,\ldots,q$, let $J_m$ be the points outside the origin
where \emph{exactly} $m$ distinct chambers have the point in their
closures. The simplex fan has strata where precisely $m$ sectors
meet, of codimension $m-1$, and the submersion property gives
\[
 J_m\text{ smooth of codimension }m-1\text{ in }\RR^d,
 \qquad J_q=Z\setminus\{0\}.
\]
The $J_m$ are possibly empty, relatively open smooth strata, with
closures attached to higher-multiplicity strata; $J_3$ will also be
denoted by $J$. In the Hopf cases, $J_q=\varnothing$.
Each $J_m$ for $m\ge4$ has codimension $m-2\ge2$ inside each
adjacent sheet. This stratification is the only finiteness input
needed in the cutoff argument for second variation.

\begin{lemma}\label{lem:geometry}
We have the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Eq$ is a conical $q$-cluster with open chambers and
 $\partial E_i=F^{-1}(\partial C_i)$; its perimeter is
 $\PP(\Eq;B)=\sum_{i<j}\HH^{d-1}(\Sigma_{ij}\cap B)$ for every
 Borel set $B$.
\item Along $\Sigma_{ij}$, with $a=p_i-p_j$,
 \begin{equation}\label{eq:curvature}
 \nu_{ij}=-V_a,\qquad H_{ij}=0,\qquad
 |A_{ij}|^2=\frac{d-2}{|x|^2},
 \end{equation}
 and $\Sigma_{ij}$ is an open subset of $\{F_a=0\}$.
\item $J$ is a smooth $(d-2)$-dimensional cone. Along $J$ exactly
 three sheets meet, their normals sum to zero and form angles of
 $120^\circ$, and the inner conormal $\mu$ of each of them satisfies
 $A_{ij}(\mu,\mu)=0$, where $A_{ij}$ is the second fundamental form
 of the sheet.
\item If $d>2k-2$, the zero fibre $Z\setminus\{0\}$ is a
 nonempty smooth cone of codimension $k$. If $d>2k$, $Z$ is not a
 linear subspace. For every admissible $d\ge4$ and every $h\ge0$,
 $\Eq\times\RR^h$ is not congruent to $\Sc_{q,d+h}$.
\item The interface varifold of $\Eq$ is stationary.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{lem:cliff}, $F$ is a submersion on
$\RR^d\setminus\{0\}$ whose image contains $\RR^k\setminus\{0\}$, and
it is homogeneous of degree two. Hence each $E_i$ is an open
nonempty cone, the preimage of the closure of $C_i$ is the closure of
$E_i$ away from the origin, and $\Kq\setminus\{0\}$ is the preimage
of the interface of $\Sc_{q,q-1}$, a finite union of conical faces, smooth up to their boundaries
away from intersections of higher multiplicity. It follows that the chambers have
locally finite perimeter, that $\Kq$ is Lebesgue-null, and that the
reduced interfaces coincide with the sheets up to
$\HH^{d-1}$-null sets.

(ii) Write $t_i-t_j=F_a/|x|^2$, with $t_l=p_l\cdot F/|x|^2$. Near a
point of $\Sigma_{ij}$, the chamber $E_i$ is the set $\{F_a>0\}$,
whose exterior unit normal is $-\nabla F_a/|\nabla F_a|=-V_a$, since
$|a|=1$. Up to sign, the mean curvature of the level set is
$\operatorname{div}V_a=\operatorname{tr}P_a/r-x\cdot P_ax/r^3
=-F_a/r^3$, which vanishes on the sheet. In the eigenbasis of $P_a$ the sheet is an open subset of
$\mathbf C_d$, the cone over
$S^{d/2-1}(1/\sqrt2)\times S^{d/2-1}(1/\sqrt2)$, whose nonzero
principal curvatures at distance $r$ from the origin are $\pm1/r$,
each with multiplicity $d/2-1$. This proves \eqref{eq:curvature}.

(iii) $J$ is the preimage under the submersion $F$ of the
relative interiors of the codimension-two cones of the simplex fan,
hence a smooth (possibly disconnected) cone of dimension $d-2$. At a point of $J$ where the chambers $i,j,l$ meet,
the normals $\nu_{ij},\nu_{jl},\nu_{li}$ equal $-V_a$ for the three
unit vectors $a=p_i-p_j,p_j-p_l,p_l-p_i$, which sum to zero and have
pairwise scalar products $-1/2$ by \eqref{eq:simplex}. Since $a\mapsto
V_a$ is a linear isometry by \eqref{eq:cliff2}, the normals sum to
zero and meet at $120^\circ$.

For the conormal, fix $x\in J$ and a sheet $\Sigma_{ij}$ adjacent to
$x$, and let $a=p_i-p_j$. In the target, the face separating $C_i$ from $C_j$ lies in
the hyperplane $\{a\cdot y=0\}$, and its regular triple-junction
boundary has codimension one inside this face. Choose $\vartheta$ to be
the inward unit conormal to this boundary within the face; thus
$\vartheta\perp a$ and $\vartheta\cdot F(x)=0$ (for $q=3$ the triple junction is
$F(x)=0$ and $\vartheta$ spans the appropriate ray). Using \eqref{eq:clifford} in the form
$x\cdot P_\alpha P_\vartheta x=\vartheta_\alpha|x|^2$ and
$P_\vartheta P_\alpha P_\vartheta=-P_\alpha+2\vartheta_\alpha P_\vartheta$, we get for $\lambda\in\RR$
\begin{equation}\label{eq:straightline}
 F(x+\lambda P_\vartheta x)=(1-\lambda^2)F(x)
 +2\lambda\bigl(|x|^2+\lambda F_\vartheta(x)\bigr)\vartheta
 =(1-\lambda^2)F(x)+2\lambda|x|^2\vartheta,
\end{equation}
because $F_\vartheta(x)=\vartheta\cdot F(x)=0$. For small $\lambda>0$ the right-hand
side lies in the relative interior of the face, so the straight
segment $\{x+\lambda P_\vartheta x:0<\lambda<\lambda_0\}$ is contained in
$\Sigma_{ij}$. Its direction $\mu=P_\vartheta x/|x|$ is tangent to the sheet,
because $P_ax\cdot P_\vartheta x=|x|^2a\cdot \vartheta=0$, and orthogonal to $J$:
every $w\in T_xJ$ satisfies $dF_x(w)\in T_{F(x)}J_{\rm target}$,
which is orthogonal to $\vartheta$, and
$P_\vartheta x\cdot w=\frac12\,\vartheta\cdot dF_x(w)=0$. Hence $\mu$ is the inner
conormal of $\Sigma_{ij}$ along $J$, and since the sheet contains a
straight segment in the direction $\mu$, its normal curvature
$A_{ij}(\mu,\mu)$ vanishes.

(iv) The dimension bound $d>2k-2$ implies that $Z$ contains
nonzero points. To see this, split $\RR^d=E_+(P_1)\oplus E_-(P_1)$,
with each eigenspace of dimension $d/2$. Choose a unit vector
$u\in E_+(P_1)$ and a unit $v\in E_-(P_1)$ orthogonal to the at
most $k-1$ vectors $P_2u,\ldots,P_ku$ in $E_-(P_1)$. Such a $v$
exists because $d/2>k-1$, that is, $d>2k-2$. For $x=u+v$ one has $F_1(x)=0$ and
$F_a(x)=2\langle P_au,v\rangle=0$ for $a\ge2$. Since $F$ is a
submersion off the origin, $Z\setminus\{0\}$ is smooth of
codimension $k$.

Assume now that $d>2k$. If $Z$ were a linear subspace of dimension $d-k$, then it would
be totally isotropic for the nondegenerate quadratic form $F_1$ of
signature $(d/2,d/2)$. Its dimension would therefore satisfy
$d-k\le d/2$, contradicting $d>2k$. Finally, by (ii) the sheets of
$\Eq\times\RR^h$ have second fundamental form of squared norm
$(d-2)/|x|^2\ne0$, whereas all interfaces of $\Sc_{q,d+h}$ are flat;
hence the two clusters are not congruent, in every admissible
dimension, including the Hopf cases where $Z=\{0\}$.

(v) The sheets have zero mean curvature, and along $J$ the three
conormals, obtained from the normals by a rotation of $90^\circ$ in
the normal plane of $J$, sum to zero. For a smooth compactly
supported field $X$, apply the first-variation formula to the sheets
after excising a ball $B_\varepsilon$ and, in an annulus, tubular
neighborhoods of the strata with four or more phases. The interior terms vanish and the junction terms along $J$
cancel. The terms on the artificial boundaries are bounded by
$C_X\varepsilon^{d-2}$ near the origin. On each fixed compact annulus
away from the origin use finitely many submersion charts for $F$.
In such a chart the higher-order strata are intersections of linear
faces in the target; their tubular neighborhoods inside a sheet have
$(d-1)$-measure $O(\delta^2)$. Smooth ambient cutoffs with gradient
$O(\delta^{-1})$ therefore give a first-variation error $O(\delta)$.
The cutoffs can be chosen common to all sheets, so the regular triple
junction contributions still cancel. First let $\delta\downarrow0$ on
the fixed annulus.
Letting $\varepsilon\downarrow0$ gives stationarity.
\end{proof}

\begin{remark}\label{rem:three-extra}
For the explicit three-phase map $F^{(3)}$ of
Example~\ref{ex:clifford} some further properties are easily
checked. The link of $Z$ consists of the pairs $(\zeta,\eta)$ with
$|\zeta|=|\eta|=1/\sqrt2$ and $\zeta\cdot\eta=0$; it is a
scaled copy of the Stiefel manifold $V_2(\RR^n)$ of orthonormal $2$-frames, which is connected for $n\ge3$ and has two components for $n=2$.
For $n\ge2$, the chambers $E_i$ are connected: the fibres of $F^{(3)}$
over nonzero points are smooth affine quadrics
$\{\sum z_a^2=c\}$, which are connected (for $n=2$ the quadric is
isomorphic to $\CC^*$ via $z_1\pm iz_2$), and $F^{(3)}$ is an open
map onto the connected sector $C_i$. The rotation $z\mapsto
e^{i\pi/3}z$ permutes the chambers cyclically, so each chamber
occupies one third of every centered ball. Each sheet is half of an
orthogonal image of $\mathbf C_d$: indeed, if $a\perp b$ are unit
vectors, the isometry $P_a$ preserves $\{F_a=0\}$ and changes the
sign of $F_b$, because $P_aP_bP_a=-P_b$. Since the link of
$\mathbf C_d$ has area $2^{1-d/2}\sigma_{d/2-1}^2$, integration in
the radial variable gives
\begin{equation}\label{eq:density}
 \Theta\bigl(\mathcal E^{(3)}_d,0\bigr)
 =\frac{3\sigma_{d/2-1}^2}{2^{d/2}(d-1)\,\omega_{d-1}},
 \qquad \begin{aligned}
 \Theta\bigl(\mathcal E^{(3)}_4,0\bigr)&=\frac{3\pi}{4},\quad
 \Theta\bigl(\mathcal E^{(3)}_6,0\bigr)=\frac94,\\
 \Theta\bigl(\mathcal E^{(3)}_8,0\bigr)&=\frac{45\pi}{64}.
 \end{aligned}
\end{equation}
\end{remark}

\section{Minimality of Clifford clusters}\label{sec:fields}

At a regular triple junction the sheets meet as in the local models
of Taylor \cite{Taylor1976}. The curvy slicing theorem of Lawlor and
Morgan \cite[Theorem~5.1]{LawlorMorgan1996} gives local minimality
there for competitors preserving separation. Here we need a comparison
which also allows changes near the vertex and the higher order
junctions. To see the difficulty, consider the fields $-V_{p_i}$.
Their differences are the exterior normals on the corresponding
interfaces. However, in $E_i$ we have
\[
 \operatorname{div}(-V_{p_i}+V_{p_j})
 =\frac{(p_i-p_j)\cdot F(x)}{|x|^3}>0,
\]
whereas Lemma~\ref{lem:paired-general} requires the opposite sign.
The corrections below vanish in the difference of the two fields
where $(p_i-p_j)\cdot F(x)=0$.

\subsection{A family of paired subcalibrations}

We keep the setting of Section~\ref{sec:geometry}. For $x\ne0$ we
introduce the scale-invariant quantities
\begin{equation}\label{eq:variables}
 r=|x|,\qquad e=\frac xr,\qquad y=\frac{F(x)}{r^2},\qquad
 s=|y|^2\in[0,1],\qquad t_i=p_i\cdot y,
\end{equation}
and the field $V_y=\sum_\alpha y_\alpha V_{e_\alpha}$, where
$e_1,\ldots,e_k$ is the standard basis of $\RR^k$ and $V_a$ is
defined in \eqref{eq:F}. Note that $t_i-t_j=F_{p_i-p_j}/r^2$, so that
$E_i=\{t_i>t_j\text{ for all }j\ne i\}$. For a fixed parameter $0<b<2$ define
\begin{equation}\label{eq:fields}
 \xi_i=-V_{p_i}
 +\left(b+\frac{b^2}{2}\right)t_iV_y-bt_i e.
\end{equation}
These fields are homogeneous of degree zero, bounded and smooth away
from the apex. The same $b$ applies simultaneously to every pair of
phases. Write $\alpha_b=b+b^2/2$.

\begin{theorem}\label{thm:main}
Let $q\ge3$ and $d\in\mathfrak D_{q-1}$ with
\begin{equation}\label{eq:threshold}
 d\ge 2q+1+2\sqrt q.
\end{equation}
Then $\Eq$ is perimeter minimizing among all compact perturbations
by labeled $q$-partitions of locally finite perimeter, and equality
of perimeters holds only for $\Eq$ itself, up to null sets. The
difference of perimeters is given by the exact nonnegative deficit
identity \eqref{eq:deficit}. Each of the $\binom q2$ sheets is a
portion of a balanced Simons cone, and the locus where all $q$ phases
meet is a nonaffine cone of codimension $q-1$, smooth away from its
apex. For every $h\ge0$ the product $\Eq\times\RR^h$ has the same
minimality and uniqueness properties, and its interface is Almgren minimal
and not congruent to a simplex interface.
\end{theorem}

The first admissible dimension covered by this construction is
\begin{equation}\label{eq:dmin}
 d_{\min}(q)=d_{q-1}\left\lceil
 \frac{2q+1+2\sqrt q}{d_{q-1}}\right\rceil.
\end{equation}
The subsequent angular constructions remove the gap between this bound
and the sharp range of Theorem~\ref{thm:three-intro}.

\begin{lemma}\label{lem:identities}
On $\RR^d\setminus\{0\}$, for all $a\in\RR^k$ and all $i$,
\begin{gather*}
 V_a\cdot e=a\cdot y,\qquad V_y\cdot e=|V_y|^2=s,\qquad
 \nabla y_\alpha=\frac2r\bigl(V_{e_\alpha}-y_\alpha e\bigr),\qquad
 \nabla t_i=\frac2r\bigl(V_{p_i}-t_ie\bigr),\\
 \nabla s=\frac4r\bigl(V_y-s\,e\bigr),\qquad
 \operatorname{div}V_a=-\frac{a\cdot y}{r},\qquad
 \operatorname{div}e=\frac{d-1}r,\qquad
 \operatorname{div}V_y=\frac{2k-3s}{r}.
\end{gather*}
\end{lemma}
\begin{proof}
By \eqref{eq:cliff2}, $V_a\cdot e=x\cdot P_ax/r^2=a\cdot y$ and
$V_y\cdot V_b=y\cdot b$, whence $V_y\cdot e=|V_y|^2=s$. Since
$\nabla F_\alpha=2P_\alpha x$ and $\nabla r^2=2x$, we get
$\nabla y_\alpha=2P_\alpha x/r^2-2F_\alpha x/r^4$, which is the
stated formula; the formulas for $\nabla t_i$ and $\nabla s=\sum_\alpha
2y_\alpha\nabla y_\alpha$ follow. Next,
$\operatorname{div}(P_ax/r)=\operatorname{tr}P_a/r-x\cdot P_ax/r^3
=-a\cdot y/r$. Finally,
\[
 \operatorname{div}V_y=\sum_\alpha\bigl(\nabla y_\alpha\cdot
 V_{e_\alpha}+y_\alpha\operatorname{div}V_{e_\alpha}\bigr)
 =\sum_\alpha\Bigl(\frac2r(1-y_\alpha^2)-\frac{y_\alpha^2}r\Bigr)
 =\frac{2k-3s}r.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:calibration}
For any $q\ge3$, $d\in\mathfrak D_{q-1}$ and $0<b<2$, the fields
\eqref{eq:fields} satisfy, with $t_{ij}=t_i-t_j$,
\begin{equation}\label{eq:norm}
 |\xi_i-\xi_j|^2
 =1-b^2\left(1-\frac{b^2}{4}\right)s\,t_{ij}^2\le1,
\end{equation}
and $\xi_i-\xi_j=\nu_{ij}$ on $\Sigma_{ij}$. Moreover,
\begin{equation}\label{eq:div}
 \operatorname{div}\xi_i=-\frac{t_i}{r}\,c_{q,d,b}(s),\qquad
 c_{q,d,b}(s)=(d-2q-1)b-qb^2-1+5\alpha_b s.
\end{equation}
When $c_{q,d,b}(0)\ge0$ we have
$\operatorname{div}\xi_i<\operatorname{div}\xi_j$ almost everywhere
in $E_i$, for every $j\ne i$.
\end{lemma}
\begin{proof}
For $a=p_i-p_j$, $|a|=1$, $a\cdot y=t_{ij}$, and
$\xi_i-\xi_j=-V_a+\alpha_b t_{ij}V_y-bt_{ij}e$.
Using $V_a\cdot V_y=V_a\cdot e=t_{ij}$ and
$V_y\cdot e=|V_y|^2=s$, the squared norm is
\[
 1+t_{ij}^2\left[-2(\alpha_b-b)+b^2
 +s(\alpha_b^2-2b\alpha_b)\right]
 =1-b^2(1-b^2/4)s t_{ij}^2.
\]
On $\Sigma_{ij}$, $t_{ij}=0$, hence
$\xi_i-\xi_j=-V_a=\nu_{ij}$. From
Lemma~\ref{lem:identities} we compute
\[
 \operatorname{div}(t_i e)=\frac{d-1}{r}t_i,
 \qquad \operatorname{div}(t_iV_y)
 =\frac{2q-5s}{r}t_i,
\]
so $r\operatorname{div}\xi_i
=t_i[1+(2q-5s)\alpha_b-(d-1)b]
=-t_i c_{q,d,b}(s)$.
If $c_{q,d,b}(0)\ge0$, then
$c_{q,d,b}(s)>0$ wherever $s>0$. Every chamber $E_i$
contains only points with $s>0$, because $s=0$ implies $F(x)=0$
and all $t_j$ are equal. Thus the divergence ordering is strict
throughout $E_i$ away from the apex.
\end{proof}

\begin{lemma}\label{lem:threshold}
For $q\ge3$, $d>2q+1$, the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item there exists $b\in(0,2)$ with $c_{q,d,b}(0)\ge0$;
\item $d\ge2q+1+2\sqrt q$.
\end{enumerate}
Under condition \textup{(ii)} we may take $b=1/\sqrt q$,
and
\[
 c_{q,d,1/\sqrt q}(0)
 =\frac{d-2q-1}{\sqrt q}-2\ge0.
\]
For $d>2q+1$ the formal unconstrained optimizer is
$b_*=(d-2q-1)/(2q)$; it is an admissible maximizer when $b_*<2$.
\end{lemma}
\begin{proof}
Completing the square,
\[
 c_{q,d,b}(0)
 =\frac{(d-2q-1)^2}{4q}-1
  -q\left(b-\frac{d-2q-1}{2q}\right)^2.
\]
This proves necessity in the stated regime. Under (ii),
$b=1/\sqrt q\in(0,2)$ gives the displayed nonnegative coefficient.
\end{proof}

\begin{theorem}\label{thm:deficit}
Let $q\ge3$, $d\in\mathfrak D_{q-1}$, and choose
$b\in(0,2)$ so that $c_{q,d,b}(0)\ge0$. For each compact
BV perturbation $\mathcal G$ of $\Eq$ in a bounded open set $U$,
\begin{align}\label{eq:deficit}
 \PP(\mathcal G;U)-\PP(\Eq;U)
 &=\sum_{i<j}\int_{I_{ij}^{\mathcal G}\cap U}
 \bigl[1-(\xi_i-\xi_j)\cdot\nu_{ij}^{\mathcal G}\bigr]
 \,\dd\HH^{d-1}\notag\\
 &\quad+\sum_{i\ne j}\int_{E_i\cap G_j\cap U}
 \frac{c_{q,d,b}(s)}{|x|}(t_i-t_j)\,\dd x.
\end{align}
Both integrals are nonnegative, and equality holds only if
$G_i=E_i$ a.e. for every $i$.
\end{theorem}
\begin{proof}
Apply the paired subcalibration Lemma~\ref{lem:paired-general}
with singular set $L=\{0\}$. All fields are smooth and bounded
off the origin, their divergences are locally integrable
($O(r^{-1})$), and Lemma~\ref{lem:calibration} supplies the norm,
saturation and divergence order. Since $c_{q,d,b}(s)>0$ in each
open chamber, the mismatch integral is strictly positive whenever
a chamber is relabeled on a set of positive measure. This proves
both the identity and the uniqueness assertion.
\end{proof}

\begin{proposition}\label{prop:distance}
For every unit vector $a\in\RR^k$ and every $x\in\RR^d$,
\begin{equation}\label{eq:distance}
 \sqrt2\,|x|\operatorname{dist}(x,\{F_a=0\})
 \le|F_a(x)|\le2|x|\operatorname{dist}(x,\{F_a=0\}).
\end{equation}
Consequently, under the assumptions of Theorem~\ref{thm:deficit},
\begin{equation}\label{eq:quant}
 \PP(\mathcal G;U)-\PP(\Eq;U)\ge
 \sqrt2\,c_{q,d,b}(0)\sum_{i\ne j}\int_{E_i\cap G_j\cap U}
 \frac{\operatorname{dist}(x,\{F_{p_i-p_j}=0\})}{|x|^2}\,\dd x.
\end{equation}
\end{proposition}
\begin{proof}
In an orthonormal eigenbasis of $P_a$ we have
$F_a=|\zeta|^2-|\eta|^2$. Put $\alpha=|\zeta|$, $\beta=|\eta|$. The
nearest point of $\mathbf C_d$ is obtained by making the two lengths
equal, so the distance is $|\alpha-\beta|/\sqrt2$. Since
$|x|\le\alpha+\beta\le\sqrt2|x|$ and
$|F_a|=|\alpha-\beta|(\alpha+\beta)$, \eqref{eq:distance} follows. In
$E_i$ we have $t_i-t_j=F_{p_i-p_j}/|x|^2>0$, and
$c_{q,d,b}(s)\ge c_{q,d,b}(0)\ge0$; inserting the left inequality of
\eqref{eq:distance} in the bulk term of \eqref{eq:deficit} and
dropping the surface term gives \eqref{eq:quant}.
\end{proof}

Unlike a second-variation inequality, \eqref{eq:deficit} applies to
all compact perturbations, including changes of topology. The weight in \eqref{eq:quant} vanishes on the reference interfaces, so this estimate gives no linear control of the unweighted $L^1$ distance.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:deficit} gives the claimed minimality, the identity
\eqref{eq:deficit} and the equality case. For the product
$\Eq\times\RR^h$, extend the fields by
$\widetilde\xi_i(x,w)=(\xi_i(x),0)$ for $(x,w)\in\RR^d\times\RR^h$.
These fields are smooth off the linear subspace $L=\{0\}\times\RR^h$,
of dimension $h\le d+h-2$; their pairwise differences, the saturation
on the product sheets, and their divergences are those of $\xi_i$,
and the divergences remain locally integrable. Hence
Lemma~\ref{lem:paired-general} applies, with strict ordering, and
gives the same identity, inequality and equality case. The Almgren
minimality of the interface follows from Lemma~\ref{lem:separation},
and the noncongruence from Lemma~\ref{lem:geometry}(iv).
Since \eqref{eq:threshold} implies $d>2(q-1)$, the same geometry
lemma gives the asserted nonaffine common junction and its codimension.
\end{proof}

\subsection{An obstruction to radial corrections}
The preceding threshold is also a local obstruction within a
natural and considerably larger class of regular equivariant fields.
For $\alpha,\beta\in C^1([0,1])$ let
\begin{equation}\label{eq:ansatz}
 \xi_i=-V_{p_i}+\alpha(s)t_iV_y+\beta(s)t_i e.
\end{equation}
Then
\begin{gather}
 |\xi_i-\xi_j|^2=1+t_{ij}^2\,\mathcal N(s),\quad
 \mathcal N=-2(\alpha+\beta)+\beta^2
 +s(\alpha^2+2\alpha\beta),\label{eq:ansatznorm}\\
 r\operatorname{div}\xi_i=t_iD(s),\quad
 D=1+(2q-5s)\alpha+4s(1-s)\alpha'+(d-1)\beta.
 \label{eq:ansatzdiv}
\end{gather}

\begin{proposition}
\label{prop:sharp}
Suppose $q\ge3$, $d\in\mathfrak D_{q-1}$, and
$Z\setminus\{0\}\ne\emptyset$. If
\[
 \bigl|d-(2q+1)\bigr|<2\sqrt q,
\]
no fields of the form \eqref{eq:ansatz} with
$\alpha,\beta\in C^1([0,1])$ satisfy simultaneously
$|\xi_i-\xi_j|\le1$ and the phase divergence order
$\operatorname{div}\xi_i\le\operatorname{div}\xi_j$ almost
everywhere in each $E_i$.
\end{proposition}
\begin{proof}
Choose $x_0\in Z\setminus\{0\}$. Because $F$ is a submersion at
$x_0$, every phase meets every neighborhood of $x_0$.
On a sequence in $E_i$ approaching $x_0$, the norm bound yields
$\mathcal N(s)\le0$. Letting $s\downarrow0$, with
$a=\alpha(0)$ and $\beta_0=\beta(0)$, gives
$a+\beta_0\ge \beta_0^2/2$. Hence
\[
 D(0)=1+2qa+(d-1)\beta_0
 \ge1+q\beta_0^2+(d-2q-1)\beta_0
 \ge1-\frac{(d-2q-1)^2}{4q}>0.
\]
By continuity $D>0$ in a neighborhood of $Z\setminus\{0\}$,
and this neighborhood contains open portions of each chamber.
There $t_i>t_j$, so the required divergence ordering fails.
\end{proof}
\begin{remark}\label{rem:sharp-cases}
The proposition concerns only the regular radial fields of
\eqref{eq:ansatz}; it does not exclude other subcalibrations, prove
instability, or imply nonminimality below \eqref{eq:threshold}. By
Lemma~\ref{lem:geometry}(iv), $Z\ne\{0\}$ whenever $d>2q-4$, so the
proposition applies, for instance, to $(q,d)=(3,4)$, $(3,6)$, $(3,8)$,
$(3,10)$, $(4,8)$, $(4,12)$, $(5,8)$, $(6,16)$, $(7,16)$, $(8,16)$ and
$(9,16)$. In the Hopf cases $(q,d)=(4,4)$, $(6,8)$ and $(10,16)$ one
has $|F(x)|=|x|^2$, hence $Z=\{0\}$ and $s\equiv1$, and the argument
above does not apply. In these cases $d-1=2q-5$, and the norm bound
at $s=1$, which reads $(\alpha+\beta)^2-2(\alpha+\beta)\le0$, gives
$\alpha(1)+\beta(1)\ge0$ and therefore
$D(1)=1+(d-1)\bigl(\alpha(1)+\beta(1)\bigr)\ge1$; the ansatz is
excluded there as well. The $(q,d)=(4,4)$ cluster is unstable by
Theorem~\ref{thm:stability}, and hence is not minimizing. The Hopf cases $(6,8)$ and $(10,16)$ are settled by
Theorem~\ref{thm:eight} and Proposition~\ref{prop:clifford-sixteen},
respectively.

\end{remark}

\subsection{The case of three chambers}
\label{subsec:angular}
We now specialize to $q=3$. The regular equivariant ansatz is too
restrictive in dimensions eight and ten. Allowing dependence on the
angular position of $y$ in the target chambers removes this obstruction.
Throughout this subsection put $W=e-V_y$; thus $W\perp V_a$ for every
$a\in\RR^2$ and $|W|^2=1-s$. For a locally Lipschitz target field $A$ and
scalar function $B$, the chain rule and Lemma~\ref{lem:identities} give
\begin{align}
 r\operatorname{div} V_{A(y)}&=2\operatorname{div}_y A-2y\cdot DA(y)y-y\cdot A,
 \label{eq:angular-div1}\\
 r\operatorname{div}(B(y)W)&=(d-5+3s)B-2(1-s)y\cdot\nabla_y B.
 \label{eq:angular-div2}
\end{align}
In particular, for $A$ homogeneous of degree two and $B$ of degree one,
these expressions reduce to $2\operatorname{div}_y A-5y\cdot A$ and
$(d-7+5s)B$, respectively. These identities hold almost everywhere
in the open sectors; continuity will ensure that there are no jump terms.

\begin{proposition}
\label{prop:angular-ten}
For every even $d\ge10$, the three-phase simplex Clifford cluster
admits a paired subcalibration, locally Lipschitz outside the origin and smooth off the
preimages of the sector boundaries and the origin, for which
\begin{equation}\label{eq:angular-ten-gap}
 \operatorname{div}(\xi_i-\xi_j)\le-\frac{t_i-t_j}{2r}
 \quad\text{a.e. in }E_i,\qquad j\ne i.
\end{equation}
\end{proposition}
\begin{proof}
Choose coordinates $y=(u,v)$ such that $C_1=\{u>0,\ |v|<\sqrt3u\}$,
with the other chambers its rotations by $2\pi/3$ and $4\pi/3$. In the
closure of $C_1$ define the symmetric matrix
\[
 M(y)=\begin{pmatrix}-u^2+v^2&2uv\\2uv&9u^2-v^2\end{pmatrix}.
\]
Extend by rotational conjugation to the other chambers and set $M(0)=0$.
On the boundary rays $v=\pm\sqrt3u$, $M=2y\otimes y$, so the definition
agrees on all overlaps. The columns have zero divergence in each
sector. The continuous piecewise quadratic matrix is locally Lipschitz.

For every simplex difference $a=p_i-p_j$ put $t=a\cdot y$. We claim
\begin{equation}\label{eq:angular-ten-matrix}
 a\cdot Ma\ge2t^2,\qquad |Ma|^2\le15s\,a\cdot Ma.
\end{equation}
By symmetry it suffices to check this on $\overline C_1$ for
$a_-=(\sqrt3/2,-1/2)$ and $a_0=(0,1)$ (the remaining direction is a
reflection of $a_-$, up to sign). For $a=a_-$,
\[
 Ma=-t(u+\sqrt3v,\ v+3\sqrt3u),\quad a\cdot Ma=2t^2,
 \quad |Ma|^2=t^2(28u^2+8\sqrt3uv+4v^2).
\]
The largest eigenvalue of the last quadratic form is $16+8\sqrt3<30$.
For $a=a_0$ one has $a\cdot Ma=9u^2-v^2\ge2v^2$; if $y\ne0$,
\[
 \frac{|Ma|^2}{a\cdot Ma}=9u^2-v^2+\frac{4u^2v^2}{9u^2-v^2}
 \le 11s,
\]
using $v^2\le3u^2$. This proves \eqref{eq:angular-ten-matrix}.
Define
\begin{equation}\label{eq:angular-ten-fields}
 \xi_i=-V_{p_i}+\tfrac1{16}V_{M(y)p_i}-\tfrac12t_iW.
\end{equation}
By orthogonality of $W$ and \eqref{eq:angular-ten-matrix},
\begin{align*}
 |\xi_i-\xi_j|^2
 &=1-\tfrac18 a\cdot Ma+\tfrac1{256}|Ma|^2+\tfrac14(1-s)t^2\\
 &\le 1-\tfrac{17}{256}s\,a\cdot Ma\le1.
\end{align*}
On the active interface $t=0$ and $Ma=0$, so $\xi_i-\xi_j=-V_a=\nu_{ij}$.
The fields are bounded, degree-zero homogeneous in $x$, locally
Lipschitz off the origin, with divergence $O(r^{-1})$.
Using \eqref{eq:angular-div1}--\eqref{eq:angular-div2} and the zero
column divergences, we obtain
\[
 r\operatorname{div}(\xi_i-\xi_j)
 =\bigl(1-\tfrac12(d-7+5s)\bigr)t-\tfrac5{16}y\cdot Ma.
\]
In $C_i$, where $t>0$, the direction $a$ is, after rotation, one of
$(\sqrt3/2,\pm1/2)$; the displayed formula for $Ma$ and reflection give
$-y\cdot Ma/t\le s+4\sqrt3|uv|\le(1+2\sqrt3)s$. Thus for $d\ge10$,
\[
 r\operatorname{div}(\xi_i-\xi_j)
 \le t\left[-\tfrac12-\tfrac52s+\tfrac5{16}(1+2\sqrt3)s\right]
 \le-\tfrac12t.
\]
All hypotheses of Lemma~\ref{lem:paired-general} hold, proving the claim.
\end{proof}

\begin{remark}\label{rem:singular-radial}
For $q=3$ and $d=8,10$, the obstruction of Proposition~\ref{prop:sharp}
extends to $C^1$ profiles on $(0,1)$ that may be singular at zero.
Indeed, writing $h=\alpha+\beta$, the metric inequality in
\eqref{eq:ansatznorm} gives $0\le h\le2/s$ and
$(1-s)\beta^2\le2h$, so $\alpha=O(s^{-1})$. All sufficiently small
positive $s$ occur in every chamber, by the submersion property at a
nonzero point of $Z$. The divergence inequality requires
\[
 4s(1-s)\alpha'+1+(6-5s)\alpha+(d-1)\beta\le0.
\]
Since $\alpha\ge-\beta+(1-s)\beta^2/2$, the last three terms are at least
\[
 1-\frac{(d-7+5s)^2}{2(6-5s)(1-s)}.
\]
This is bounded below by a positive constant for small $s$ when
$d=8,10$. Integration of the differential inequality implies
$\alpha(s)\to+\infty$ as $s\downarrow0$. The metric inequality also
gives $\beta=O(\sqrt{\alpha})$ in this limit, by completing the square
in $(1-s)\beta^2\le2(\alpha+\beta)$. For every fixed $c\in(4,6)$ we
therefore have $1+(6-5s)\alpha+(d-1)\beta\ge c\alpha$ for sufficiently
small $s$, and $\alpha'\le-c\alpha/(4s)$. Integrating once more gives
$\alpha(s)\ge C s^{-c/4}$, contradicting $\alpha=O(s^{-1})$. Thus it is
the angular dependence, rather than a singularity of radial profiles,
that permits the constructions of Proposition~\ref{prop:angular-ten}
and Theorem~\ref{thm:eight}.
\end{remark}

\subsection{The case of four to six chambers}
\label{subsec:tetra-angular}
For $k=q-1$ target dimensions and $W=e-V_y$, the identities
\eqref{eq:angular-div1}--\eqref{eq:angular-div2} for positively
homogeneous functions $A,B$ of degrees two and one become
\begin{equation}\label{eq:tetra-div}
 r\operatorname{div} V_A=2\operatorname{div}_y A-5y\cdot A,
 \qquad r\operatorname{div}(BW)=(d-2q-1+5s)B .
\end{equation}
Indeed $r\operatorname{div}W=d-2k-1+3s$ and
$r\nabla B\cdot W=-2(1-s)y\cdot\nabla_yB$.

Fix a chamber $C_i$. In local coordinates index the remaining
vertices by $j=1,\ldots,k$ and set $a_j=p_i-p_j$,
$g_j=a_j\cdot y\ge0$. The $a_j$ form a basis with Gram matrix
$G=\tfrac12(I+\mathbf1\mathbf1^\top)$ and inverse
$G^{-1}=2I-(2/q)\mathbf1\mathbf1^\top$. Thus $s=g^\top G^{-1}g$.
For a linear map $M(y)$ write $T_{\ell j}=a_\ell\cdot M(y)a_j$;
then
\begin{equation}\label{eq:tetra-gap-identities}
 |Ma_j|^2=T_{\cdot j}^\top G^{-1}T_{\cdot j},\quad
 y\cdot Ma_j=g^\top G^{-1}T_{\cdot j},\quad
 \operatorname{div}_y(Ma_j)=\sum_\ell\partial_{g_\ell}T_{\ell j}.
\end{equation}
Indeed, the components of a vector in the dual basis to the $a_j$
are its scalar products with the $a_j$, and
$\nabla_y g_\ell=a_\ell$. If $T$ is equivariant under permutations of
its gap coordinates, it defines a field on the closed chamber
independently of the chosen labeling. Moreover, if its row and column
$j$ vanish when $g_j=0$, then both $Ma_j=0$ and $M^\top a_j=0$ on
that face. Hence $M$ commutes there with the reflection in $a_j^\perp$
that exchanges $p_i,p_j$. Extending by simplex symmetries is
therefore consistent across adjacent chambers, including their common
lower-dimensional faces.

\begin{remark}
For $q=4$ and $d=8$, write $w_j=g_j/(g_1+g_2+g_3)$.
For $T_{jj}=cg_j^2$, $T_{\ell j}=fg_\ell g_j$ if $\ell\ne j$,
consider the differences $-V_{a_j}+V_{Ma_j}-bg_jW$.
By \eqref{eq:tetra-div}, the divergence conditions near $s=0$
and at $s=1$ with $w_j=0$, $w_\ell=w_m=1/2$ require
$1+4c+4f+b\le0$ and $1+4c-f-4b\le0$, respectively. These conditions
are necessary by taking limits from the interior (all angular directions
and all $s\in(0,1)$ are attained in $d=8$: the unit sphere contains
a zero-fibre point by Lemma~\ref{lem:geometry}(iv) and a point with
$|y|=1$ by Lemma~\ref{lem:cliff}, and target rotation equivariance
then gives every direction (Remark~\ref{rem:equivariance})). In particular
$f\le-(1+4c)/3$. The metric conditions imply $c\ge0$ and, at
$w=(1/3,1/3,1/3)$ and $s=1$,
$\tfrac32 c^2+2f^2-2cf\le3c$. Substituting the upper bound for $f$
(the left-hand side is decreasing in $f\le0$) forces
$139c^2/18-5c/9+2/9\le0$, impossible by the negative discriminant.
Thus the angular dependence in \eqref{eq:higher-T} is essential within
this particular class.
\end{remark}

For larger admissible dimensions constant coefficients suffice.
The next construction covers $q=4$ from dimension twelve and
$q=5,6$ from dimension sixteen.

\begin{proposition}
\label{prop:higher-analytic}
For $4\le q\le6$ and $d\in\mathfrak D_{q-1}$ with $d\ge2q+4$,
the simplex Clifford cluster is uniquely minimizing against compact
BV perturbations. Its deficit is bounded from below by
\[
 \frac12\sum_{i\ne j}\int_{U\cap E_i\cap G_j}
       \frac{t_i-t_j}{r}\,\dd x.
\]
In particular this covers $q=6$, $d=16$.
\end{proposition}
\begin{proof}
Put $n=q-1$, and in $C_i$ write $a_j=p_i-p_j$ and $g_j=a_j\cdot y$
for the $n$ other labels (reindexed locally). Let $G=(a_j\cdot a_l)$
and $G^{-1}=2I-(2/q)\mathbf1\otimes\mathbf1$. Thus
$s=g^\top G^{-1}g$, and the eigenvalues of $G^{-1}$ are $2/q$ and $2$.
Define $M$ by $a_l\cdot Ma_j=T_{lj}$, with
\[
 T_{jj}=c g_j^2,\qquad T_{lj}=-\frac{2c}{q-2}g_lg_j\ (l\ne j),
 \qquad c=\frac18.
\]
The matrix is symmetric, and its $j$th row and column vanish on
$g_j=0$. Consequently the construction extends continuously by
simplex symmetries; the resulting homogeneous degree-two matrix is
locally Lipschitz. By \eqref{eq:tetra-gap-identities},
$\operatorname{div}_y(Ma_j)=\sum_l\partial_{g_l}T_{lj}=0$.
Use $\xi_i=-V_{p_i}+V_{Mp_i}-t_iW/2$, with $W=e-V_y$.
For an active pair $a=a_j$, one has $a\cdot Ma=cg_j^2$ and
\[
 |Ma|^2=T_{\cdot j}^\top G^{-1}T_{\cdot j}\le qc^2s g_j^2,
\]
since $2/(q-2)\le1$, $|g|^2\le qs/2$ and $G^{-1}\le2I$.
For a nonactive pair $a=a_j-a_l$, put $u=g_j$, $v=g_l$. Then
\[
 a\cdot Ma=c(u^2+v^2)+\frac{4c}{q-2}uv,
 \qquad |Ma|^2\le qc^2s(u+v)^2.
\]
The norm identity is
$|\xi_i-\xi_j|^2=1-2a\cdot Ma+|Ma|^2+(1-s)(a\cdot y)^2/4$
(with the analogous formula for a nonactive pair). At $s=0$ the
active and nonactive norm excesses are nonpositive since $2c=1/4$
and $(u-v)^2\le u^2+v^2$. At $s=1$, the active bound follows from
$qc^2<2c$ and the nonactive bound from
$2a\cdot Ma\ge c(u+v)^2$ and $qc^2<c$ for $q\le6$.
Equivalently, after factoring the square of the radial gap scale,
these endpoint bounds imply the norm inequality for every $s\in[0,1]$.
Saturation holds because $Ma_j=0$ when $g_j=0$.

The general Clifford identities give
\[
 r\operatorname{div}(\xi_i-\xi_j)
 =\left(1-\frac{d-2q-1+5s}{2}\right)g_j-5y\cdot Ma_j.
\]
By the active norm estimate, $|y\cdot Ma_j|\le\sqrt q\,c s g_j$.
For $d\ge2q+4$ and $q\le6$ the last display is at most
$[-1/2+(-5/2+5\sqrt q/8)s]g_j\le-g_j/2$.
Lemma~\ref{lem:paired-general} proves the assertion.
\end{proof}

\subsection{The case of seven or more chambers}
\label{subsec:all-clifford}

\begin{proposition}
\label{prop:clifford-sixteen}
For $7\le q\le10$ and $d\in\mathfrak D_{q-1}$, the simplex Clifford
cluster is uniquely minimizing against compact BV perturbations,
with the same property for its cylindrical extensions.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:representations} and Theorem~\ref{thm:main} it suffices to treat
$d=16$. In a chamber $C_i$, use the gap coordinates $g_j=a_j\cdot y$,
$a_j=p_i-p_j$, and their dual basis $a_j^*$. Put $S=\sum_jg_j$,
$c=1/4$, and prescribe
\[
 T_{lj}=a_l\cdot Ma_j,\qquad
 T=c(2\operatorname{diag}(g_j^2)-gg^\top),\qquad
 \xi_i=-V_{p_i}+V_{Mp_i}-bt_iW.
\]
The matrix is permutation-equivariant and its $j$th row and column
vanish on $g_j=0$. The face-matching argument of
Section~\ref{subsec:tetra-angular} applies, giving locally Lipschitz
fields off the origin and saturation of the reference normals.
Here $M$ is homogeneous of degree two. With $G^{-1}=2I-(2/q)\mathbf1\mathbf1^\top$,
\[
 Ma_j=cg_j(2g_ja_j^*-y),\qquad
 \operatorname{div}_y(Ma_j)=c(4-q)g_j,
\]
and direct expansion gives
\[
 |Ma_j|^2=c^2g_j^2\left[s+\frac8q g_j(S-g_j)\right].
\]
For any vectors $u,v$, $(u\cdot y)(v\cdot y)\le
(u\cdot v+|u||v|)s/2$. Apply this with $u=a_j$ and
$v=\sum_{l\ne j}a_l$ to obtain
\[
 g_j(S-g_j)\le\left(\frac{q-2}{4}+\frac12\sqrt{\frac{(q-2)(q-1)}2}\right)s.
\]
For $q\le10$ the bracket is at most $q/2$: equivalently,
$2(q-2)(q-1)\le(q+2)^2$. Hence $|Ma_j|^2\le5c^2sg_j^2$.
For a nonactive pair put $u=g_j$, $v=g_l$, $a=a_j-a_l$. Expansion using
$G^{-1}$ gives
\begin{align*}
 a\cdot Ma&=c(u+v)^2,\\
 c^{-2}|Ma|^2&=8uv(u^2+v^2)+(u-v)^2\left[s+\frac8q(u+v)(S-u-v)\right].
\end{align*}
The largest eigenvalue of $a_j\otimes a_j+a_l\otimes a_l$ is $3/2$,
so $u^2+v^2\le3s/2$. Applying the preceding product estimate to
$a_j+a_l$ and $\sum_{m\ne j,l}a_m$ gives
\[
 (u+v)(S-u-v)\le\tfrac12\left(q-3+\sqrt{3(q-3)(q-2)/2}\right)s
 \le \tfrac{7q}{8}s
\]
for $7\le q\le10$ (each of these four numerical inequalities, one for
each value of $q$, follows by squaring). Since $u,v\ge0$, it follows that $|Ma|^2\le8c^2s(u+v)^2$.
For either pair the squared metric excess is
$-2a\cdot Ma+|Ma|^2+b^2(1-s)(a\cdot y)^2$. The preceding estimates,
$c=1/4$, and $|a\cdot y|\le u+v$ for a nonactive pair show that
it is nonpositive if $b^2\le1/2$.

The divergence identity of Section~\ref{subsec:tetra-angular} yields
\[
 \frac r{g_j}\operatorname{div}(\xi_i-\xi_j)
 =\frac{6-q}{2}-(d-2q-1+5s)b-5\frac{y\cdot Ma_j}{g_j}.
\]
The lower bound for a product of two linear forms, together with
$a_j\cdot a_j^*=1$ and $|a_j^*|^2=2-2/q$, gives
\[
 \frac{y\cdot Ma_j}{g_j}=c(2g_j(a_j^*\cdot y)-s)
 \ge-c\sqrt{2-2/q}\,s.
\]
If $7\le q\le9$, choose $b=1/3$. Since $c\sqrt{2-2/q}\le1/3$,
we obtain $r\operatorname{div}(\xi_i-\xi_j)\le-(12-q)g_j/6$.
If $q=10$, $d=16$, then $s=1$: in the block representation of the
Clifford system the seven skew orthogonal anticommuting operators,
together with the identity, send any nonzero vector in $\RR^8$ to an
orthogonal basis of equal lengths. The sum of squares of the eight
mixed components is thus $4|u|^2|v|^2$, which, with the first
component $(|u|^2-|v|^2)$, proves $s=1$. Take $b=0$ to obtain
\[
 \frac r{g_j}\operatorname{div}(\xi_i-\xi_j)
 \le-2+\tfrac54\sqrt{9/5}<-\tfrac14.
\]
Lemma~\ref{lem:paired-general} and its deficit identity conclude the proof.
\end{proof}

\section{The case of dimension eight}\label{sec:eight}

It remains to consider $d=8$ and $3\le q\le6$. In a chamber $C_i$
the quantities $(p_i-p_j)\cdot y$ are the distances to the supporting
hyperplanes of its faces. We divide them by their sum to describe
the angular position of $y$ in $C_i$. We shall choose the coefficients
of the correction as polynomials in these normalized distances.
The dependence on $s=|y|^2$ is then affine in both inequalities, so
it suffices to check them at the endpoints of its range.

\begin{theorem}\label{thm:eight}
For $3\le q\le6$ and $d=8$, let
\[
 \delta_3=\frac{29}{1600},\qquad \delta_4=\frac{29}{24000},
 \qquad \delta_5=\delta_6=\frac1{4000}.
\]
Every compact labeled BV perturbation $\mathcal G$ of $\mathcal E_8^{(q)}$
in a bounded open set $U$ satisfies
\begin{equation}\label{eq:angular-eight-deficit}
 \PP(\mathcal G;U)-\PP(\mathcal E_8^{(q)};U)
 \ge\delta_q\sum_{i\ne j}\int_{E_i\cap G_j\cap U}
             \frac{t_i-t_j}{r}\,\dd x .
\end{equation}
In particular the cluster is uniquely minimizing. The same estimate
holds for cylindrical extensions, with $r$ and the scores computed
in the first eight coordinates.
\end{theorem}

We construct the fields first and prove the required polynomial
inequalities together in Lemma~\ref{lem:signs}. We use
$W=e-V_y$ and the identities of Section~\ref{sec:fields}. Within a
chamber, a pair is called active if it contains the chamber label.
The divergence inequalities are needed only for active pairs, whereas
the metric bound must hold for all pairs.

\subsection{Three chambers}
Choose target coordinates $y=(u,v)$ such that
$C_1=\{u>0,\ |v|<\sqrt3u\}$. In this chamber let
$\tau=v/(\sqrt3u)\in(-1,1)$, $L=1+3\tau^2$,
$a_-=(\sqrt3/2,-1/2)$, $n=(1/2,\sqrt3/2)$ and $t=a_-\cdot y$
(choose labels so that $a_-=p_1-p_2$). Let $R(u,v)=(u,-v)$,
so $a_+=Ra_-=p_1-p_3$. For cubic profiles $b,H,g$ set
\begin{align}
 A_-(y)&=t[H(\tau)t a_-+u g(\tau)n],&B_-(y)&=t b(\tau),\label{eq:angular-eight-profiles}\\
 A_+(y)&=R A_-(Ry),&B_+(y)&=B_-(Ry).\notag
\end{align}
Define $\xi_i$ by the gauge $\sum_i\xi_i=0$ and the differences
\begin{align}
 \xi_1-\xi_2&=-V_{a_-}+V_{A_-}-B_-W,\label{eq:angular-eight-fields}\\
 \xi_1-\xi_3&=-V_{a_+}+V_{A_+}-B_+W.\notag
\end{align}
Extend the target-dependent coefficients to the other sectors by the
dihedral symmetries of the fan, permuting labels. Reflection $R$ fixes
$C_1$ and exchanges the two differences, so the extension is unambiguous
in the open sectors.

We express the profiles in the cubic Bernstein basis on $[-1,1]$.
With $z=(1+\tau)/2$, write $c(\tau)=\sum_{j=0}^3 c_j\binom3j
z^j(1-z)^{3-j}$. Their coefficients are
\begin{equation}\label{eq:angular-eight-coeff}
 \begin{array}{c|rrrr}
 &1000c_0&1000c_1&1000c_2&1000c_3\\\hline
 b&71&499&869&857\\
 H&24&34&401&384\\
 g&-24&-537&-457&-1714
 \end{array}
\end{equation}
The relation $g(-1)=-H(-1)$ ensures that the fields on adjacent
sectors agree. The remaining freedom in the coefficients is used
to satisfy the two norm bounds and the divergence inequality below.
Notice also that $b>0$.

\emph{Matching and regularity.} On $\tau=1$ the corrections $A_-,B_-$
vanish; on $\tau=-1$, $A_-=H(-1)t y$ by $g(-1)=-H(-1)$.
On the first ray, reflection about that ray fixes $y$ and exchanges
labels $1,2$. The zero correction to the active difference is
invariant under this exchange, while the other two differences have
identical corrections because their difference is the active one.
The vector correction is parallel to $y$ (by reflecting the formula
at $\tau=-1$), so is unchanged under reflection; the scalar correction
is unchanged as well. This proves matching across the first ray;
reflection $R$ gives matching across the second, and rotation gives all
remaining rays. The base terms $-V_{p_i}$ already agree globally.
In the zero-sum gauge the individual corrections therefore agree across
all sector boundaries. Their target coefficients are homogeneous of
degrees two and one, respectively, and extend by zero at $y=0$. Since
$u\ge |y|/2$ in $\overline C_1$, these coefficients have bounded first
derivatives on the unit circle within each closed sector. Their
homogeneous extensions are locally Lipschitz including at $y=0$.
Consequently the ambient fields are bounded, degree-zero homogeneous
and locally Lipschitz off the origin, with divergence $O(r^{-1})$.
The active differences saturate the interfaces since their corrections
vanish there.

\emph{Metric inequalities for the active pairs.} In the following
formulas a prime denotes differentiation with respect to $\tau$.
Since $t=(\sqrt3/2)u(1-\tau)$, $s=u^2L$, and $a_-,n$ are
orthonormal, \eqref{eq:angular-eight-fields} gives
\[
 |\xi_1-\xi_2|^2=1+t^2\left[-2H+(1-s)b^2
 +\frac{s}{L}\left(\tfrac34(1-\tau)^2H^2+g^2\right)\right].
\]
The bracket is affine in $s\in[0,1]$. Thus it is nonpositive if
\begin{equation}\label{eq:angular-eight-P01}
 P_0=2H-b^2\ge0,\qquad
 P_1=2HL-\tfrac34(1-\tau)^2H^2-g^2\ge0.
\end{equation}
Reflection gives the same conclusion for $\xi_1-\xi_3$.

\emph{Divergence ordering.} Direct differentiation of
\eqref{eq:angular-eight-profiles} yields $2\operatorname{div}_y A_-=tD$
and $y\cdot A_-=t u^2 J$, where
\[
 D=4H-\tfrac12(1-\tau)(3\tau+1)H'+g+(1-\tau)g',\qquad
 J=\tfrac34(1-\tau)^2H+\tfrac12(1+3\tau)g.
\]
Equations \eqref{eq:angular-div1}--\eqref{eq:angular-div2} imply
\begin{equation}\label{eq:angular-eight-div}
 \frac r t\operatorname{div}(\xi_1-\xi_2)
 =1-(d-7+5s)b+D-5sJ/L.
\end{equation}
At $d=8$ this is affine in $s$, with endpoint values $-P_2$ and
$-P_3/L$, respectively, where
\begin{equation}\label{eq:angular-eight-P23}
 P_2=b-1-D,\qquad P_3=(6b-1-D)L+5J.
\end{equation}
Since $b>0$, increasing $d$ only decreases the right-hand side of
\eqref{eq:angular-eight-div}.

\emph{Metric inequality for the nonactive pair.} Define the polynomials
\begin{align*}
 f(\tau)&=\tfrac12(1-\tau)[\tfrac34(1-\tau)H+\tfrac12g],\\
 h(\tau)&=\tfrac34(1-\tau)[g-\tfrac12(1-\tau)H],\\
 \theta_1(\tau)&=f(-\tau)-f(\tau),\quad \theta_2(\tau)=-h(-\tau)-h(\tau),\\
 \theta_3(\tau)&=(1+\tau)b(-\tau)-(1-\tau)b(\tau).
\end{align*}
The components of $A_-$ are $u^2(\sqrt3 f,h)$,
so $A_+-A_-=u^2(\sqrt3\theta_1,\theta_2)$ and $B_+-B_-=(\sqrt3/2)u\theta_3$.
Subtracting the differences in \eqref{eq:angular-eight-fields}, and
using $a_+-a_-=e_2$, we obtain
\[
 |\xi_2-\xi_3|^2=1+u^2[-2\theta_2+\tfrac34(1-s)\theta_3^2
 +s(3\theta_1^2+\theta_2^2)/L].
\]
It is enough to check the endpoint inequalities
\begin{equation}\label{eq:angular-eight-P45}
 P_4=2\theta_2-\tfrac34\theta_3^2\ge0,\qquad P_5=2\theta_2L-3\theta_1^2-\theta_2^2\ge0.
\end{equation}

\subsection{Four to six chambers}
We construct the fields for $d=8$. Put $n=q-1$ and, in a fixed chamber
$C_i$, use $a_j=p_i-p_j$ and $g_j=a_j\cdot y$, reindexing the other
labels by $j=1,\ldots,n$. The Gram matrix $G=(a_j\cdot a_l)$ has inverse
$G^{-1}=2I-(2/q)\mathbf1\mathbf1^\top$. Set
$\ell_0=\sum_jg_j$, $w_j=g_j/\ell_0$ when $\ell_0>0$, and
$L=w^\top G^{-1}w$. Then $s=\ell_0^2 L$, and
\[
 \frac{2}{q(q-1)}\le L\le\frac{2(q-1)}q.
\]
For $q=6$ in dimension eight we have $s\equiv1$. Indeed, after
orthogonal changes of basis the first two generators have the block
forms in Example~\ref{ex:clifford}, with four-dimensional blocks,
and the three further generators have skew orthogonal off-diagonal
blocks $R_1,R_2,R_3$ that anticommute. For fixed $u\ne0$ the vectors
$u,R_1u,R_2u,R_3u$ form an orthogonal basis with common length $|u|$.
Consequently the sum of squares of the last four quadratic components
is $4|u|^2|v|^2$, and the square of the first component is
$(|u|^2-|v|^2)^2$. This proves the claimed identity for every such
system, independently of the choice of irreducible representation.
For $q=4,5$ we use the whole interval $0\le s\le1$.

For polynomial profiles $H_j,b_j,f_{lj}$ on the angular simplex set
\begin{equation}\label{eq:higher-T}
 T_{jj}=g_j^2H_j(w),\qquad T_{lj}=g_lg_j f_{lj}(w)\quad(l\ne j),
 \qquad a_l\cdot M(y)a_j=T_{lj}.
\end{equation}
Here $H_j,b_j$ are symmetric in all gaps other than $j$, and $f_{lj}$
is symmetric in all gaps other than $j,l$. On $C_i$ prescribe
\begin{equation}\label{eq:higher-fields}
 \xi_i-\xi_j=-V_{a_j}+V_{Ma_j}-g_jb_jW.
\end{equation}
Other differences are obtained by subtraction and the individual
fields by the gauge $\sum_i\xi_i=0$. The profiles below are equivariant
under permutations of the gaps. On $g_j=0$ both $Ma_j$
and $M^\top a_j$ vanish. The reflection exchanging phases $i,j$
commutes with $M$ there, and replaces every other $a_l$ by $a_l-a_j$.
The other gap coordinates are unchanged, while $g_jb_j=0$, so all
paired differences, and thus the fields in the zero-sum gauge,
match on that face. The same identities apply on intersections of
faces. The matrix and scalar corrections are homogeneous of degrees
two and one in $y$, respectively, with bounded angular derivatives
on the compact angular simplex; they extend by zero at $y=0$ and
are locally Lipschitz. The fields are bounded, homogeneous of degree
zero in $x$ and locally Lipschitz off the origin. On each interface
\eqref{eq:higher-fields} saturates the normal.

\emph{Four chambers.}
For $\{j,l,m\}=\{1,2,3\}$ put $H_j=H(w_j,w_l^2+w_m^2)$,
$b_j=b(w_j,w_l^2+w_m^2)$ and $f_{lj}=f(w_j,w_l)$, where
\begin{align*}
1000H(u,v)&=120-333u+244u^2+464v,\\
1000b(u,v)&=586-1176u+605u^2+487v,\\
1000f(u,v)&=7+1102u-1121v-2176u^2-1146(1-u-v)^2\\
 &\qquad+172uv+41v^2.
\end{align*}

\emph{Five and six chambers.}
Here we use homogeneous cubics. Since $\sum w_i=1$, this
also allows terms of lower degree. To specify a symmetric polynomial
it suffices to give one coefficient for each orbit of monomials. For $H_j$ and $b_j$ run $a=0,1,2,3$,
and for each $a$ run the nondecreasing tuples $\beta$ of length $n-1$
with entries in $\{0,\ldots,3-a\}$ and sum $3-a$, in lexicographic
order. The corresponding basis element is $w_j^a$ times the average
of the distinct monomials obtained by permuting $\beta$ among the
other coordinates. For $f_{lj}$ run $a=0,1,2,3$, then $b=0,\ldots,3-a$,
then the nondecreasing tuples of length $n-2$ with sum $3-a-b$ in
lexicographic order; multiply the analogous average by $w_j^a w_l^b$.
In these bases the coefficient lists (each divided by $1000$) are
\begin{align*}
 q=5:\quad H:&\ (906,5438,1812,-51,-1632,-293,254),\\
 b:&\ (2250,13501,4499,3058,-202,-6509,561),\\
 f:&\ (-1500,-4500,-4500,-4499,-4500,-750,119,4914,3597,\\
 &\hspace{12mm}-757,-3601,95,-761);\\[1mm]
 q=6:\quad H:&\ (1796,12128,4955,-3897,-9574,3988,20),\\
 b:&\ 0,\\
 f:&\ (-2816,-14407,-3760,-7144,-11249,-7209,-921,4990,\\
 &\hspace{12mm}21943,9029,-136,-17139,1357,-128).
\end{align*}

\emph{Reduction to angular inequalities.}
Define $v_j$ by $(v_j)_j=w_jH_j$ and
$(v_j)_l=w_lf_{lj}$ for $l\ne j$. Thus
$T_{\cdot j}=g_j\ell_0 v_j$. With
$\mathscr D_l=\partial_{w_l}-\sum_m w_m\partial_{w_m}$ put
\[
 D_j=2\left[2H_j+w_j\mathscr D_jH_j+
       \sum_{l\ne j}(f_{lj}+w_l\mathscr D_l f_{lj})\right].
\]
Since $\partial_{g_l}w_m=(\delta_{lm}-w_m)/\ell_0$,
differentiation of \eqref{eq:higher-T} gives
$2\operatorname{div}_y(Ma_j)=g_jD_j$. In particular the derivative
$\mathscr D_l$ is tangential to $\sum_m w_m=1$, so the formula is
independent of how the profiles are extended away from the simplex.
By \eqref{eq:tetra-div},
\begin{equation}\label{eq:higher-order}
 \frac r{g_j}\operatorname{div}(\xi_i-\xi_j)
 =1+D_j-(d-2q-1+5s)b_j-\frac{5s}{L}w^\top G^{-1}v_j.
\end{equation}
The excess of the squared norm over one for an active pair is
$g_j^2[-2H_j+(1-s)b_j^2+s v_j^\top G^{-1}v_j/L]$.
For a nonactive pair set $Q=w_1v_1-w_2v_2$, $c=Q_1-Q_2$ and
$\gamma=w_1b_1-w_2b_2$. Its squared norm minus one is
$\ell_0^2[-2c+(1-s)\gamma^2+sQ^\top G^{-1}Q/L]$.
Thus by permutation symmetry it suffices to check
\begin{align*}
 P_0&=2H_1-b_1^2,& P_1&=2H_1L-v_1^\top G^{-1}v_1,\\
 P_2&=-1-D_1+(d-2q-1)b_1,&
 P_3&=[-1-D_1+(d-2q+4)b_1]L+5w^\top G^{-1}v_1,\\
 P_4&=2c-\gamma^2,& P_5&=2cL-Q^\top G^{-1}Q.
\end{align*}
Here $d=8$. The metric excesses at the two endpoints have signs
opposite to those of $P_0,P_1$ and $P_4,P_5$, respectively, after
removing the nonnegative gap factors. The two endpoint values of
\eqref{eq:higher-order} are $-P_2$ and $-P_3/L$. In the Hopf case
$q=6$ only the second endpoint occurs.

\subsection{The polynomial inequalities}

\begin{lemma}\label{lem:signs}
For each of the preceding choices of profiles one has
\[
 P_0,\ P_1,\ P_4,\ P_5\ge0,\qquad
 P_2\ge\delta_q,\qquad P_3\ge\delta_q L
\]
on the angular domain, with only the assertions for $P_1,P_3,P_5$
understood when $q=6$.
\end{lemma}

\begin{proof}
For $q=6$ we use only the odd indices in the following notation.
Put
\[
 (R_0,\ldots,R_5)=(P_0,P_1,P_2-\delta_q,P_3-\delta_q L,P_4,P_5).
\]
We first give a direct argument for the sector. In the higher
dimensional cases we separate one gap from all the others. This
allows us to group the terms with negative coefficients into
nonnegative quadratic forms.

\smallskip
\noindent\emph{Three phases.}
Put $\zeta=(1+\tau)/(1-\tau)$ for $-1\le\tau<1$ and define
\begin{gather*}
 A_j(\zeta)=\lambda_j(1+\zeta)^{m_j}R_j\left(\frac{\zeta-1}{\zeta+1}\right),
 \\
 (m_j)=(6,8,4,6,6,10),\qquad
 (\lambda_j)=(10^6,10^6,8000,2000,10^6,10^6).
\end{gather*}
To compute the coefficients, observe that
$(1+\zeta)^3c(\tau)=\sum_{i=0}^3\binom3i c_i \zeta^i$ for each profile
in \eqref{eq:angular-eight-coeff}, and
$\mathrm d/\mathrm d\tau=\tfrac12(1+\zeta)^2\mathrm d/\mathrm d\zeta$.
For $j=0,3,4,5$ the smallest coefficients of $A_j$ are respectively
$33551,135,128877,569088$. For the divergence at $s=0$ we obtain
\begin{align*}
 A_2(\zeta)&=135\zeta^4-1620\zeta^3+28026\zeta^2-19652\zeta+3919\\
 &=135(\zeta^2-6\zeta+1)^2+22896\zeta^2-18032\zeta+3784.
\end{align*}
The discriminant of the last quadratic is $-21400832$.
For the remaining metric inequality,
\begin{align*}
 A_1(\zeta)={}&189696+1106832\zeta+8427195\zeta^2+12637248\zeta^3\\
 &-6671181\zeta^4-12255432\zeta^5+2954111\zeta^6+5192620\zeta^7+134204\zeta^8 .
\end{align*}
Both $A_1(1+x)$ and $(1+x)^8 A_1(1/(1+x))$ have positive
coefficients. Indeed the coefficient of $x^k$ is
$\sum_{i=k}^8\binom ik a_i$ in the first case and
$\sum_{i=k}^8\binom ik a_{8-i}$ in the second, where $a_i=[\zeta^i]A_1$.
Their respective minima are $134204$ and $189696$.
This proves positivity on $\zeta\ge1$ and $0<\zeta\le1$.
The endpoints of the sector follow by continuity.

\smallskip
\noindent\emph{Four to six phases.}
Write $n=q-1$. We use the homogeneity of the gaps to work on the
positive orthant. For each $R_j$ let $m$ be its degree as listed
below and put
\[
 \widehat R_j(w)=\left(\sum_iw_i\right)^m
             R_j\left(w\big/\sum_iw_i\right).
\]
Here and below angular differentiation precedes homogenization.
The degrees, in order from $j=0$ to $j=5$, are
\[
 \begin{array}{c|rrrrrr}
 q\backslash j&0&1&2&3&4&5\\\hline
 4&4&6&3&5&6&8\\
 5&6&8&4&6&8&10\\
 6&-&8&-&6&-&10
 \end{array}
\]
For $j\le3$ we may assume $w_2\ge\cdots\ge w_n$, by symmetry in
the gaps other than the first. For $j=4,5$ we may assume $w_1\ge w_2$
and $w_3\ge\cdots\ge w_n$, by symmetry in the distinguished pair
and in its complement. On each ordered block $[a,b]$ write
\begin{equation}\label{eq:ordered}
 w_i=\sum_{l=i}^{b}\frac{u_l}{l-a+1}\qquad(a\le i\le b),
\end{equation}
and leave single coordinates unchanged. Denote this linear map by
$w=Bu$. It preserves the sum and maps the orthant onto the ordered
sector. Indeed its inverse on a block is
$u_i=(i-a+1)(w_i-w_{i+1})$, with $w_{b+1}$ interpreted as zero.

Set $v=(u_2,\ldots,u_n)$, $U=\sum_{i=2}^n u_i$ and $\zeta=u_1/U$
when $U>0$. For $q=4$ and $j=2$ a direct estimate suffices. We have
\begin{align*}
 24000\widehat R_2(Bu)
 &=75067u_1^3-143439u_1^2U+
 u_1(71205U^2+60u_2^2)\\
 &\quad+331u_2^3+1017u_2^2u_3+1029u_2u_3^2+343u_3^3\\
 &\ge u_1(75067u_1^2-143439u_1U+71205U^2)+331U^3 .
\end{align*}
The quadratic form is positive definite since $143439^2<4\cdot75067\cdot71205$.

For the remaining polynomials we use the following elementary
observation. Suppose that a polynomial in nonnegative variables has
coefficients $c_\alpha$, with missing coefficients set equal to zero.
Fix two distinct variables and let $e$ be the difference of the
corresponding coordinate vectors. If, whenever $c_\alpha<0$,
\begin{equation}\label{eq:neighbours}
 c_{\alpha-e},c_{\alpha+e}>0,\qquad
 c_\alpha^2\le c_{\alpha-e}c_{\alpha+e},
\end{equation}
then the polynomial is nonnegative. Indeed, writing $z$ for the
variables, we have
\[
 |c_\alpha|z^\alpha\le
 \tfrac12 c_{\alpha-e}z^{\alpha-e}+
 \tfrac12 c_{\alpha+e}z^{\alpha+e}.
\]
Each positive coefficient occurs on the right at most twice, since
the direction $e$ is fixed. Summation proves the assertion.

Write $P(u_1,v)=\widehat R_j(Bu)$. We apply the observation to
polynomials obtained by restricting $\zeta=u_1/U$ to subintervals of
$[0,\infty)$. The interior division points are as follows.
\begin{equation}\label{eq:gap-points}
\begin{array}{c|c|c}
 q&\text{indices }j&\text{division points}\\\hline
 4&0,4,5&2/3\\
 4&1,3&1/4,\ 1\\
 5&0,1,2,4,5&2/3\\
 5&3&1/5,\ 2/3,\ 3/2\\
 6&1,5&1/2\\
 6&3&1/4,\ 1/2
\end{array}
\end{equation}
Write consecutive endpoints as $a/b<c/d$ in lowest terms, using
$0/1$ and $1/0$ at the extremes. In the variables $(x,v)$ consider
\begin{equation}\label{eq:gap-positive}
 T(x,v)=
 \begin{cases}
 P\big((a+cx)U,(b+dx)v\big)&d>0,\\
 P(aU+x,bv)&d=0.
 \end{cases}
\end{equation}
In the first case this is $(b+dx)^m P(\zeta U,v)$ with
$\zeta=(a+cx)/(b+dx)$. In the second it is $b^m P(\zeta U,v)$ with
$\zeta=a/b+x/(bU)$. Thus $x\ge0$ covers the required range, up to
endpoints. On the last interval this translation removes a factor $U^h$ from the coefficient of $x^h$ compared with the first substitution.

Here are the details of the finite calculation. Write
$P=\sum_{k=0}^m u_1^k B_k(v)$. The coefficient of $x^h$ in $T$
is the following polynomial in $v$:
\begin{equation}\label{eq:gap-coeff}
 \begin{cases}
 \displaystyle\sum_{k=0}^m U^k B_k(v)
 [x^h](a+cx)^k(b+dx)^{m-k},&d>0,\\[2mm]
 \displaystyle\sum_{k=h}^m\binom{k}{h}(aU)^{k-h}b^{m-k}B_k(v),&d=0 .
 \end{cases}
\end{equation}
Expanding $U^l$ by the multinomial theorem gives nonnegative
coefficients throughout for $q=4,5$ and for $(q,j)=(6,1)$.
For $q=6$ the only negative coefficients occur in the following
three intervals. In this table $c_\alpha$ denotes the coefficient of $(x,v)^\alpha$ in $T$, and $e$ increases the exponent of
$u_2$ by one and decreases that of $u_5$ by one, leaving the other
exponents, including that of $x$, unchanged.
\[
\begin{array}{cccc}
 j & [a/b,c/d]&\#\{\alpha:c_\alpha<0\}&
 \displaystyle\min_{c_\alpha<0}
 \left\lfloor\frac{c_{\alpha-e}c_{\alpha+e}}{c_\alpha^2}\right\rfloor\\
 \midrule
 3 &[0,1/4]&3&17\\
 3 &[1/4,1/2]&14&2\\
 5 &[0,1/2]&13&1
\end{array}
\]
In each case both neighboring coefficients are positive.

The remaining verification is a finite computation in exact rational
arithmetic, implemented in the supplementary file
\texttt{verify\_polynomial\_signs\_v3.py}. It requires Python~3 and
SymPy and uses no floating-point arithmetic. For every case in
\eqref{eq:gap-points} it performs the substitutions
\eqref{eq:gap-positive}, checks that all coefficients are nonnegative
except those listed in the preceding table, and checks
\eqref{eq:neighbours} for the latter. It also checks that no positive
neighbor is charged more than twice in the absorption argument.
Hence $T\ge0$ in every case,
and the preceding change of variables gives $P\ge0$ for $U>0$.
Continuity gives the conclusion also for $U=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:eight}]
For three phases Lemma~\ref{lem:signs} gives the two metric bounds
\eqref{eq:angular-eight-P01} and \eqref{eq:angular-eight-P45}, and
bounds \eqref{eq:angular-eight-div} by $-\delta_3$ at both endpoints.
For four through six phases it gives the corresponding bounds for
\eqref{eq:higher-fields}. Affine dependence on $s$ and permutation
symmetry therefore give $|\xi_i-\xi_j|\le1$ for every pair and
\[
 r\operatorname{div}(\xi_i-\xi_j)\le-\delta_q(t_i-t_j)
 \quad\text{a.e.\ in }E_i .
\]
The fields match across the faces, saturate the prescribed normals
and have divergence bounded by $C/r$. Lemma~\ref{lem:paired-general}
proves \eqref{eq:angular-eight-deficit}. Its right-hand side is
positive for every perturbation changing a label on a set of positive
measure. The product assertion follows by extending the fields as in
the proof of Theorem~\ref{thm:main}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:three-intro}]
For $3\le q\le6$ use Theorem~\ref{thm:eight} in dimension eight.
In larger admissible dimensions apply Proposition~\ref{prop:angular-ten}
for three phases and Proposition~\ref{prop:higher-analytic} for four
through six phases. In these cases the factor in
\eqref{eq:angular-eight-deficit} can be taken to be $1/2$ with the
corresponding ambient dimension. For $7\le q\le10$
use Proposition~\ref{prop:clifford-sixteen}. For $q\ge11$, the
representation dimension $d_{q-1}$ is at least $2q+1+2\sqrt q$:
this follows by checking $11\le q\le18$ using
\eqref{eq:clifford-periodicity} and then using $d_{k+8}=16d_k$.
Indeed, replacing $q$ by $q+8$ increases $2q+1+2\sqrt q$ by less
than $24$ for $q\ge11$, whereas it multiplies $d_{q-1}$ by $16$.
Theorem~\ref{thm:main} applies. In all cases extension of the fields
gives uniqueness on products, and Lemmas~\ref{lem:separation}
and~\ref{lem:geometry} give Almgren minimality and noncongruence.
The unstable dimensions $4,6$ are
excluded by Theorem~\ref{thm:stability}. In dimension two ($q=3$)
the Clifford map doubles the angular coordinate, so its pullback
has six rays, rather than the minimizing planar triod; the planar
classification in Section~\ref{sec:bernstein} excludes it.
\end{proof}

\section{Second variation and stability}\label{sec:stability}

We keep the setting of Section~\ref{sec:geometry} for any
$q\ge3$ and $d\in\mathfrak D_{q-1}$ with $d\ge4$, with the stratification
$J_m$ of Section~\ref{sec:geometry}. We write
$\Sigma=\bigcup_{i<j}\Sigma_{ij}$ and denote by
\[
 \mathrm{Sing}=\{0\}\cup\bigcup_{m=4}^q\overline{J_m}
\]
the closed singular set away from smooth sheets and regular triple
junctions. For $q=3$ it consists only of the origin.

\begin{definition}\label{def:variation}
A \emph{free-junction variation} is generated by a field
$X\in C_c^\infty(\RR^d;\RR^d)$, with no restriction on its
values along $\mathrm{Sing}$. Let $\Phi^\tau=\mathrm{id}+\tau X$.
The second variation $\delta^2\PP(X)$ is the second derivative at
$\tau=0$ of $\tau\mapsto\PP(\Phi^\tau(\Eq);B)$, where $B$ is any
bounded open set containing $\spt X$. By stationarity
(Lemma~\ref{lem:geometry}(v)) it coincides with the second derivative
along the flow of $X$. The normal velocities are
$u_{ij}=X\cdot\nu_{ij}$ on $\Sigma_{ij}$. Since $X$ is a single
ambient field, at a triple junction of the chambers $i,j,l$ they
satisfy $u_{ij}+u_{jl}+u_{li}=0$.
We call the cluster strictly stable if $\delta^2\PP(X)>0$ whenever
at least one normal velocity $u_{ij}$ is nonzero on a set of positive
$\HH^{d-1}$-measure. Purely tangential variations are thus excluded
from the strict inequality.
\end{definition}

We denote $\delta^2\PP(X)$ by $\Qf(X)$. The following result also
gives the necessity of the dimension restriction in
Theorem~\ref{thm:three-intro} for $d\ge4$.

\begin{theorem}\label{thm:stability}
Let $q\ge3$, $d\in\mathfrak D_{q-1}$ and $d\ge4$. For every
$X\in C_c^\infty(\RR^d;\RR^d)$, including fields that move the apex
and the higher-order junctions, the second variation is
\begin{equation}\label{eq:Q}
 \Qf(X)=\sum_{i<j}\int_{\Sigma_{ij}}
 \left(|\nabla_{\Sigma_{ij}}u_{ij}|^2
 -\frac{d-2}{|x|^2}u_{ij}^2\right)\,\dd\HH^{d-1},
 \qquad u_{ij}=X\cdot\nu_{ij}.
\end{equation}
Moreover,
\begin{equation}\label{eq:gap}
 \Qf(X)\ge\gamma_d\sum_{i<j}\int_{\Sigma_{ij}}
 \frac{u_{ij}^2}{|x|^2}\,\dd\HH^{d-1},
 \qquad \gamma_d=\frac{(d-3)^2}{4}-(d-2),
\end{equation}
and the constant $\gamma_d$ is optimal. Thus these clusters are strictly
stable for $d\ge8$, whereas the cases
$(q,d)=(3,4),(3,6),(4,4)$ are unstable.
\end{theorem}

There are two points to check before applying the Hardy inequality
on each sheet. We first remove the higher order junctions and the
vertex by a cutoff argument. We then compute the boundary terms at
the triple junctions and show that their sum vanishes.

\begin{lemma}\label{lem:approx}
For every $X\in C_c^\infty(\RR^d;\RR^d)$ there are fields
$X_\varepsilon\in C_c^\infty(\RR^d;\RR^d)$ vanishing in a
neighborhood of $\mathrm{Sing}$ such that
\begin{equation}\label{eq:approx}
 \int_\Sigma\Bigl(|D_\Sigma(X_\varepsilon-X)|^2
 +\frac{|X_\varepsilon-X|^2}{|x|^2}\Bigr)\,\dd\HH^{d-1}\to0,
 \qquad
 \delta^2\PP(X_\varepsilon)\to\delta^2\PP(X).
\end{equation}
The integrals on the right of \eqref{eq:Q} also converge to those for $X$.
\end{lemma}
\begin{proof}
Each sheet satisfies the cone bound $\HH^{d-1}(\Sigma\cap
B_\rho)\le C\rho^{d-1}$. Let $\chi_\varepsilon$ be a radial cutoff
vanishing in $B_\varepsilon$, equal to one outside $B_{2\varepsilon}$,
with $|D\chi_\varepsilon|\le C/\varepsilon$. Since
$|D_\Sigma(\chi_\varepsilon X)|\le C_X(1+\varepsilon^{-1})$ on
$B_{2\varepsilon}$, the contribution of $B_{2\varepsilon}$ to the
integral in \eqref{eq:approx} for $\chi_\varepsilon X$ is
$O(\varepsilon^{d-3})$, and $d\ge4$. This settles the case $q=3$.

For $q\ge4$ fix a compact annulus $A$ away from the origin. For each
four-element set $I$ of labels choose $i\in I$ and define
\[
 G_I(x)=\big((p_j-p_i)\cdot F(x)\big)_{j\in I\setminus\{i\}} .
\]
The higher junctions in $A$ lie in the union of the zero sets of
these maps. We use a single ambient cutoff for each $I$. Indeed,
on the supporting hypersurface of any sheet $\Sigma_{ab}$ the
restriction of $G_I$ has constant rank at least two. To see this,
use $F$ as the first $k$ local coordinates by the submersion theorem.
The supporting hypersurface then imposes one linear equation, while
the three independent score differences defining $G_I$ have rank
three before restriction. In these coordinates, on the hypersurface,
$|G_I|$ is comparable to the length of a vector of two or three
transverse coordinates. A finite cover of the compact annulus gives
\[
 \HH^{d-1}(\Sigma\cap A\cap\{|G_I|<t\})\le C_A t^2
 \qquad(0<t<1).
\]
Choose a smooth cutoff $\eta_{\varepsilon,I}$ in $|G_I|$, zero up to
$\varepsilon^2$, one from $\varepsilon$ onwards, with derivative
bounded by $C/(|G_I|\,|\log\varepsilon|)$ in between. Summation over
dyadic shells in the transition region gives
\[
 \int_{\Sigma\cap A}|D_\Sigma\eta_{\varepsilon,I}|^2
 \le C_A/|\log\varepsilon|.
\]
The product over $I$ has vanishing Dirichlet cost and converges
almost everywhere on the sheets to one. For each fixed radial cutoff
take $A$ to contain the support of the radially truncated field.
Dominated convergence on $A$ deals with the potential term and
the derivatives of that field. A diagonal choice as the radial
cutoff shrinks proves the first assertion of \eqref{eq:approx}.

For the second claim, at almost every point of $\Sigma$ let $\pi$ be
the tangent $(d-1)$-plane, with an orthonormal frame
$e_1,\ldots,e_{d-1}$ and unit normal $\nu$. Put
$a_{\alpha\beta}=e_\alpha\cdot DX(e_\beta)$ and
$c_\alpha=\nu\cdot DX(e_\alpha)$. Direct differentiation of the
Gram determinant gives the explicit second-derivative formula
\begin{equation}\label{eq:jacobian-second}
 \left.\frac{\dd^2}{\dd\tau^2}
 J_\pi(I+\tau DX)\right|_{\tau=0}
 =(\operatorname{tr}a)^2-\operatorname{tr}(a^2)
 +\sum_{\alpha=1}^{d-1}c_\alpha^2.
\end{equation}
This expression is quadratic in $D_\Sigma X$, and its polarization
is bounded by
$C_d\,|D_\Sigma X|\,|D_\Sigma X'|$.
The area formula, applied to the finitely many sheets (whose
multiple-junction strata are $\HH^{d-1}$-null), identifies the
second derivative of $\PP(\Phi^\tau(\Eq);B)$ with the integral of
\eqref{eq:jacobian-second}. For a fixed smooth $X$, differentiation
under the integral is justified by compact support. Applying the
quadratic estimate to $X_\varepsilon-X$ gives
\[
 |\delta^2\PP(X_\varepsilon)-\delta^2\PP(X)|
 \le C_d\|D_\Sigma(X_\varepsilon-X)\|_{L^2(\Sigma)}
 \bigl(\|D_\Sigma X_\varepsilon\|_{L^2(\Sigma)}
 +\|D_\Sigma X\|_{L^2(\Sigma)}\bigr)\longrightarrow0.
\]
The convergence of the integrals on the right of \eqref{eq:Q} follows from
$|D_\Sigma\nu_{ij}|\le C/|x|$ and the weighted estimate in
\eqref{eq:approx}. Thus no additional term may concentrate on a
higher-multiplicity junction when the field is allowed to move it.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stability}]
\emph{Step 1: fields vanishing near $\mathrm{Sing}$.}
Let $X$ vanish near $\mathrm{Sing}$. On $\spt X$ the interface
consists of smooth minimal sheets, smooth up to the regular triple
seams $J$, where three sheets meet. By the area formula, as in the
proof of Lemma~\ref{lem:approx}, $\delta^2\PP(X)=\sum_{i<j}
\int_{\Sigma_{ij}}\mathcal J(X)\,\dd\HH^{d-1}$, where $\mathcal J(X)$
is the right-hand side of \eqref{eq:jacobian-second}; no acceleration
term occurs because $\tau\mapsto\mathrm{id}+\tau X$ is affine in
$\tau$. We rewrite the integrand on one sheet $\Sigma$, with unit
normal $\nu$, shape operator $A(v,w)=D_v\nu\cdot w$ and $H=\operatorname{tr}A=0$.
Decompose $X=T+u\nu$ with $T$ tangent. In an orthonormal tangent
frame, $e_j\cdot D_{e_i}X=\nabla_iT_j+uA_{ij}$ and
$\nu\cdot D_{e_i}X=e_iu-A(e_i,T)$. Hence
\[
 \mathcal J(X)=(\operatorname{div}_\Sigma T)^2
 -\nabla_iT_j\nabla_jT_i-2uA_{ij}\nabla_iT_j-|A|^2u^2
 +|\nabla_\Sigma u-A(T)|^2 .
\]
The Bochner identity
$(\operatorname{div}T)^2-\nabla_iT_j\nabla_jT_i
=\operatorname{div}_\Sigma\bigl((\operatorname{div}T)T-\nabla_TT\bigr)
+\mathrm{Ric}_\Sigma(T,T)$, the Gauss equation
$\mathrm{Ric}_\Sigma(T,T)=HA(T,T)-|A(T)|^2=-|A(T)|^2$, and the
identity
$\operatorname{div}_\Sigma(uA(T))=\nabla u\cdot A(T)+uA_{ij}\nabla_iT_j$,
which follows from the Codazzi equation and $H=0$, give
\begin{equation}\label{eq:pointwise-second}
 \mathcal J(X)=|\nabla_\Sigma u|^2-|A|^2u^2+\operatorname{div}_\Sigma \Psi,
 \qquad
 \Psi=(\operatorname{div}_\Sigma T)\,T-\nabla_TT-2u\,A(T).
\end{equation}
Integrating over each sheet, with inner conormal $\mu$ along $J$ and cyclic orientations at each seam,
\begin{equation}\label{eq:seamq}
 \delta^2\PP(X)=\sum_{i<j}\int_{\Sigma_{ij}}
 \bigl(|\nabla_{\Sigma_{ij}}u_{ij}|^2-|A_{ij}|^2u_{ij}^2\bigr)
 -\int_J\sum_{a=1}^3\Psi^a\cdot\mu^a\,\dd\HH^{d-2},
\end{equation}
where at each seam point $a=1,2,3$ labels the three incident sheets,
with unit normals $\nu^a$ and inner conormals $\mu^a$ in the
two-dimensional normal plane of $J$, $\sum_a\nu^a=\sum_a\mu^a=0$.

We compute the seam term. Since $X$ is a single ambient field,
$X=Y+m^a\mu^a+u^a\nu^a$, where $Y$ is the common projection of $X$
onto $TJ$ and $m^a=X\cdot\mu^a$, $u^a=X\cdot\nu^a$; thus
$T^a=Y+m^a\mu^a$. Using $\operatorname{div}_\Sigma(u\nu)=uH=0$ we
have $\operatorname{div}_{\Sigma^a}T^a=\operatorname{div}_{\Sigma^a}X
=\operatorname{div}_JX+\mu^a\cdot D_{\mu^a}X$, and
$\mu\cdot\nabla_TT=\mu\cdot D_TX-uA(T,\mu)$. With
$\kappa^a=A^a(\mu^a,\mu^a)$ this gives
\[
 \Psi^a\cdot\mu^a=m^a\operatorname{div}_JX-\mu^a\cdot D_YX
 -u^aA^a(Y,\mu^a)-\kappa^a m^au^a,
\]
the terms $m^a\,\mu^a\cdot D_{\mu^a}X$ having cancelled. The first two
terms sum to zero over $a$ because $\sum_am^a=X\cdot\sum_a\mu^a=0$ and
$\sum_a\mu^a=0$. For the third, $A^a(Y,\mu^a)=\mu^a\cdot D_Y\nu^a$
is a derivative along $J$. The vectors $\mu^a$ differ by fixed
rotations of $\pm120^\circ$ in the normal plane, and $\nu^a$ is
obtained from $\mu^a$ by the same rotation $R$ by $90^\circ$ for all
$a$ (otherwise $\sum_a\nu^a\ne0$). Hence, for $Y\in TJ$, the normal
connection gives $\nabla^\perp_Y\mu^a=c(Y)R\mu^a$ with $c(Y)$
independent of $a$, and $A^a(Y,\mu^a)=-c(Y)$. Therefore
$\sum_au^aA^a(Y,\mu^a)=-c(Y)\,X\cdot\sum_a\nu^a=0$, and
\[
 \sum_{a=1}^3\Psi^a\cdot\mu^a=-\sum_{a=1}^3\kappa^a m^au^a .
\]
By Lemma~\ref{lem:geometry}(iii), every $\kappa^a=0$ for the Clifford
sheets. The seam term in \eqref{eq:seamq} vanishes and we obtain
exactly
\[
 \delta^2\PP(X)
 =\sum_{i<j}\int_{\Sigma_{ij}}
   (|\nabla_{\Sigma_{ij}}u_{ij}|^2
    -|A_{ij}|^2u_{ij}^2)\,\dd\HH^{d-1},
\]
and $|A_{ij}|^2=(d-2)/r^2$ by \eqref{eq:curvature}. No fixed-junction
condition and no volume constraint are imposed on $X$. For surfaces in
$\RR^3$ the general seam term $\sum_a\kappa^am^au^a$ is the one
appearing in the double-bubble second variation of \cite{HMRR2002}.

\emph{Step 2: general fields.} For arbitrary $X$, apply Step~1 to the
fields $X_\varepsilon$ of Lemma~\ref{lem:approx} and let
$\varepsilon\downarrow0$. This proves \eqref{eq:Q} without any
restriction on the support of $X$, including fields that move the
origin or the stratum $Z$.

\emph{Step 3: the Hardy gap.} Each sheet is a cone of dimension
$d-1\ge3$ over its spherical link $\Omega_{ij}=\Sigma_{ij}\cap S^{d-1}$, with
metric $\dd r^2+r^2g_{\Omega_{ij}}$, and the radial direction is tangent to its
boundary. For $u=u_{ij}$, which is bounded with
$|\nabla_\Sigma u|\le C(1+|x|^{-1})$ and compactly supported,
\[
 \int_{\Sigma_{ij}}|\nabla_\Sigma u|^2\ge
 \int_{\Omega_{ij}}\int_0^\infty|\partial_ru|^2r^{d-2}\,\dd r\,
 \dd\HH^{d-2}
 \ge\frac{(d-3)^2}{4}\int_{\Sigma_{ij}}\frac{u^2}{|x|^2},
\]
by the one-dimensional Hardy inequality
$\int_0^\infty|f'|^2r^{d-2}\dd r\ge\frac{(d-3)^2}4\int_0^\infty
f^2r^{d-4}\dd r$, which extends from $C_c^\infty((0,\infty))$ to
bounded $f$ with $|f'|\le C(1+r^{-1})$ and compact support because
$d-1\ge3$. Combined with \eqref{eq:Q}, this proves \eqref{eq:gap}.
For $d\ge8$ we have $\gamma_d\ge\gamma_8=1/4>0$, and the cones are
strictly stable.

\emph{Step 4: optimality and instability.} In every admissible dimension
$d\ge4$, fix $w\in\RR^k\setminus\{0\}$ and
$\chi\in C_c^\infty((0,\infty))$, and put $X=\chi(|x|)V_w$, a smooth
compactly supported field vanishing near the origin. By
\eqref{eq:curvature} and \eqref{eq:cliff2}, on every sheet
$u_{ij}=-\chi(|x|)\,(p_i-p_j)\cdot w$, which is constant on the
spherical link. Hence, with
\[
 A_w=\sum_{i<j}\HH^{d-2}\bigl(\Sigma_{ij}\cap S^{d-1}\bigr)
 \bigl((p_i-p_j)\cdot w\bigr)^2>0,
\]
we obtain
\[
 \Qf(X)=A_w\int_0^\infty\bigl(r^{d-2}|\chi'|^2
 -(d-2)r^{d-4}\chi^2\bigr)\,\dd r.
\]
Writing $\chi(r)=r^{-(d-3)/2}\varphi(\log r)$ with
$\varphi\in C_c^\infty(\RR)$ and $\sigma=\log r$, this becomes
\[
 \Qf(X)=A_w\int_\RR\bigl(|\varphi'(\sigma)|^2
 +\gamma_d|\varphi(\sigma)|^2\bigr)\,\dd\sigma.
\]
Replacing $\varphi(\sigma)$ by $\varphi(\sigma/\ell)$ and taking
$\ell$ large makes this negative when $\gamma_d<0$. In the range
$4\le d<8$, the only admissible pairs are
$(q,d)=(3,4),(3,6),(4,4)$, and $\gamma_4=\gamma_6=-7/4$.
This gives an explicit destabilizing variation in each case.
For every admissible $d\ge4$, the quotient of the Dirichlet term by
the squared $L^2$ norm of $\varphi(\sigma/\ell)$ tends to zero as
$\ell\to\infty$. The same test fields therefore prove that the
constant $\gamma_d$ in \eqref{eq:gap} is optimal.
\end{proof}

\begin{remark}\label{rem:planar-stability}
The restriction $d\ge4$ in Theorem~\ref{thm:stability} matters.
For $(q,d)=(3,2)$ the Clifford pullback consists of six equally spaced
rays. It is not minimizing, by the planar classification in
Corollary~\ref{cor:bernstein2}, but it is stable under smooth ambient
deformations. Indeed, each straight ray contributes the nonnegative
Dirichlet integral of its normal velocity, and the endpoint terms
cancel because the six unit tangents sum to zero. Thus coincidence
of the stability and minimality thresholds is asserted only in the
admissible dimensions $d\ge4$.
\end{remark}

\begin{remark}
For the inverse image of the triod under $z\mapsto\sum_{a=1}^4z_a^2$
in $\CC^4$ the constant in \eqref{eq:gap} is $1/4$. The common
junction is the quadric $\{\sum_{a=1}^4 z_a^2=0\}$, and the density
of the cluster at the origin is $45\pi/64$ by
Remark~\ref{rem:three-extra}, compared with $3/2$ for the triod.
\end{remark}

\section{Calibrations of hypercube partitions}\label{sec:hypercube}

\subsection{Hypercube clusters}
For $k\ge2$, $a\in\{1,\ldots,k\}$ and $\sigma\in\{+,-\}$ let
\[
 \Gamma_a^\sigma=\bigl\{y\in\RR^k:\ \sigma y_a>|y_b|
 \text{ for all }b\ne a\bigr\}
\]
be the open cone over the face $\{y_a=\sigma1\}$ of the cube
$[-1,1]^k$. The $2k$ face cones partition $\RR^k$ up to a null set,
and their interface is the cone over the $(k-2)$-skeleton of the
boundary of the cube. Two face cones $\Gamma_a^\sigma$,
$\Gamma_b^{\sigma'}$ with $a\ne b$ share a $(k-1)$-dimensional face,
while opposite face cones $\Gamma_a^+$, $\Gamma_a^-$ meet only at the
origin. For $k\le q\le2k$ we let $\mathscr H_{k,q}$ be the conical
$q$-cluster in $\RR^k$ obtained by merging $2k-q$ pairs of opposite
face cones, say $\Gamma_a^+\cup\Gamma_a^-$ for $a\le2k-q$, and keeping
the remaining face cones as separate chambers. Up to isometries and
relabeling it does not depend on the choice of the merged pairs.

Brakke \cite{Brakke1991} considers the $2k$ face cones with
interfacial weight $1$ between adjacent cones and weight $T\ge0$
between opposite ones, among dividing surfaces separating the faces
of the cube, and defines the critical tension $T_c(k)$ as the least $T$
for which the cone is minimizing. His tool is the flux inequality
\cite[Theorem~3.1]{Brakke1991}, due to Lawlor and Morgan for constant
fields: if divergence-free vector fields $w_1,\ldots,w_{2k}$ satisfy
$|w_i-w_j|\le a_{ij}$ for all pairs, then every dividing surface has
weighted mass at least the flux of the fields through the faces. He
reports zero critical tension for $k\ge7$ \cite{Brakke1991}.
Our calibrations have the following form. We call a family
$w_1,\ldots,w_k\in L^\infty(\RR^k;\RR^k)$ a \emph{zero-tension
calibration} of the cube if the fields are homogeneous of degree zero,
divergence free in $\mathcal D'(\RR^k)$, satisfy $|w_a-w_b|\le1$
almost everywhere, and $w_a=\sigma e_a/\sqrt2$ on $\Gamma_a^\sigma$.
The field $w_a$ is attached to both opposite cones
$\Gamma_a^\pm$; this is what makes the opposite tension vanish.
We construct such fields directly for every $k\ge6$. By the flux
inequality this yields $T_c(k)=0$ in the same range, including the
six-dimensional case left open in \cite[Section~8]{Brakke1991}.

\subsection{Construction of the vector fields}
\label{subsec:cube-analytic}
We construct the calibrations in a single chart and extend them by
symmetry. Work in a
positive leading chart $y=r(1,z)$, $r>0$, $z\in[0,1]^{k-1}$, with
indices $0,1,\ldots,k-1$. The physical fields are denoted by $X_a$, with $w_a=X_a/\sqrt2$.
These flux fields use the opposite sign from the subcalibrations
of Section~\ref{sec:prelim}: $\xi_a=-w_a$. Thus their saturation
condition is $(w_b-w_a)\cdot\nu_{ab}=1$, with the same exterior
normal convention throughout the paper.

\begin{lemma}\label{lem:cube-leading}
Let $0\le f(v)\le v$ on $[0,1]$ and put
\[
 R=(1,f(z_1),\ldots,f(z_{k-1})),\qquad
 X_0=e_0,\qquad X_a=\widetilde h_a e_a-A_aR.
\]
Suppose
$0\le\widetilde h_a\le1$ and $A_a\ge0$ for all $a$. Then
$|X_a-X_b|\le\max_c|X_c-X_0|$ for all pairs $a,b$.
\end{lemma}
\begin{proof}
If $A_b\ge A_a$, set $\delta=A_b-A_a$. The square of the norm of the
nonleading difference is
\[
 \widetilde h_a^2+\widetilde h_b^2+\delta^2|R|^2
 +2\delta(\widetilde h_af(z_a)-\widetilde h_bf(z_b)).
\]
Since $\delta\le A_b$ and $0\le\widetilde h_a f(z_a)\le1$, it is bounded
by $1+\widetilde h_b^2+A_b^2|R|^2+2A_b(1-\widetilde h_bf(z_b))
=|X_b-e_0|^2$.
\end{proof}

Separate $t=z_a$ and the remaining $k-2$ inactive variables $v$.
For a common function $f$ with $f(0)=0$, $f(1)=1$, and an amplitude
$A=A(t,v)$ symmetric in the inactive coordinates, prescribe
\begin{equation}\label{eq:cube-transport-field}
 X_{a,0}=-A,\qquad X_{a,a}=h(t)-tA,\qquad
 X_{a,b}=-Af(v_b)\quad(b\ne0,a).
\end{equation}
Here $\widetilde h_a=h-(t-f(t))A$ in Lemma~\ref{lem:cube-leading}.
Writing $g(v)=v-f(v)$ and $\lambda(v)=1+\sum_bf'(v_b)$ gives
\begin{align}
 r\operatorname{div}_yX_a&=h'-\lambda A+g\cdot\nabla_v A,
 \label{eq:cube-transport-div}\\
 |X_a-e_0|^2&=1+h^2+2A(1-th)+A^2(1+t^2+\textstyle\sum_b f(v_b)^2).
 \label{eq:cube-transport-metric}
\end{align}
These follow by differentiating $z=y'/y_0$. The metric expression is
nondecreasing in $A\ge0$ if $0\le h\le1$.

\begin{theorem}
\label{thm:cube-analytic}
For each $k\ge6$ there are bounded zero-tension calibrations of the
$k$-dimensional cube that are continuous and locally Lipschitz on
$\RR^k\setminus\{0\}$.
\end{theorem}
\begin{proof}
We explain first why dimension six requires a different choice of
$f$. If $f(v)=v$, the transport term in \eqref{eq:cube-transport-div}
vanishes and we must take $A=h'/(k-1)$. The cubic
$h(t)=(3t-t^3)/2$ satisfies the matching conditions $h(0)=0$,
$h(1)=1$ and $h'(1)=0$. It works for $k\ge7$, as we shall see below.
For $k=6$, however, at $t=0$ and $v=(1,1,1,1)$ the right-hand side
of \eqref{eq:cube-transport-metric} is $41/20>2$. To reduce $A$
near this corner we choose $f$ so that $\lambda$ increases with
$|v|^2$ and solve the resulting transport equation.

Let $k=6$ and set
\[
 f(v)=v-\tfrac16v(1-v^2),\quad
 a(t)=(1-t)(\tfrac14+\tfrac9{20}t),\quad
 h(t)=\tfrac54t+\tfrac12t^2-\tfrac34t^3.
\]
Then $h'=5a\ge0$, $h(0)=0$, $h(1)=1$, and $h'(1)=0$.
To solve the transport equation put
\[
 D_b(s)=s+(1-s)v_b^2,\qquad
 \Upsilon(s,v)=s^{18}\prod_{b=1}^4D_b(s)^{-3/2},\qquad
 J(v)=3\int_0^1 \Upsilon(s,v)\,\dd s .
\]
Here the four inactive variables have been relabeled from $1$ to $4$.
Since $D_b(s)\ge s$ for $0<s\le1$, we have $\Upsilon\le s^{12}$ and
$|\partial_{v_b}\Upsilon|\le3s^{11}$. Thus $J$ is $C^1$ up to the boundary
of the cube. Using $g(v_b)=v_b(1-v_b^2)/6$ and
$\lambda=13/3+\tfrac12\sum_bv_b^2$, we obtain
\[
 3(\lambda \Upsilon-g\cdot\nabla_v \Upsilon)
 =\left(13+\frac32\sum_b\frac{v_b^2}{D_b(s)}\right)\Upsilon
 =\partial_s(s\Upsilon).
\]
Integration gives $\lambda J-g\cdot\nabla J=1$. Moreover $J$ is
nonincreasing in each variable and $g$ has nonnegative components,
so $0<J\le1/\lambda$. We take $A=h'(t)J(v)$.
Equation~\eqref{eq:cube-transport-div} gives zero divergence.
With $S=\sum_bv_b^2$, $A\le30a/(26+3S)$. Also $h\ge t$ and
$A\le1$ (for instance $h'\le2$, $\lambda\ge26/6$), so
$0\le h-(t-f(t))A\le1$. In \eqref{eq:cube-transport-metric} use
$f(v_b)^2\le v_b^2$ and this upper bound on $A$. Completing the square
in $1/(26+3S)$ gives
\[
 |X_a-e_0|^2\le1+h^2+\frac{3(1-th+5a)^2}{23-3t^2}.
\]
Indeed $1+t^2+S=((26+3S)-(23-3t^2))/3$ and the resulting expression
is a concave quadratic in $1/(26+3S)$. The required bound by two
follows from the identity
\[
 (1-h^2)(23-3t^2)-3(1-th+5a)^2
 =\frac{(1-t)^2}{16}(125+34t+28t^2+6t^3-45t^4)\ge0.
\]
For $k\ge7$, instead choose $f(v)=v$,
$h=(3t-t^3)/2$ and $A=3(1-t^2)/(2(k-1))$. Then
$h'=(k-1)A$ and \eqref{eq:cube-transport-div} vanishes.
For $k=7$, substituting the worst case $\sum v_b^2=5$ into
\eqref{eq:cube-transport-metric} gives
\[
 2-|X_a-e_0|^2_{\mathrm{max}}=(1-t^2)^2(2-t^2)/16\ge0.
\]
For $k>7$, the terms involving $A$ decrease: the quadratic factor is
bounded by $k-1+t^2$, and $(k-1+t^2)/(k-1)^2$ decreases.
In both constructions Lemma~\ref{lem:cube-leading} gives every paired
metric inequality.

Extend the chart fields by signed permutations and homogeneity.
On the face $t=1$ we have $A=0$, $h=1$, hence $X_a=e_a$.
On a face $v_b=1$ the leading and $b$ components
coincide because $f(1)=1$; exchange of the leading coordinate and
$b$ preserves the inactive multiset and the amplitude. On a lower
face the corresponding component vanishes, by $f(0)=0$ and $h(0)=0$.
These matching conditions give a continuous, locally Lipschitz
patching across all chart faces off the origin. There are no
surface divergence measures; boundedness removes the origin in the
distributional divergence. The fields $w_a=X_a/\sqrt2$ therefore
satisfy all the zero-tension calibration conditions.
\end{proof}

\begin{proposition}\label{prop:hypercube}
Let $k\ge6$ and $k\le q\le2k$. Then $\mathscr H_{k,q}$ is a
minimizing $q$-cluster in $\RR^k$. For every $h\ge0$ with
$k+h\ge q-1$, the product $\mathscr H_{k,q}\times\RR^h$ is a
minimizing $q$-cluster in $\RR^{k+h}$ which is not congruent to
$\Sc_{q,k+h}$.
\end{proposition}

\begin{proof}
Use the fields $w_1,\ldots,w_k$ of Theorem~\ref{thm:cube-analytic}. Assign $w_a$
to the chamber containing $\Gamma_a^+$ and to the chamber containing
$\Gamma_a^-$ (to the single chamber $\Gamma_a^+\cup\Gamma_a^-$ if the
pair is merged). All differences between fields of distinct
chambers have norm at most one.

Along the common face of $\Gamma_a^\sigma$ and $\Gamma_b^\tau$,
the exterior normal of the former is
$(\tau e_b-\sigma e_a)/\sqrt2=w_b-w_a$ by continuity. Opposite
cones have no common face of positive measure. We can therefore
apply Lemma~\ref{lem:paired-general} with the negatives of the
assigned fields and $L=\{0\}$. This proves minimality for every
choice of the merged pairs.

For completeness, the same fields give zero critical tension in
Brakke's formulation. Attach $w_a$ to both opposite faces with
index $a$, and mollify all fields with the same nonnegative kernel.
The smoothed fields are divergence free, agree for opposite faces,
and have pairwise distances at most one. By the flux inequality
\cite[Theorem~3.1]{Brakke1991}, every dividing surface in
$[-1,1]^k$ has weighted area at least the sum of the outward fluxes
through the respective faces. In the limit each face contributes
$2^{k-1}/\sqrt2$ by dominated convergence. The resulting bound is
attained by the cone over the $(k-2)$-skeleton. Indeed, each of
the $2k(k-1)$ ridges spans a pyramid of base measure $2^{k-2}$
and height $\sqrt2$, giving total area
$2k(k-1)2^{k-2}\sqrt2/(k-1)=2k\,2^{k-1}/\sqrt2$.

The products are minimizing by Lemma~\ref{lem:product-general}. In
$\Sc_{q,k+h}$ every chamber is convex and any two chambers share an
interface of positive $\HH^{k+h-1}$-measure. If $q<2k$, some chamber
of $\mathscr H_{k,q}\times\RR^h$ is the disjoint union of two open
cones $(\Gamma_a^+\cup\Gamma_a^-)\times\RR^h$, hence disconnected.
If $q=2k$, the closures of $\Gamma_a^+\times\RR^h$ and
$\Gamma_a^-\times\RR^h$ meet only along $\{0\}\times\RR^h$. In both
cases the clusters are not congruent.
\end{proof}

In particular, while the Clifford examples have curved sheets, the
failure of simplicial rigidity in Proposition~\ref{prop:hypercube}
already occurs for polyhedral partitions.

\subsection{Positive-tension calibrations in dimensions four and five}
\label{subsec:positive-cube}

For the construction with all signs distinct we need only a positive
opposite tension. We give explicit polynomial profiles chosen to have
the normal traces required by the gluing argument.

\begin{proposition}\label{prop:positive-cube}
For $m=4,5$ the full signed hypercube cluster $\mathscr H_{m,2m}$
admits bounded degree-zero homogeneous divergence-free flux fields
$w_i^\sigma$ with the following properties:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $w_i^\sigma=\sigma e_i/\sqrt2$ on $\Gamma_i^\sigma$;
\item $|w_i^\sigma-w_j^\tau|\le1$ if $i\ne j$, and
 $|w_i^+-w_i^-|\le T_m$, where
 \[
 T_4=\frac{11}{8\sqrt2}<1,\qquad T_5=\frac1{\sqrt2}<1;
 \]
\item the family is equivariant under signed coordinate permutations.
 On $y_j=0$, away from the origin and up to surface-null sets, the
 normal component of $w_i^\sigma$ vanishes for $i\ne j$; for $m=5$,
 \[
 w_j^\sigma\cdot e_j=\frac{\sigma}{2\sqrt2}.
 \]
\end{enumerate}
The fields associated with the two chambers meeting along a regular
interface have continuous representatives near that interface. In
dimension five all fields are continuous and locally Lipschitz off
the origin. In particular $\mathscr H_{m,2m}$ is minimizing.
\end{proposition}
\begin{proof}
Put $r=\max_j|y_j|$ and $R=y/r$ for $y\ne0$. For a label with signed
unit vector $p=\sigma e_i$ write $t=p\cdot R\in[-1,1]$ and
$u=(1-t)/2$. Set
\[
 c_4=\tfrac12,\quad c_5=2,\qquad P(u)=1+c_m(1-u),\qquad
 h(t)=1-u^2P(u),\qquad A(t)=\frac{h'(t)}{m-1}.
\]
In a chart where a signed unit vector $p_0$ is the unique leading
label, define $X_{p_0}=p_0$, $X_{-p_0}=0$, and for every other label
\begin{equation}\label{eq:positive-cube-field}
 X_p=h(t)p-A(t)R,\qquad w_p=X_p/\sqrt2.
\end{equation}
Here the leading and opposite leading fields are also divided by
$\sqrt2$. For both profiles $0\le h\le1$, $A\ge0$, $h(1)=1$,
$A(1)=0$, and $h(-1)=0$. In the interior of a leading chart
$r\operatorname{div}X_p=h'-(m-1)A=0$, because $t$ is independent
of the radial direction $R$ and $\operatorname{div}R=(m-1)/r$.
The same is true of the constant leading and opposite leading fields.

Across a face where the leading label changes, a field given by
\eqref{eq:positive-cube-field} on both sides agrees since $r$ is
continuous. A field entering its own leading region agrees there
because $h(1)=1$ and $A(1)=0$. A field entering its opposite leading
region may have a jump, but at $t=-1$ its trace is $-A(-1)R$,
which is tangent to the chart face: $R$ lies in every linear face
containing $y$. Thus all normal traces agree. In dimension five
$A(-1)=0$, so even these fields are continuous. Integrating on the
finitely many charts away from the origin and removing a ball of
radius $\varepsilon$ (whose flux is $O(\varepsilon^{m-1})$) proves
distributional zero divergence. Near a regular interface both
participating fields are continuous by the matching at $t=1$.

For the metric bound take coordinates in which $p_0=e_0$. For a
nonleading label other than $-p_0$,
\[
 |X_p-p_0|^2=1+h^2+2A(1-th)+A^2|R|^2,
 \qquad |R|^2\le m-1+t^2.
\]
The upper bound for the last squared norm is at most two because
\[
 1-h^2-2A(1-th)-A^2(m-1+t^2)=u^2 L_m(u),
\]
where direct substitution gives
\[
 L_4(u)=\tfrac14 u(2-u),\qquad
 L_5(u)=\frac{3+38u-33u^2+12u^3-4u^4}{16}.
\]
Both are nonnegative on $[0,1]$; for $L_5$ use
$38u-33u^2\ge5u$ and $12u^3-4u^4\ge0$.
Also $|X_p|^2=|X_p-p_0|^2-1-2A\le1$, giving the bound
against $X_{-p_0}=0$.

For two nonleading labels $p,q$ belonging to distinct coordinate
axes, let $A_q\ge A_p$ and $\Delta=A_q-A_p$. Since $p\cdot q=0$,
\[
\begin{aligned}
 |X_p-X_q|^2&=h_p^2+h_q^2+\Delta^2|R|^2
             +2\Delta(h_p t_p-h_q t_q)\\
 &\le 1+h_q^2+A_q^2|R|^2+2A_q(1-h_q t_q)\\
 &=|X_q-p_0|^2\le2.
\end{aligned}
\]
Here $h_p t_p\le1$ and $1-h_q t_q\ge0$, so the inequality also
holds for negative signed coordinates. For the opposite pair on a
nonleading axis take $t\ge0$ without loss of generality and set
$H=h(t)+h(-t)$ and $D=A(t)-A(-t)$. Then
\[
 |X_p-X_{-p}|^2=H^2-2tHD+D^2|R|^2
 \le H^2-2tHD+D^2(m-1+t^2).
\]
For $m=4$ the right-hand side is $(121-10t^2+t^4)/64\le121/64$.
For $m=5$ the identities $h(t)+h(-t)=1$ and $A(t)=A(-t)$ give
exactly one. On the leading axis the opposite pair has difference
of norm one. Division by $\sqrt2$ proves (ii).
The equivariance is immediate from the formula, which also gives
(iii): on $y_j=0$ a field with label on another axis has zero
$j$th component. For $m=5$ a field with label $\sigma e_j$ has
$t=0$ and $h(0)=1/2$. This gives the claimed normal component.
Finally, on a regular interface the two participating fields are
$\sigma e_i/\sqrt2$ and $\tau e_j/\sqrt2$, and their difference
saturates the oriented normal. Lemma~\ref{lem:glue-calibration}
(applied below, with the same sign convention) proves minimality.
\end{proof}

\section{Nonconical minimizing clusters}\label{sec:nonconical}

We now give the construction described in the introduction. Its
main feature is that two calibrations on opposite sides of a
hyperplane can be joined provided their normal components agree.
The tangential components may jump. We first give the comparison
argument for fields with this regularity.

\subsection{A gluing principle for zero-divergence calibrations}

We use the flux fields of Section~\ref{sec:hypercube}, with $\nu_{ij}$ pointing out of $A_i$.
\begin{lemma}\label{lem:glue-calibration}
Let $\mathcal A=(A_1,\ldots,A_q)$ be a cluster in $\RR^d$ and let
$W_i\in L^\infty(\RR^d;\RR^d)$ satisfy
$\operatorname{div}W_i=0$ in distributions and $|W_i-W_j|\le1$
almost everywhere. Suppose that at $\HH^{d-1}$-almost every point of
$I_{ij}$ the two fields have continuous representatives in a
neighborhood of the point and
\[
 (W_j-W_i)\cdot\nu_{ij}=1.
\]
Then $\mathcal A$ is minimizing.
\end{lemma}
\begin{proof}
Put $W_i^\varepsilon=W_i*\rho_\varepsilon$ for a common nonnegative
smooth approximate identity. These fields are smooth, divergence free,
and retain the pairwise metric bound by convexity. For a compact
perturbation $\mathcal G$ of $\mathcal A$ in $U$, choose
$0\le\varphi\le1$ in $C_c^\infty(U)$ equal to one near the compact
support of the perturbation. Gauss--Green, applied to the difference
of the characteristic functions of corresponding chambers, gives
\[
 \sum_{i<j}\int_{I_{ij}^{\mathcal G}}\varphi
 (W_j^\varepsilon-W_i^\varepsilon)\cdot\nu_{ij}^{\mathcal G}
 =\sum_{i<j}\int_{I_{ij}}\varphi
 (W_j^\varepsilon-W_i^\varepsilon)\cdot\nu_{ij}.
\]
The term containing $\nabla\varphi$ vanishes because the chambers
agree on its support. The left side is at most
$\int\varphi\,\dd\PP(\mathcal G)$, and the right side converges by
bounded convergence to $\int\varphi\,\dd\PP(\mathcal A)$. The
perimeter measures agree where $\varphi\ne1$, yielding the comparison
in $U$.
\end{proof}

\subsection{Independent coordinate offsets}

For $k\ge4$ choose $a=(a_1,\ldots,a_k)\in[0,\infty)^k$ with at least
four zero entries. Put $s_i(x)=(|x_i|-a_i)_+$ and define the $2k$ signed
regions
\begin{equation}\label{eq:offset-regions}
 E_i^\pm(a)=\{x\in\RR^k:\ \pm x_i>a_i,\quad
             \pm x_i-a_i>\max_{j\ne i}s_j(x)\}.
\end{equation}
For $\sigma\in\{-1,1\}$ these regions have the equivalent description
\begin{equation}\label{eq:offset-halfspaces}
 E_i^\sigma(a)=\bigl\{x:\ \sigma x_i>a_i,\quad
 \sigma x_i-\tau x_j>a_i-a_j
 \text{ for every }j\ne i,\ \tau\in\{-1,1\}\bigr\}.
\end{equation}
Thus each signed region is a nonempty intersection of open half-spaces,
and in particular is convex.
Fix a subset $M\subset\{1,\ldots,k\}$ of cardinality $2k-q$ and merge
$E_i^+(a)$ and $E_i^-(a)$ exactly when $i\in M$. Denote the resulting
partition by $\mathscr B_{k,q}(a;M)$. These are nonempty open
polyhedral regions (a merged region has two components). The exceptional
set where no unique positive maximum exists is Lebesgue-null: the
maximum is positive except where all unshifted coordinates vanish,
and a tie of positive values lies in finitely many affine hyperplanes.
Thus this is a cluster of locally finite perimeter.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.82cm,y=0.82cm,line cap=round,line join=round,
                    every node/.style={font=\small}]
\begin{scope}[shift={(-4,0)}]
  \fill[black!6] (0,0)--(-2.2,2.2)--(2.2,2.2)--cycle;
  \fill[black!6] (0,0)--(-2.2,-2.2)--(2.2,-2.2)--cycle;
  \draw[gray!65,->] (-2.45,0)--(2.6,0) node[right] {$x_1$};
  \draw[gray!65,->] (0,-2.45)--(0,2.6) node[above] {$x_k$};
  \draw[thick] (-2.2,-2.2)--(2.2,2.2);
  \draw[thick] (-2.2,2.2)--(2.2,-2.2);
  \fill (0,0) circle (1.8pt);
  \node at (0.62,1.72) {$E_k^+$};
  \node at (0.62,-1.72) {$E_k^-$};
  \node at (1.65,0.42) {$E_1^+$};
  \node at (-1.65,0.42) {$E_1^-$};
  \node[font=\small\bfseries] at (0,-2.9) {Hypercube: $a_k=0$};
\end{scope}
\begin{scope}[shift={(4,0)}]
  \fill[black!6] (0,0.65)--(-1.55,2.2)--(1.55,2.2)--cycle;
  \fill[black!6] (0,-0.65)--(-1.55,-2.2)--(1.55,-2.2)--cycle;
  \draw[gray!65,->] (-2.45,0)--(2.6,0) node[right] {$x_1$};
  \draw[gray!65,->] (0,-2.45)--(0,2.6) node[above] {$x_k$};
  \draw[thick] (-1.55,2.2)--(0,0.65)--(1.55,2.2);
  \draw[thick] (-1.55,-2.2)--(0,-0.65)--(1.55,-2.2);
  \draw[thick] (0,-0.65)--(0,0.65);
  \fill (0,0.65) circle (1.8pt);
  \fill (0,-0.65) circle (1.8pt);
  \node[anchor=east,fill=white,inner sep=1pt] at (-0.12,0.65) {$a_k$};
  \node[anchor=east,fill=white,inner sep=1pt] at (-0.12,-0.65) {$-a_k$};
  \node at (0.48,1.92) {$E_k^+$};
  \node at (0.48,-1.92) {$E_k^-$};
  \node at (1.65,0.42) {$E_1^+$};
  \node at (-1.65,0.42) {$E_1^-$};
  \node[font=\small\bfseries] at (0,-2.9) {Offset: $a_k>0$};
\end{scope}
\end{tikzpicture}
\caption{Sections in the $(x_1,x_k)$-plane, with all other coordinates
zero, of the unmerged models with $a_1=\cdots=a_{k-1}=0$.
The shifted interfaces satisfy $x_k=\pm(a_k+|x_1|)$.
For $a_k>0$ the tangent partition at either vertex $\pm a_ke_k$ is a hybrid cone with $2k-1$ nonempty chambers.
The diagrams are sections of clusters minimizing in $\RR^k$ for
$k\ge5$; no planar minimality is asserted.}
\label{fig:offset}
\end{figure}

\begin{theorem}\label{thm:offset}
For every $k\ge6$, $k\le q\le2k$ and every offset vector $a$ with at
least six zero entries, $\mathscr B_{k,q}(a;M)$ is minimizing.
Its Euclidean products are minimizing as well. If some $a_i>0$, the
cluster is not conical with respect to any point, and it has the unique
blow-down $\mathscr H_{k,q}$ (with the specified labels). In particular,
for $k\ge7$ there are nonconical entire minimizing $q$-clusters in
$\RR^k$ for every $k\le q\le2k$.
\end{theorem}
\begin{proof}
Let $J_0=\{i:a_i=0\}$ and fix $i_0\in J_0$. Divide the space into
finitely many open rectangular regions, according to whether, for each
$i\notin J_0$, $x_i<-a_i$, $-a_i<x_i<a_i$, or $x_i>a_i$. The
coordinate planes delimiting these regions have zero Lebesgue measure.
On any one region let $J$ consist of $J_0$ and all the coordinates
outside their central intervals. In the coordinate space $\RR^J$ put
\[
 y_i=x_i\quad(i\in J_0),\qquad
 y_i=x_i-\operatorname{sgn}(x_i)a_i\quad(i\in J\setminus J_0).
\]
Then $s_i=|y_i|$ for $i\in J$ and $s_i=0$ otherwise. On this region use
the zero-tension calibration $(w_i^J)_{i\in J}$ of
Theorem~\ref{thm:cube-analytic}, transported by the coordinate
identification and extended by zero in the complementary directions.
It is available because $|J|\ge6$. For a label arising from coordinate
$i$ use the field
\begin{equation}\label{eq:glue-fields}
 W_i(x)=\begin{cases}
  w_i^J(y)&i\in J,\\
  w_{i_0}^J(y)&i\notin J.
 \end{cases}
\end{equation}
Here and below the notation on the right includes extension by zero;
if the opposite signs of a coordinate have distinct labels, both
receive the same field. An inactive label is absent from the region,
so the assignment of the field $w_{i_0}^J$ does not affect saturation.
Within each rectangular region all fields are bounded, divergence free
in distributions by the product construction, and obey the pairwise
bound. On any interface with unique leading pair $(i,\sigma)$ and
$(j,\tau)$, with $i,j\in J$ distinct, the fields are respectively
$\sigma e_i/\sqrt2$ and $\tau e_j/\sqrt2$, by continuity from the
corresponding chambers. The exterior normal of the former chamber is
$(\tau e_j-\sigma e_i)/\sqrt2$, so the flux identity holds.

It remains to check the distributional divergence across the cut
planes. The fields constructed in Theorem~\ref{thm:cube-analytic} are
equivariant under signed coordinate reflections (the coordinate index
of a field is unchanged by a sign reflection). Thus for every active
field $w_i^J$, its $j$th component vanishes on $y_j=0$, at every point
other than $y=0$. Consider a face between two rectangular regions,
lying in $x_j=a_j$ or $x_j=-a_j$ with $a_j>0$. On the active side,
$y_j=0$ on that face, so the normal trace vanishes for every field,
including those assigned to inactive labels. On the inactive side,
all fields have zero $j$th component by construction. The trace
agreement holds off the intersections of cut planes and the affine
sets $y=0$, all of which are $\HH^{k-1}$-null. To justify the
integration by parts, one can first remove an $\varepsilon$-tube
around $y=0$ in each rectangular region: the cutoff error for bounded
fields on a compact set is $O(\varepsilon^{|J|-1})$, which tends to
zero. Gauss--Green on the remaining rectangular pieces cancels the
normal traces on all common faces; intersections of the cut planes
have codimension at least two and contribute no face integrals.
Consequently $\operatorname{div}W_i=0$ on the whole space.

No interface of positive $\HH^{k-1}$-measure lies in a cut plane.
Indeed, the entering or leaving coordinate has score zero there;
where the maximum is positive, any tie between other scores is a
further independent affine equality within that plane. Where the
maximum vanishes, all coordinates in $J_0$ vanish. Therefore, almost
everywhere on the interfaces, the fields have continuous local
representatives within a single rectangular region, away from $y=0$.
Lemma~\ref{lem:glue-calibration} applies. Products are minimizing by
Lemma~\ref{lem:product-general}.

If $a_i>0$, the two opposite signed regions of coordinate $i$ are
nonempty, convex and have closures separated by distance $2a_i$:
all points of the two closures satisfy respectively $x_i\ge a_i$ and
$x_i\le-a_i$, and the points $\pm a_i e_i$ belong to the closures.
If the labels are distinct, a center of conicity would belong to both
closures. If they are merged, these two regions are exactly the two
connected components of the canonical open chamber, and a center of
conicity must belong to the closure of each component (follow the ray
from a point of the component toward the center). Both conclusions
are impossible. The argument also applies after taking a Euclidean
product. The canonical open representatives are invariant under
homotheties whenever the underlying BV partition is invariant up to
null sets, by Lemma~\ref{lem:density}.

Finally $R^{-1}\mathscr B_{k,q}(a;M)=\mathscr B_{k,q}(a/R;M)$.
At almost every point the values $|x_1|,\ldots,|x_k|$ have a
unique positive maximum. Its coordinate, sign and label are also
those of the perturbed scores $(|x_i|-a_i/R)_+$ for all sufficiently
large $R$. Dominated convergence on bounded sets proves the unique
labeled blow-down assertion.
\end{proof}

\begin{remark}\label{rem:offset-nonuniqueness}
These clusters have the same blow-down although their exterior data differ. For instance, take
only $a_k>0$ and fix the labels. If this coordinate is merged, the
distance between the two connected components of its chamber is
$2a_k$; if it is split, the distance between its two opposite chambers
is $2a_k$. In the latter case these are the only pair of distinct
chambers with positive separation: chambers associated with different
coordinates meet at positive-score ties, and all other opposite pairs
have intersecting closures. In the former case the other disconnected
chambers have zero distance between their components. Thus in either
case different positive offsets yield noncongruent clusters, even
allowing relabeling. With several positive offsets the construction
provides independent geometric parameters; we do not assert a
classification of all clusters with that blow-down.
\end{remark}

\subsection{Offsets with only four or five unshifted coordinates}
\label{subsec:positive-offset}

The preceding gluing argument can be used without requiring zero
opposite tension in every active dimension. The only additional
issue is the normal trace of a label which is absent on one side of
a cut plane.

\begin{theorem}\label{thm:positive-offset}
Let $k\ge4$ and let $a$ be a vector of nonnegative offsets with at
least four zero entries. If all $2k$ signed labels are distinct,
$\mathscr B_{k,2k}(a;\varnothing)$ is minimizing. If at least five
entries are zero, one may also merge any pairs of signs associated
with strictly positive offsets. For all these clusters, Euclidean
products are minimizing; if $a\ne0$, the cluster is nonconical
about every point and has the unique labeled blow-down
$\mathscr H_{k,q}$, where $q$ is the number of retained labels.
In the unmerged case all chambers are convex. A single positive
offset gives a family of pairwise noncongruent clusters.
\end{theorem}
\begin{proof}
Use the rectangular decomposition and the coordinates $y\in\RR^J$
of the proof of Theorem~\ref{thm:offset}. Let $m=|J|$.
In each rectangle, for active labels use the fields of
Proposition~\ref{prop:positive-cube} when $m=4,5$, and the fields of
Theorem~\ref{thm:cube-analytic} when $m\ge6$. In the latter case the
two signed labels on an active axis receive the same field. All
fields are extended by zero in the complementary directions.
Before making any merges, let
\[
 \overline w=\frac1{2m}\sum_{i\in J,\ \sigma=\pm1}w_i^\sigma,
 \qquad b_m=\begin{cases}1/(2\sqrt2)&m=4,\\0&m\ge5.\end{cases}
\]
For each inactive label $\sigma e_j$, $j\notin J$, assign
\begin{equation}\label{eq:positive-inactive}
 W_j^\sigma=\overline w+\sigma b_m e_j.
\end{equation}
These fields have zero distributional divergence within the rectangle:
$\overline w$ is the mean of divergence-free fields extended by
zero, and the added vector is constant. The same is true for the
active fields. By the pairwise metric bound in the active set,
$|w_i^\sigma-\overline w|\le1-1/(2m)$. Orthogonality therefore gives
\[
 |w_i^\sigma-W_j^\tau|^2\le (1-1/(2m))^2+b_m^2\le1;
\]
when $m=4$ the bound is $49/64+1/8=57/64$. Two inactive fields have
difference of norm at most $2b_m\le1$. If there are five unshifted
coordinates and a shifted pair is merged, its two fields agree in
every rectangle: when active it belongs to a chart of dimension at
least six, and when inactive $b_m=0$. Hence the assignment descends
to the merged labels.

Consider a cut plane on which coordinate $j$ becomes active, so the
two active dimensions are $m$ and $m+1$. On the active side,
$y_j=0$. For labels on all other active axes the normal component
vanishes by symmetry, or directly by the formula in
Proposition~\ref{prop:positive-cube}. The two labels on axis $j$
have normal components $\sigma b_m$ in the $e_j$ direction: this
is (iii) of Proposition~\ref{prop:positive-cube} if $m=4$, and
reflection symmetry of the zero-tension fields otherwise. These are
exactly the components assigned by \eqref{eq:positive-inactive} on
the inactive side. Any label on a different inactive axis has zero
normal component on the lower-dimensional side and also on the
higher-dimensional side: in the latter mean the two components on
axis $j$ cancel, while the other active fields have zero normal
component. The same traces hold on $x_j=-a_j$: on that side
$y_j=x_j+a_j$, and the normal components on both sides are still
expressed in the fixed direction $e_j$.

The possible internal jumps of the four-dimensional active fields
are tangential, as proved in Proposition~\ref{prop:positive-cube};
this also holds for their mean. Thus all distributional divergence
terms vanish, using the same tube-cutoff argument as in the proof of
Theorem~\ref{thm:offset}. Every regular interface in a rectangle
is between two active labels and has the saturation property by
the corresponding cube calibration. The participating fields are
continuous near the interface away from chart junctions of
codimension at least two, even in dimension four. No interface of
positive surface measure is contained in a cut plane, as in the
proof of Theorem~\ref{thm:offset}. Lemma~\ref{lem:glue-calibration}
now proves minimality.

Products are minimizing by Lemma~\ref{lem:product-general}.
The geometric arguments in Theorem~\ref{thm:offset} and
Remark~\ref{rem:offset-nonuniqueness} give the remaining assertions:
the opposite signed regions with a positive offset have closures
separated by $2a_i$, and dilations replace $a$ by $a/R$. Convexity in
the unmerged case follows directly from \eqref{eq:offset-halfspaces}.
For a single positive offset, different values give different
separation distances.
\end{proof}

In particular, for $k=5$ the choice $a=(0,0,0,0,a_5)$ proves the
ten-chamber assertion of Theorem~\ref{thm:nonconical-intro}. For
$k=6$ one can also merge the two shifted signs, obtaining a
nonconical minimizing $11$-cluster in $\RR^6$. In dimension four
the theorem only gives the unshifted cube; the construction with a
nonzero offset would require a minimizing three-dimensional cube in
the slab, which is not available at unit tensions by Brakke's
comparison \cite[Section~6]{Brakke1991}. Indeed, a compact perimeter-
decreasing perturbation of the three-dimensional cube gives one of its
product with a line by using the perturbation on a sufficiently long
interval and paying a bounded cost on the two ends. A rescaling places
this competitor entirely in the slab. This is an obstruction to
this particular geometry, not a nonexistence result for all
nonconical clusters in dimension four.

\begin{corollary}\label{cor:convex-offset}
For every $k\ge5$ there are nonconical minimizing $2k$-clusters in
$\RR^k$ with all chambers convex and with the unique blow-down
$\mathscr H_{k,2k}$. The same holds for their Euclidean products.
\end{corollary}
\begin{proof}
Choose one positive offset and leave the other $k-1$ offsets zero,
without merging any signs. Theorem~\ref{thm:positive-offset} applies
because $k-1\ge4$. Convexity follows from
\eqref{eq:offset-halfspaces}.
\end{proof}

\subsection{Hybrid cones}

For $k\ge5$ use the signed regions determined by
\begin{equation}\label{eq:hybrid-scores}
 \max\{|x_1|,\ldots,|x_{k-1}|,x_k\}.
\end{equation}
There are $2k-1$ initial labels: the first $k-1$ pairs of signs and the
single positive $k$th region. Merge any $2k-1-q$ of the first $k-1$
pairs to obtain $\mathscr K_{k,q}$, for $k\le q\le2k-1$.
The last region is $\{x_k>\max_{i<k}|x_i|\}$; on $x_k<0$ the
partition is cylindrical over the $(k-1)$-dimensional cube.

\begin{theorem}\label{thm:hybrid}
For $k\ge7$ and $k\le q\le2k-1$, and also for $k=5,6$ and
$q=2k-1$, the conical cluster $\mathscr K_{k,q}$ in $\RR^k$ is minimizing. Neither it nor any of its
Euclidean products is congruent to a simplex cluster or a merged
hypercube cluster (of any admissible underlying dimension).
\end{theorem}
\begin{proof}
For $k\ge7$, take $a_k>0$ and all other offsets zero in
Theorem~\ref{thm:offset}; merge the two $k$th signs and choose the
remaining merges as above. For $k=5,6$, use the unmerged cluster of
Theorem~\ref{thm:positive-offset}. In either case the translated and
rescaled partition at $a_ke_k$ agrees with \eqref{eq:hybrid-scores}
on every fixed bounded set for sufficiently small scales, up to null
sets (in the unmerged case the negative $k$th chamber is absent on
that set). A compact perturbation of the hybrid partition can thus be
used on a bounded comparison domain for the rescaled offset cluster,
leaving all chambers unchanged outside that domain and leaving the
absent label empty inside it. Minimality of the offset cluster gives
the desired perimeter inequality. 
The products are minimizing by Lemma~\ref{lem:product-general}.
The noncongruence assertions are verified after Lemma~\ref{lem:model-densities} below.
\end{proof}

\subsection{Densities of the models}\label{subsec:model-densities}

Let $G_1,G_2,\ldots$ be independent standard normal variables and set
\begin{equation}\label{eq:model-densities}
 \vartheta_q=\sqrt\pi\,\mathbb E\max_{i\le q}G_i,
 \qquad \eta_k=\sqrt\pi\,\mathbb E\max_{i\le k}|G_i|.
\end{equation}
\begin{lemma}\label{lem:model-densities}
With the normalization of Definition~\ref{def:cluster}, the densities
at the origin of the simplex, hypercube and hybrid clusters are,
respectively,
\[
 \Theta(\Sc_{q,d},0)=\vartheta_q,\qquad
 \Theta(\mathscr H_{k,q},0)=\eta_k,\qquad
 \Theta(\mathscr K_{k,q},0)=\tfrac12(\eta_{k-1}+\eta_k).
\]
These identities are unchanged by cylindrical extension. Moreover,
$\eta_k<\eta_{k+1}$, $\vartheta_q<\eta_k$ if $q\le2k$, and
$\vartheta_q<(\eta_{k-1}+\eta_k)/2$ if $q\le2k-1$ (in the ranges
where the clusters are defined).
\end{lemma}
\begin{proof}
For a convex piecewise linear homogeneous function $f(x)=\max_l v_l\cdot x$
in $\RR^m$, its distributional Laplacian is the sum over active
facets of $|v_l-v_j|\HH^{m-1}$ restricted to the facet. This follows
by integration by parts on the linearity regions; lower-dimensional
intersections carry no surface term. Gaussian integration by parts,
justified by cutoffs at infinity, gives
\[
 \int_{\RR^m}(2\pi)^{-m/2}e^{-|x|^2/2}\,\dd(\Delta f)(x)
 =\mathbb E[G\cdot\nabla f(G)]=\mathbb E f(G).
\]
Here $G$ is a standard Gaussian vector in $\RR^m$ and the last
identity is Euler's identity. For any conical interface of density
$\theta$, radial integration of its perimeter measure gives Gaussian
weighted mass $\theta/\sqrt{2\pi}$: the ratio to a hyperplane is
$\theta$ at every radius. If all active gradient jumps have length
$\sqrt2$, then $\theta=\sqrt\pi\,\mathbb E f(G)$.
For the simplex take $f=\max_{i\le q}x_i$ on $\RR^q$, which gives
the simplex partition extended along the diagonal. For the cube take
$f=\max_{i\le k}|x_i|$; for the hybrid use \eqref{eq:hybrid-scores}.
All active jumps have length $\sqrt2$ in these three cases. Opposite
signs never share an interface of positive surface measure, so merging
them does not change the result. Cylindrical invariance of density
follows by integrating the Gaussian mass in the added coordinates.
The hybrid expectation is the mean of the two consecutive cube
expectations, by conditioning on the sign of $G_k$.

Strict increase of $\eta_k$ follows by coupling the maxima and using
the positive probability that the new absolute value exceeds all the
others. Write $\Phi$ for the standard normal distribution function.
For $t\ge0$, the cube distribution function is $(2\Phi(t)-1)^k$,
and the hybrid one is $(2\Phi(t)-1)^{k-1}\Phi(t)$. These are strictly
less, for finite $t\ge0$, than $\Phi(t)^{2k}$ and $\Phi(t)^{2k-1}$,
respectively, by $2\Phi(t)-1<\Phi(t)^2$. For $t<0$ both distributions
vanish, whereas the maximum of $q$ independent Gaussians has positive
distribution function $\Phi(t)^q$. Stochastic domination, strict on
an interval, gives the two asserted inequalities of expectations.
\end{proof}

The density of $\mathscr K_{k,q}$ is strictly between consecutive
hypercube densities, and is strictly greater than $\vartheta_q$. A
congruence between cones preserves their density at infinity, which
is the apex density of each cone. Lemma~\ref{lem:model-densities}
therefore proves the remaining claim of Theorem~\ref{thm:hybrid}.

\begin{remark}\label{rem:clifford-density}
The Clifford clusters also satisfy the strict simplex density bound
in every admissible dimension $d\ge4$. In fact, if $d=2m$, then
\begin{equation}\label{eq:clifford-density}
 \Theta(\mathcal E_d^{(q)},0)=\vartheta_q\,\lambda_m,\qquad
 \lambda_m=\frac{2^{2-m}\sqrt\pi\,\Gamma(m-1/2)}{\Gamma(m/2)^2}>1.
\end{equation}
To see this, fix a pair $i,j$. Its sheet is a subset of the balanced
Simons cone $F_{p_i-p_j}=0$. On the link of that cone, the map
$F/|F|$ is defined off a surface-null set, by the submersion property
of $F$. Its pushforward of normalized surface measure is uniform on
the target equator: rotations fixing the normal $p_i-p_j$ lift to
orthogonal symmetries of the Clifford representation. More explicitly,
products of Clifford generators for unit vectors implement target
rotations by conjugation; these include the rotations fixing the
normal, transitive on the equator if $q\ge4$. For $q=3$, conjugation by
the generator in the normal direction exchanges the two equatorial
points while preserving the link. The same fraction of the equator
selects the active sheet as in the flat simplex partition, whose
comparison hyperplane has uniform equatorial directions; it is
specified by the inequalities $p_i\cdot F>p_l\cdot F$ for the remaining
labels. The Simons link is $S^{m-1}(1/\sqrt2)\times
S^{m-1}(1/\sqrt2)$, whose area divided by that of $S^{2m-2}$ gives
$\lambda_m$. Summing the equal angular fractions over the pairs proves
\eqref{eq:clifford-density}. When $q=3$ the nonzero zero fibre is of
codimension one in the Simons cone, hence also link-null; the same
submersion argument works for every $q\ge3$, including the case of an
empty zero fibre on the link. Finally
$\lambda_{m+2}/\lambda_m=1-1/(4m^2)$ and Stirling's formula gives
$\lambda_m\to\sqrt2$; thus both parity subsequences are strictly
decreasing to $\sqrt2$. This proves the claimed strict bound. The
argument applies independently of minimality.
\end{remark}

\section{A Bernstein problem for minimizing clusters}\label{sec:bernstein}

In this section we return to the two questions raised in the
introduction. We recall that every chamber of a minimizing cluster
has infinite measure by Lemma~\ref{lem:density}. For the related
problem in which one chamber has prescribed finite volume and two
have infinite volume, see \cite{BronsardNovack2026,BNNS2025,NPT2025b,NeumayerNovackSkorobogatova2026}.
In view of Theorem~\ref{thm:three-intro} and the classification in
dimensions two and three, we propose the following conjectures.

\begin{conjecture}\label{conj:bernstein}
Let $q\in\{3,4\}$ and $4\le d\le7$. Every minimizing $q$-cluster in
$\RR^d$ coincides, up to isometries and relabeling of the chambers,
with $\Sc_{q,d}$.
\end{conjecture}

\begin{conjecture}\label{conj:coneBernstein}
Let $q\in\{3,4\}$ and $4\le d\le7$. Every conical minimizing
$q$-cluster in $\RR^d$ coincides, up to rotations and relabeling of
the chambers, with $\Sc_{q,d}$.
\end{conjecture}

In dimensions $q-1\le d\le3$ both rigidity statements hold, by
Theorem~\ref{thm:bernstein3} and Corollary~\ref{cor:bernstein2}
below. The range $d\le7$ is suggested by the two-phase theory, where
minimizing hypercones in $\RR^d$ are flat exactly when $d\le7$
\cite{Simons1968,BDGG1969}; this is an analogy rather than evidence,
and the multiphase threshold may well be different. The conical
statement is formally weaker; in Section~\ref{sec:persistence} we
prove that the two are equivalent, by a topological argument which
works for every number of phases and every $d\ge q-1$. For three
phases a stronger reduction follows from the density bound of Hirsch
and Marini \cite{HirschMarini2020}; see
Corollary~\ref{cor:three-phase-rigidity}. We do not 
propose analogous conjectures for $q\ge5$: by
Corollary~\ref{cor:dstar-large}, simplex rigidity fails for every
$q\ge7$ already in the lowest dimension $q-1$ where the simplex
cluster exists.

\subsection{Dimensions two and three}

The classification relevant to our problem is that of David
\cite[Theorem~1.9]{David2009}: every nonempty reduced, two-dimensional
\emph{Mumford--Shah minimal set} in $\RR^3$, that is, a minimizer
among closed sets preserving the separation of exterior points, is a
cone of type $P$ (a plane), $Y$, or $T$. Our problem has a built-in
separation constraint, and the following lemma identifies the needed
implication.

\begin{lemma}\label{lem:MS}
Let $\mathcal A=(A_1,\ldots,A_q)$ be a minimizing $q$-cluster in
$\RR^3$, with interface $K$. Then $K$ is a reduced Mumford--Shah
minimal set in the sense of \cite[Definitions~1.4 and~2.12]{David2009}.
\end{lemma}

\begin{proof}
Let $\Lambda$ be a Mumford--Shah competitor in a ball $B$.
We may suppose $\HH^2(\Lambda\cap B)<\infty$. Exterior points carrying
different labels belong to different components of $\RR^3\setminus K$,
so the separation condition puts them in different components of
$\RR^3\setminus\Lambda$. Thus \eqref{eq:sepchain} applies with
$Q=\overline B$. The sets agree on $\partial B$ for an open comparison
ball, so its contribution cancels. This proves the comparison, and
reducedness follows from Lemma~\ref{lem:density}.
\end{proof}

\begin{theorem}\label{thm:bernstein3}
Every minimizing $q$-cluster in $\RR^3$, with $q\ge2$, has
$q\in\{2,3,4\}$ and coincides, up to isometries and relabeling,
with $\Sc_{q,3}$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:MS} and David's classification, the interface $K$
is a plane, a $Y$-cone, or a $T$-cone, up to rigid motions. These
have two, three and four complementary components, respectively, and
each chamber is a union of components. In each of the three models
all components are pairwise adjacent along faces of positive surface
measure. They must therefore carry distinct labels, because every
face of $K$ belongs to the support of the cluster perimeter. Since
all chambers are nonempty, this gives precisely the three stated
simplex partitions, with two, three or four labels, respectively.
\end{proof}

David's theorem concerns global Mumford--Shah competitors that
preserve the separation of exterior points. Lemma~\ref{lem:MS}
uses precisely that competitor class and not arbitrary deformations
of the interface. Recently, Caselli and Lihn
\cite[Theorem~1.2]{CaselliLihn2026} completed the classification of all entire reduced
Almgren-minimizing sets in $\RR^3$, without assuming preservation of
separation; their work handles the tetrahedral blow-down case.
Theorem~\ref{thm:bernstein3} does not rely on this result, although
it also follows from it together with Lemma~\ref{lem:separation}.

\begin{lemma}\label{lem:product-general}
If $\mathcal A$ is a minimizing $q$-cluster in $\RR^d$, then
$\mathcal A\times\RR^h$ is a minimizing $q$-cluster in $\RR^{d+h}$
for every integer $h\ge0$.
\end{lemma}

\begin{proof}
It suffices to add one variable. Let $\mathcal F$ be a compact
perturbation of $\mathcal A\times\RR$, and choose a bounded open set
$U\subset\RR^d$ and $\ell>0$ such that the perturbation is
compactly contained in $U\times(-\ell,\ell)$. By the slicing
theorem for $\mathrm{BV}$ functions \cite[Chapter~3]{AFP2000},
\[
 \PP(\mathcal F;U\times(-\ell,\ell))
 \ge\int_{-\ell}^{\ell}\PP(\mathcal F^\tau;U)\,\dd\tau
 \ge2\ell\,\PP(\mathcal A;U)
 =\PP(\mathcal A\times\RR;U\times(-\ell,\ell)),
\]
where $\mathcal F^\tau$ is the slice at height $\tau$. For almost
every $\tau$, $\mathcal F^\tau$ is a compact perturbation of
$\mathcal A$ in $U$, so the second inequality is the minimality of
$\mathcal A$. Induction gives the general case.
\end{proof}

\begin{corollary}\label{cor:bernstein2}
Every minimizing $q$-cluster in $\RR^2$, with $q\ge2$, has $q=2$
or $q=3$ and coincides, up to isometries and relabeling, with
$\Sc_{q,2}$.
\end{corollary}

\begin{proof}
If $\mathcal A$ is a minimizing $q$-cluster in $\RR^2$, then
$\mathcal A\times\RR$ is minimizing in $\RR^3$ by
Lemma~\ref{lem:product-general}, hence congruent to $\Sc_{q,3}$ by
Theorem~\ref{thm:bernstein3}, and invariant under translations in
the added direction. The cluster $\Sc_{q,3}$ is invariant only under
translations along its spine, because the vectors $p_i-p_j$ span
$\RR^{q-1}$. For $q=4$ the spine is a point, a contradiction. For
$q=3$ the spine is a line parallel to the added direction, and an
orthogonal slice recovers $\mathcal Y_2$. For $q=2$ the separating
plane contains the added direction, so the orthogonal slice is a
line and recovers $\Sc_{2,2}$.
\end{proof}

\subsection{Topological persistence of simplex junctions}
\label{sec:persistence}
In this subsection $q\ge3$ and $d\ge q-1$ are arbitrary. By Lemma~\ref{lem:density}, after decreasing the uniform constant
$c_{d,q}$ if necessary, a minimizing $q$-cluster $\mathcal A$ in
$\RR^d$, with open chambers, satisfies the uniform nondegeneracy
\begin{equation}\label{eq:phase-nondegeneracy}
 |A_i\cap B_\rho(x)|\ge c_{d,q}\,\omega_d\,\rho^d
 \quad\text{for }x\in\overline{A_i},\ \rho>0.
\end{equation}
Indeed, if $\operatorname{dist}(x,\partial A_i)\ge\rho/2$, the ball
$B_{\rho/2}(x)$ lies in $A_i$ up to its boundary; otherwise apply
\eqref{eq:volden} at a boundary point within distance $\rho/2$ of $x$,
using a ball of radius $\rho/2$ contained in $B_\rho(x)$.

\begin{lemma}\label{lem:distance-convergence}
Let $\mathcal A^n=(A_1^n,\ldots,A_q^n)$ be $q$-clusters in $\RR^d$
with open chambers satisfying \eqref{eq:phase-nondegeneracy} with a
constant independent of $n$, and suppose that
$\mathbf1_{A_i^n}\to\mathbf1_{S_i}$ in $L^1_{\rm loc}(\RR^d)$ for
each $i$, where $(S_1,\ldots,S_q)$ is a partition of $\RR^d$, up to
a null set, into nonempty open sets.
Then
\[
 \operatorname{dist}(\,\cdot\,,\overline{A_i^n})
 \longrightarrow
 \operatorname{dist}(\,\cdot\,,\overline{S_i})
\]
locally uniformly, for each $i$.
\end{lemma}

\begin{proof}
Fix $i$ and a point $x$. For the lower bound, suppose by
contradiction that along a subsequence there are
$z_n\in\overline{A_i^n}$ with $z_n\to z$ and
$|z-x|<\operatorname{dist}(x,\overline{S_i})$. Choose $\rho>0$ so
small that $B_{2\rho}(z)$ is disjoint from $S_i$. For large $n$ we
have $B_\rho(z_n)\subset B_{2\rho}(z)$, so
\eqref{eq:phase-nondegeneracy} gives $|A_i^n\cap B_{2\rho}(z)|\ge
c_{d,q}\omega_d\rho^d$, whereas $L^1_{\rm loc}$ convergence gives
$|A_i^n\cap B_{2\rho}(z)|\to0$, a contradiction.

For the upper bound, fix $\varepsilon>0$ and choose $z\in S_i$ with
$|x-z|<\operatorname{dist}(x,\overline{S_i})+\varepsilon/2$. Choose
$\rho<\varepsilon/2$ with $B_\rho(z)\subset S_i$. By $L^1$
convergence, $A_i^n$ meets $B_\rho(z)$ for all large $n$, hence
$\operatorname{dist}(x,\overline{A_i^n})<
\operatorname{dist}(x,\overline{S_i})+\varepsilon$. This proves
pointwise convergence; since all distance functions are
$1$-Lipschitz, the convergence is locally uniform.
\end{proof}

\begin{lemma}\label{lem:simplex-persistence}
Let $\mathcal A=(A_1,\ldots,A_q)$ be a minimizing $q$-cluster in
$\RR^d$ which admits a blow-down
\[
 R_n^{-1}\mathcal A\longrightarrow\Sc_{q,d}
 \qquad\text{in }L^1_{\mathrm{loc}}(\RR^d),\qquad R_n\to\infty,
\]
up to an isometry fixing the origin and a permutation of labels.
Then all the chambers meet at some point:
\begin{equation}\label{eq:simplex-point}
 \bigcap_{i=1}^q\overline{A_i}\ne\varnothing.
\end{equation}
More precisely, for every $\rho>0$ and all sufficiently large $n$,
the intersection of the closures of the chambers of
$R_n^{-1}\mathcal A$ meets the transverse disc
$\mathbb D_\rho=\{(y,0):|y|\le\rho\}\subset\RR^{q-1}\times\RR^{d-q+1}$.
\end{lemma}

\begin{proof}
Write $\mathcal A^n=R_n^{-1}\mathcal A$, let $S_i=C_i\times
\RR^{d-q+1}$ be the chambers of $\Sc_{q,d}$, and put
$d_i^n(x)=\operatorname{dist}(x,\overline{A_i^n})$. By
Lemma~\ref{lem:distance-convergence}, these functions converge
locally uniformly to $d_i^0(x)=\operatorname{dist}(x,\overline{S_i})$.
Let $\Delta^{q-1}=\{w\in[0,1]^q:\sum_iw_i=1\}$. At any point with
$D_n(x)=\sum_id_i^n(x)>0$ define
\begin{equation}\label{eq:distance-map}
 \Phi_n(x)=\bigl(d_1^n(x),\ldots,d_q^n(x)\bigr)/D_n(x).
\end{equation}
Since the closures of the chambers cover $\RR^d$, at least one
coordinate of $\Phi_n$ vanishes, so $\Phi_n$ takes values in
$\partial\Delta^{q-1}$; moreover, $D_n(x)=0$ if and only if $x$
belongs to all $q$ chamber closures.

We claim that the restriction of $\Phi_0$ to the transverse sphere
$\partial \mathbb D_\rho\simeq S^{q-2}$ has degree $\pm1$ as a map into
$\partial\Delta^{q-1}\simeq S^{q-2}$. Put $M(y)=\max_j(p_j\cdot y)$
for $|y|=\rho$, which is positive because the simplex is centered and
full dimensional, and
\begin{equation}\label{eq:simplex-degree-map}
 g_i(y)=\frac{M(y)-p_i\cdot y}{q\,M(y)}.
\end{equation}
Since $\sum_ip_i=0$, the coordinates of $g$ are nonnegative, sum to
one, and at least one vanishes. The linear map $y\mapsto(p_i\cdot
y)_i$ is an isomorphism of $\RR^{q-1}$ onto $\{w\in\RR^q:\sum_i
w_i=0\}$, and \eqref{eq:simplex-degree-map} is its radial
parametrization of the boundary of the simplex; hence $g\colon
\partial \mathbb D_\rho\to\partial\Delta^{q-1}$ is a homeomorphism and
$\deg g=\pm1$ \cite[Chapter~2]{Hatcher2002}. For every $y$ with
$|y|=\rho$, the $i$-th coordinates of $\Phi_0(y,0)$ and $g(y)$ vanish
precisely when $p_i\cdot y=M(y)$. Consequently the straight-line
homotopy $(1-\lambda)\Phi_0+\lambda g$, $0\le\lambda\le1$, stays in
$\partial\Delta^{q-1}$, because the two points have a common zero
coordinate, and
\begin{equation}\label{eq:simplex-degree}
 \deg\bigl(\Phi_0|_{\partial \mathbb D_\rho}\bigr)=\pm1.
\end{equation}
Since $D_0>0$ on $\partial \mathbb D_\rho$ and the $d_i^n$ converge uniformly
there, for large $n$ the maps $\Phi_n|_{\partial \mathbb D_\rho}$ are defined
and uniformly close to $\Phi_0|_{\partial \mathbb D_\rho}$. Their
straight-line interpolation stays in a thin collar of
$\partial\Delta^{q-1}$ in the affine hull of $\Delta^{q-1}$, which
retracts onto $\partial\Delta^{q-1}$ by radial projection from the
barycenter; hence the degrees agree.

If the chamber closures of $\mathcal A^n$ had empty common
intersection with $\mathbb D_\rho$, then $D_n>0$ on $\mathbb D_\rho$, and
\eqref{eq:distance-map} would provide a continuous extension
$\Phi_n\colon \mathbb D_\rho\to\partial\Delta^{q-1}$, whose restriction to
the boundary would have degree zero, contrary to
\eqref{eq:simplex-degree}. Hence $D_n$ vanishes at some point of
$\mathbb D_\rho$, and \eqref{eq:simplex-point} follows by undoing the
rescaling.
\end{proof}

\begin{remark}\label{rem:simplex-persistence}
The lemma asserts the existence of a point in the closure of every
chamber; it does not assert a priori that the tangent cone at that
point is a simplex cone. In the labeled setting the distance map
\eqref{eq:distance-map} is available in every dimension. This is
different from the tetrahedral-point theorem of Caselli--Lihn
\cite{CaselliLihn2026}, which concerns unlabeled Almgren-minimizing
sets and must resolve additional topological difficulties. The proof
requires neither smoothness of two-phase sheets nor any regularity
classification of higher-dimensional singular strata.
For $q=3$ the lemma also follows from
\cite[Proposition~5.2]{HirschMarini2020}, which gives local Hausdorff
convergence of the sets of points lying in the boundaries of at least
three chambers. For $q\ge4$ such points need not belong to the
closures of all $q$ chambers, and the degree argument is needed.
\end{remark}

\begin{proposition}\label{prop:simplex-density-rigidity}
Let $q\ge3$ and $d\ge q-1$. Suppose every conical minimizing
$q$-cluster $\mathcal C$ in $\RR^d$ satisfies
\begin{equation}\label{eq:simplex-density-bound}
 \Theta(\mathcal C,0)\ge\Theta(\Sc_{q,d},0)=\vartheta_q.
\end{equation}
Then every entire minimizing $q$-cluster admitting a simplex blow-down
is congruent to $\Sc_{q,d}$, up to relabeling.
\end{proposition}
\begin{proof}
Let $\mathcal A$ have a simplex blow-down. After an orthogonal change
of coordinates and relabeling, Lemma~\ref{lem:simplex-persistence}
provides $x\in\bigcap_i\overline{A_i}$. Since the chambers are disjoint
and open, $x\in\bigcap_i\partial A_i$. By
Lemma~\ref{lem:monotonicity}(ii), a tangent cone $\mathcal C$ at $x$
is minimizing and has all $q$ chambers. Thus
\[
 \vartheta_q\le\Theta(\mathcal C,0)=\Theta(\mathcal A,x)
 \le\Theta(\mathcal A,\infty)=\vartheta_q.
\]
Equality and Lemma~\ref{lem:monotonicity}(iii) imply that $\mathcal A-x$
is conical. Its blow-down equals itself, up to null sets; the assumed
simplex blow-down identifies it with $\Sc_{q,d}$.
\end{proof}

\begin{proposition}\label{prop:equivalence}
Let $q\ge3$ and $d\ge q-1$. Suppose that every conical minimizing
$q$-cluster in $\RR^d$ is congruent, up to a permutation of the
chambers, to $\Sc_{q,d}$. Then every minimizing $q$-cluster in
$\RR^d$ is congruent to $\Sc_{q,d}$, up to relabeling.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:monotonicity}(i) every minimizing $q$-cluster admits
a blow-down with all $q$ chambers. The hypothesis makes that blow-down
simplicial and gives \eqref{eq:simplex-density-bound}. Apply
Proposition~\ref{prop:simplex-density-rigidity}.
\end{proof}

This proves the last assertion of Theorem~\ref{thm:rigidity-intro}.
In particular, Conjectures~\ref{conj:bernstein} and
\ref{conj:coneBernstein} are equivalent in each dimension under
consideration. For three phases the density bound of Hirsch and
Marini gives more.

\begin{corollary}\label{cor:three-phase-rigidity}
Let $d\ge2$. Every entire minimizing $3$-cluster in $\RR^d$ which
admits a blow-down congruent to $\mathcal Y_d$ is congruent to
$\mathcal Y_d$, up to relabeling. Moreover, there is a constant
$\delta_d^{\rm HM}>0$ such that the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item every entire minimizing $3$-cluster in $\RR^d$ is congruent
 to $\mathcal Y_d$;
\item every conical minimizing $3$-cluster in $\RR^d$ is congruent
 to $\mathcal Y_d$;
\item no conical minimizing $3$-cluster $\mathcal C$ in $\RR^d$
 satisfies $\Theta(\mathcal C,0)\ge3/2+\delta_d^{\rm HM}$.
\end{enumerate}
Congruences allow relabeling. For $4\le d\le7$, statements
\textup{(i)} and \textup{(ii)} are precisely the three-phase cases of
Conjectures~\ref{conj:bernstein} and~\ref{conj:coneBernstein}.
\end{corollary}
\begin{proof}
By \cite[Theorem~1.1]{HirschMarini2020}, every conical minimizing
cluster with at least three chambers has density at least
$3/2=\vartheta_3$ at the origin, so the hypothesis of
Proposition~\ref{prop:simplex-density-rigidity} holds for $q=3$.
By \cite[Corollaries~5.1 and~5.7]{HirschMarini2020}, a conical
minimizing $3$-cluster either has density $3/2$, and is then
congruent to $\mathcal Y_d$, or has density at least $3/2+\delta_d^{\rm HM}$.
The second assertion follows from Proposition~\ref{prop:equivalence}.
\end{proof}

Lemma~\ref{lem:model-densities} and \eqref{eq:clifford-density}
suggest that the density bound of Hirsch and Marini extends to every
number of phases, which would suffice for rigidity under the
assumption of a simplicial blow-down.

\begin{conjecture}\label{conj:simplex-density}
For every $q\ge4$ and $d\ge q-1$, every minimizing conical $q$-cluster
$\mathcal C$ in $\RR^d$ satisfies
\[
 \Theta(\mathcal C,0)\ge\sqrt\pi\,\mathbb E\max_{i\le q}G_i,
\]
where the $G_i$ are independent standard normal variables.
\end{conjecture}

The conjecture holds in the special case of equal Gaussian chamber
measures. Indeed, let $\mu_d$ be the standard Gaussian probability
measure and $\PP_\gamma$ the interface perimeter weighted by its
Lebesgue density. For any conical $q$-cluster of locally finite
perimeter, radial integration gives
\[
 \PP_\gamma(\mathcal C)=\Theta(\mathcal C,0)/\sqrt{2\pi}.
\]
If $\mu_d(C_i)=1/q$ for every $i$, the centered simplex cluster
has the same Gaussian volumes. By the Gaussian multi-bubble theorem
of Milman and Neeman \cite{MilmanNeeman2022}, for $q\le d+1$,
$\PP_\gamma(\mathcal C)\ge\PP_\gamma(\Sc_{q,d})$, with equality
only for a simplex cluster, up to null sets and relabeling. Since
$\mathcal C$ is conical and the volumes are equal, the equality model
is the centered simplex cluster up to rotation. This argument does
not require Euclidean minimality of $\mathcal C$. It does not settle
the unequal-volume case of Conjecture~\ref{conj:simplex-density}.

The persistence proof does not extend directly to hypercube blow-downs.
For $q>k$, all the $q$ chambers of $\mathscr H_{k,q}$ meet only at the
origin in the transverse $k$-space. Its distance map on $S^{k-1}$ takes
values in $\partial\Delta^{q-1}\simeq S^{q-2}$. If $q>k+1$ it is
null-homotopic since $k-1<q-2$. If $q=k+1$ and $k\ge3$, at least one
pair of opposite chambers is merged, and the distance map is unchanged
by reflection of that coordinate; its degree is therefore zero. If
$q=k$, the common junction already meets the transverse unit sphere
at the signed diagonals, and the normalized distance map is not
defined on that sphere. The examples of Theorem~\ref{thm:offset} show that even uniqueness
of the hypercube blow-down does not force conicity.

\subsection{The critical dimensions}
For $q\ge3$ we define
\[
 d_*(q)=\inf\bigl\{d\ge q-1:\ \text{some minimizing $q$-cluster in
 $\RR^d$ is not congruent to $\Sc_{q,d}$}\bigr\}.
\]
The set of such dimensions is upward closed. Indeed, if
$\mathcal A$ is a minimizing $q$-cluster in $\RR^d$ not congruent to $\Sc_{q,d}$, then
$\mathcal A\times\RR$ is minimizing by
Lemma~\ref{lem:product-general}; if it were congruent to
$\Sc_{q,d+1}$, then, as in the proof of
Corollary~\ref{cor:bernstein2}, the added direction would be parallel
to the spine, and an orthogonal slice would show that $\mathcal A$ is
congruent to $\Sc_{q,d}$. By Theorem~\ref{thm:main},
$d_*(q)\le d_{\min}(q)$, the dimension defined in \eqref{eq:dmin}.
For three and four phases, Theorems~\ref{thm:three-intro}
and~\ref{thm:bernstein3} and
Corollary~\ref{cor:bernstein2} give
\[
 4\le d_*(3)\le8,\qquad 4\le d_*(4)\le8,
\]
and Conjecture~\ref{conj:bernstein} is equivalent to
$d_*(3)=d_*(4)=8$. This is a classification problem beyond
the Clifford families, for which the thresholds are now sharp.
For five phases, Theorem~\ref{thm:eight} and the definition of
$d_*$ give $4\le d_*(5)\le8$; noncongruence to the simplex cluster
follows from the nonzero curvature of its sheets. For many phases the
hypercube clusters give the smallest possible value.

\begin{corollary}\label{cor:dstar-large}
For every $q\ge7$ we have $d_*(q)=q-1$. Moreover $d_*(6)\le6$.
\end{corollary}

\begin{proof}
By definition $d_*(q)\ge q-1$. For $q\ge7$ put
$k=\max\{6,\lceil q/2\rceil\}$, so that $6\le k\le q-1$ and
$k\le q\le2k$, and let $h=q-1-k\ge0$. By
Proposition~\ref{prop:hypercube}, $\mathscr H_{k,q}\times\RR^h$ is a
minimizing $q$-cluster in $\RR^{q-1}$ which is not congruent to
$\Sc_{q,q-1}$. For $q=6$, the cluster $\mathscr H_{6,6}$ is a
minimizing $6$-cluster in $\RR^6$ not congruent to $\Sc_{6,6}$.
\end{proof}

Thus simplex rigidity fails for every $q\ge7$ already in the lowest
dimension where the simplex cluster exists. Whether $d_*(6)=5$, and
the value of $d_*(5)\le8$, are open. The chambers of the merged
hypercube clusters need not be connected; our definition of a labeled
cluster imposes no connectedness, and a classification restricted to
clusters with connected chambers is a separate problem. For
polyhedral minimal cones in $\RR^4$, the corrected version of
Valfells' classification \cite{Valfells2024,Valfells2025} identifies
five minimizers and leaves two candidates undecided; we do not use it.

\subsection{The critical dimension for nonconical minimizers}
Define
\[
 \begin{split}
 d_{\mathrm{nc}}(q)=\inf\bigl\{d\ge q-1:\ &\text{there exists a minimizing $q$-cluster in $\RR^d$}\\
 &\text{not conical about any point}\bigr\},
 \end{split}
\]
with $\inf\varnothing=+\infty$. The admissible dimensions form an
upward-closed set. Indeed, if a product with a Euclidean factor
is conical about $(x,y)$, its first factor is conical about $x$. Clearly
$d_*(q)\le d_{\mathrm{nc}}(q)$. The restriction $d\ge q-1$ is
natural for comparison with the simplex but is not necessary for
the question of conicity itself. Without that restriction, put
\[
 D_{\mathrm{nc}}=\inf\{d\ge2:\ \text{some entire minimizing cluster
 in }\RR^d\text{ is not conical about any point}\}.
\]
Theorem~\ref{thm:bernstein3} and Corollary~\ref{cor:bernstein2}
exclude nonconical examples in dimensions two and three, while
Theorem~\ref{thm:positive-offset} gives an example in dimension five. Thus
\[4\le D_{\mathrm{nc}}\le5,\]
with the upper bound already realized by ten convex chambers. This does not change the bounds
for $d_{\mathrm{nc}}(q)$ below, which retain the restriction
$d\ge q-1$.

\begin{corollary}\label{cor:dnc}
For $q\ge8$ we have $d_{\mathrm{nc}}(q)=q-1$, and $6\le d_{\mathrm{nc}}(7)\le7$.
For every $q\ge8$ and every $d\ge q-1$, there are minimizing $q$-clusters which are cones not
congruent to any simplex or hypercube model in $\RR^d$.
\end{corollary}
\begin{proof}
For $q\ge8$ choose $k=q-1$, so $k\ge7$ and $k\le q\le2k-1$.
Theorems~\ref{thm:offset} and \ref{thm:hybrid} apply in $\RR^{q-1}$;
products give the higher-dimensional assertions. For $q=7$ take
$k=7$ in Theorem~\ref{thm:offset}; the lower bounds are by definition.
\end{proof}

Table~\ref{tab:critical} collects the current bounds in
the admissible dimensions.
\begin{table}[tb]
\centering
\caption{Critical dimensions, with the restriction $d\ge q-1$.
Intervals denote integer bounds, not determinations of the thresholds.}
\label{tab:critical}
\begin{tabular}{@{}ccc@{}}
\toprule
 $q$&$d_*(q)$&$d_{\mathrm{nc}}(q)$\\\midrule
 $3$&$[4,8]$&$\ge d_*(3)$\\
 $4$&$[4,8]$&$\ge d_*(4)$\\
 $5$&$[4,8]$&$\ge d_*(5)$\\
 $6$&$[5,6]$&$\ge d_*(6)$\\
 $7$&$6$&$[6,7]$\\
 $q\ge8$&$q-1$&$q-1$\\
\bottomrule
\end{tabular}
\end{table}
For $q=3,4,5,6$ the displayed lower bounds for
$d_{\mathrm{nc}}$ do not assert finiteness. The Clifford clusters are cones and
therefore do not provide nonconical examples. The existence of such clusters for
these phase counts is a separate question, as is whether
$d_{\mathrm{nc}}(7)=6$.

\section{Open questions}\label{sec:discussion}

We collect some problems suggested by our results, following the two
questions raised in the introduction: when a minimizing cluster must
be simplicial, and when it must at least be conical.

The first question remains open for few chambers in intermediate
dimensions. Is every minimizing cluster with three or four chambers
in $\RR^d$ simplicial when $4\le d\le7$, that is, does its interface
coincide, up to isometries, with $Y\times\RR^{d-2}$ or
$T\times\RR^{d-3}$? 
By Proposition~\ref{prop:equivalence} it suffices to answer this question
for cones, and by Theorem~\ref{thm:three-intro} the upper bound on the
dimension would be optimal in both cases. A positive answer would give
$d_*(3)=d_*(4)=8$.

A possible route to rigidity is through densities. For three phases,
Hirsch and Marini \cite{HirschMarini2020} proved that every minimizing
cone with at least three chambers has density at least $3/2$ at the
origin, with equality only for $Y\times\RR^{d-2}$ and with a gap
depending on $d$. By Corollary~\ref{cor:three-phase-rigidity}, the
question for three chambers therefore reduces to excluding minimizing
cones of density at least $3/2+\delta_d^{\rm HM}$; by
Theorem~\ref{thm:stability} and Remark~\ref{rem:three-extra}, the
Clifford cones in dimensions four and six, of density $3\pi/4$ and
$9/4$, are unstable. For $q\ge4$ we do not know whether every
minimizing cone with $q$ chambers in $\RR^d$, $d\ge q-1$, has density
at least $\vartheta_q$ at the origin
(Conjecture~\ref{conj:simplex-density}). The inequality is strict for
all the nonsimplicial cones constructed here, by
Lemma~\ref{lem:model-densities} and Remark~\ref{rem:clifford-density}.
By Proposition~\ref{prop:simplex-density-rigidity}, an affirmative
answer would imply that a minimizing cluster with a single simplicial
blow-down is simplicial. One may also ask whether equality
characterizes the simplex among minimizing cones, as it does for
$q=3$. For two phases, Ilmanen and White \cite{IlmanenWhite2015}
proved that a topologically nontrivial area-minimizing hypercone with
an isolated singularity has density greater than $\sqrt2$, a bound
which is sharp by the Simons cones; compare the factor
$\lambda_m\to\sqrt2$ in Remark~\ref{rem:clifford-density}. It would be
interesting to know whether a gap above $\vartheta_q$ holds for
$q\ge4$.

For five to seven chambers the thresholds are not yet determined, and
the main missing case is the five-dimensional cube. Does the cone over
the faces of the five-dimensional cube minimize area when opposite
faces have zero mutual tension \cite[Section~8]{Brakke1991}? A
calibration in dimension five, with the vanishing normal components
used in Section~\ref{sec:nonconical}, would show that
$\mathscr H_{5,q}$ is minimizing for $5\le q\le10$, and hence that
\[
 d_*(5)\le5,\qquad d_*(6)=5,\qquad d_{\mathrm{nc}}(6)\le6,\qquad
 d_{\mathrm{nc}}(7)=6.
\]
Indeed, one could merge five or four pairs of opposite faces in
$\RR^5$, or insert a slab in $\RR^6$ with five unshifted coordinates
and retain either six or seven labels. Even with such a calibration,
the value of $d_*(5)$ would remain open between four and five.

Concerning the second question, we do not know whether nonconical
minimizing clusters with three, four, five or six chambers exist in
any dimension. Our gluing method does not apply to the Clifford
cones, since we have not found compatible zero-divergence fields
and normal traces for inserting a slab. The unrestricted critical
dimension $D_{\mathrm{nc}}$ is either four or five; whether a
nonconical minimizing cluster exists in dimension four remains open. For seven chambers
the only remaining issue for the threshold $d_{\mathrm{nc}}(7)$ is
existence in $\RR^6$. A related question is the uniqueness of
blow-downs: Lemma~\ref{lem:monotonicity} only gives limits along
subsequences, and we do not know whether different sequences of scales
can lead to different cones. Finally, one may ask for a description of
all the minimizers with a given hypercube blow-down. The examples of
Theorem~\ref{thm:offset} depend on independent offsets, and even when
all chambers are convex, Corollary~\ref{cor:convex-offset} and
Remark~\ref{rem:offset-nonuniqueness} give a continuum of
noncongruent examples. Are these all the minimizers with that
blow-down?

Our constructions also suggest some further directions. The Clifford
clusters are preimages of the simplicial partition under quadratic
harmonic morphisms; it is natural to ask which other minimizing cones,
for instance the hypercube clusters, have minimizing preimages under
such maps, and in which dimensions. Lastly, the merged hypercube
clusters have disconnected chambers, which our definition allows. The
classification of minimizing clusters with connected chambers is a
separate problem; for $q=2k$ chambers, Corollary~\ref{cor:convex-offset}
shows that even convexity of all chambers does not force conicity when
$k\ge5$.

\end{document}